\documentclass[a4paper,11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[a4paper,left=28mm,right=28mm,top=25mm,bottom=25mm]{geometry}
\usepackage{mathtools,amssymb,booktabs,array,microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,decorations.markings}
\definecolor{ocean}{HTML}{056581}
\definecolor{rust}{HTML}{BC4517}
\definecolor{iris}{HTML}{78599D}
\definecolor{ink}{HTML}{344452}
\usepackage[colorlinks,bookmarksnumbered,linkcolor=ocean,citecolor=ocean,urlcolor=ocean,
  pdftitle={Galerkin limits of slow manifolds through a reaction-diffusion fold},
  pdfauthor={Haibo Lu}]{hyperref}
\tikzset{axis/.style={->,ink!80,thin},trajectory/.style={rust,line width=1.35pt},
 branch/.style={ocean,line width=1.15pt},flow/.style args={#1}{
  postaction={decorate},decoration={markings,mark=at position #1 with {\arrow{Latex}}}}}
\numberwithin{equation}{section}
\newcounter{diagram}
\makeatletter
\newcommand{\diagramcaption}[1]{\par\refstepcounter{diagram}%
 \begingroup\@tempcnta\z@\@makecaption{Diagram~\thediagram}{#1}\endgroup}
\makeatother
\newtheorem{main}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{construction}[theorem]{Construction}
\newtheorem{example}[theorem]{Example}
\newcommand{\head}[1]{\par\noindent\textbf{#1.}\enspace}
\newcommand{\partlabel}[1]{\par\noindent\textbf{(#1)}\enspace}
\newcommand{\step}[2]{\head{Step #1. #2}}
\newcommand{\ep}{\varepsilon}
\newcommand{\R}{\mathbb R}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\nm}[1]{\lVert#1\rVert}
\newcommand{\nn}[2]{\lVert#1\rVert_{#2}}
\newcommand{\id}{\mathrm{Id}}
\newcommand{\dd}{\,\mathrm d}
\newcommand{\M}{\mathcal M}
\newcommand{\Reach}{\mathcal R}
\newcommand{\Sing}{\mathcal S}
\newcommand{\Arc}{\mathcal C}
\newcommand{\Ball}{B}
\newcommand{\BP}{\mathcal B}
\newcommand{\HH}{\mathrm H}
\newcommand{\ord}{\mathrm{ord}}
\newcommand{\PP}{\mathcal P}
\newcommand{\unit}[1]{\mathbf e_{#1}}
\newcommand{\gap}{\operatorname{gap}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\Ai}{\operatorname{Ai}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\Tend}{T_{\Box}}

\title[Galerkin limits through a reaction--diffusion fold]{Galerkin limits of slow manifolds through a reaction--diffusion fold}
\author{Haibo Lu}
\address{Shanghai Institute of Technology}
\date{26 December 2026}

\begin{document}
\begin{abstract}
We construct an infinite-dimensional, locally invariant $C^1$ slow
manifold through a fold for smooth fast--slow Neumann systems on a
fixed interval. At prescribed slow entrance mean we admit a fixed
ball about zero in the mean-zero Sobolev space of order $h>1/2$.
For each small $\ep>0$ the Galerkin charts converge in $C^1$ after
adjoining omitted slow axes. In order $-h\le s<h$ the Hausdorff
error of the $N$-mode manifolds from the union of reduced arcs and
frozen fast orbits is comparable to $\ep^{\lambda_h}+N^{s-h}$.
Here $\lambda_h=2/3$ if the limiting fast reaction is affine in
the slow variable $v$ near the constant entrance equilibrium in
the $(u,v)$-plane,
and $\lambda_h=\min(h,2/3)$ otherwise. At the same $\ep>0$ we
pair slow entrance fields with their projections and compare augmented
tangents at first hits of fast means $0\le\alpha\le\rho$ up to exit.
The worst gap tends to zero if $N\to\infty$ first and to one if
$\ep\to0$ first.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can a slow manifold of a reaction--diffusion equation be continued
past a fold by taking the limit of its Galerkin approximations?
Engel, Hummel, Kuehn, Popovi\'c, Ptashnyk and Zacharis
\cite[journal version, \S6, p.~37]{E} suggest two possibilities. Under additional
hypotheses an invariant manifold might persist uniformly for small
positive $\ep$. Coupling to arbitrarily high modes might also
prevent convergence at fixed $\ep$. They ask what happens when
the singular parameter tends to zero and the number of modes tends
to infinity together.

We give an existence result and two different limit laws for
one choice of manifolds. We work on a fixed interval, with one
fast field $u$ and one slow field $v$. In fast time their equations
have the form
\begin{equation}\label{introeq}
 u_t=\Delta u+f(u,v,\ep),\qquad
 v_t=\ep\{\Delta v-1+g(u,v,\ep)-\av{g(u,v,\ep)}\}.
\end{equation}
Here $\av{\cdot}$ denotes spatial average, the boundary conditions
are Neumann and the leading terms of $f$ are $u^2-v$.
We assume smoothness near the origin. The average of $v$
decreases at speed $\ep$, so we can follow the manifold from a fixed
slow mean $b_0>0$ to a fixed positive fast mean $\rho$.
On constant fields the limiting passage follows the negative
equilibrium branch to its endpoint and then a fast orbit at
$v=0$ (Figure~\ref{fig:delay}). For nonconstant data even the
location of the fold depends on the arriving field.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[>=Latex,font=\small,x=1cm,y=1cm]
 \draw[axis] (-5.1,0)--(5.35,0) node[right] {$\av u$};
 \draw[axis] (0,-1.23)--(0,3.38) node[above] {$\av v$};
 \draw[ink!65,dotted] (-5.02,2.56)--(.14,2.56) node[right,ink] {$b_0$};
 \draw[ink!65,dotted] (3.45,-1.15)--(3.45,2.88) node[above,ink] {$\av u=\rho$};
 \draw[branch,flow=.47] (-4,2.56) .. controls (-2.66667,.85333) and (-1.33333,0) .. (0,0);
 \draw[iris,densely dashed,line width=.9pt] (0,0) .. controls (1.44667,0) and (2.89333,1.00457) .. (4.34,3.01370);
 \draw[branch,flow=.6] (0,0)--(3.45,0);
 \draw[trajectory,flow=.26,flow=.78] (-4.28,2.56)
    .. controls (-3.39,1.37) and (-2.08,.10) .. (-1.13,-.32)
    .. controls (-.14,-.74) and (1.58,-.87) .. (3.45,-.91);
 \foreach \x/\y in {-4/2.56,0/0,3.45/0}\fill[ocean] (\x,\y) circle (1.9pt);
 \foreach \x/\y in {-4.28/2.56,3.45/-.91}\fill[rust] (\x,\y) circle (1.9pt);
 \draw[<->,ink] (3.76,0)--(3.76,-.91) node[midway,right] {$\asymp\ep^{2/3}$};
 \node[ocean] at (-2,2.04) {attracting};
 \node[ocean] at (2.08,-.29) {fast orbit};
 \node[iris] at (1.54,2.1) {repelling};
 \node[ink] at (-.56,.48) {fold};
 \draw[thin,rust] (-2.6,-.86)--(-1.65,-.08);
 \node[rust] at (-3.32,-1.01) {positive $\ep$};
\end{tikzpicture}
\caption{Homogeneous passage for $f=u^2-v$ (schematic, delay enlarged).}
\label{fig:delay}
\end{figure}

\subsection{Three limits for one choice of manifold}
At slow mean $b_0$ we allow all mean-zero fluctuations in a
fixed ball about zero in Sobolev order $h>1/2$. As a map from
these fluctuations to fast fields of order $h$, our entrance
graph is within $O(\ep)$ in $C^1$ of the attracting elliptic
equilibrium map. Theorem~\ref{thm:A} gives an embedded locally
forward invariant manifold with these entrance data. Nearby
orbits approach orbits on the manifold exponentially after a
small adjustment of the slow data. At every fixed small $\ep>0$
the Galerkin charts, their tangent projections and the inverses
of their differentials on the tangent spaces converge uniformly.
To compare spaces of different dimensions we adjoin the omitted
slow coordinate axes.

For the point sets themselves we retain exactly the $N$ modes
of each field. In the Sobolev norm of order $-h\le s<h$,
Theorem~\ref{thm:B}
gives the two-sided Hausdorff estimate
\begin{equation}\label{intro-rate}
 d_{\HH,s}(\M_N^\ep,\Sing^0)\asymp
             \ep^{\lambda_h}+N^{s-h}.
\end{equation}
Here $\M_N^\ep$ is the portion between the sections and $\Sing^0$
is the union of the reduced and fast orbits of the PDE at $\ep=0$.
The exponent is $2/3$ if $h\ge2/3$ or if $f(\cdot,\cdot,0)$
is affine in $v$ near the constant entrance equilibrium. Otherwise
it is $h$. Both orders of limits give the same set for $s<h$,
with no relation required between $\ep$ and $N$.

In the entrance norm $s=h$ the full PDE manifold has points a
fixed distance from $\Sing^0$. Yet its solution arcs from the
entrance ball converge to their singular arcs after increasing
reparametrizations. The supremum of these oriented distances
has order $\ep^{\lambda_h}$.

In Theorem~\ref{thm:C} we prescribe a slow entrance field for
the PDE and its projection for the Galerkin system. We compare
full tangents when each orbit first reaches the fast mean
$\alpha$, $0\le\alpha\le\rho$. After adjoining the missing slow
axes, we take the operator norm of the difference of orthogonal
projections. On each sufficiently small fixed ball about zero
in the fluctuations, the supremum of this gap tends to zero
if $N\to\infty$ first and to one in the reverse order, uniformly
in $\alpha$.
Both planes in this comparison belong to systems at the \emph{same}
positive $\ep$. The inputs that give the lower bound can tend to the
constant field faster than any power of $\ep$.

The rank needed for joint tangent convergence depends on how we
choose the manifold. We use $J=\lceil e^{B/\ep}\rceil$ with $B$
fixed sufficiently large. In the PDE the slow mean records time
and the first $J-1$ nonconstant slow modes provide starting
coordinates. Higher modes provide coordinates at the current time.
The point estimate \eqref{intro-rate} holds even for $N<J$.

For an interval of length $\pi$, fix common sections and a common
$J$ for a smooth class containing neighborhoods of the reaction
pairs $(u^2-v,0)$ and $(u^2-v-2v^2,0)$. Consider the following
property along a joint sequence. For each pair there is a fixed
radius $R>0$ such that the worst gap for fluctuations of norm
at most $R$ tends to zero uniformly for $0\le\alpha\le\rho$.
By Theorem~\ref{thm:class}
this property is equivalent to \eqref{strict},
\[
 (2h+2)\liminf_{\ep\downarrow0}\frac{\log N}{(J-1)^2}>b_0 .
\]
The same equivalence holds for the relative error of the inverse
differentials in fast time and label coordinates.

\subsection{Slow coordinates and parabolic smoothing}
On a normally attracting strip one can solve for the fast field
and the rapidly decaying slow tail as functions of the slow modes
below a spectral cutoff \cite[arXiv version, \S\S5.1--5.2]{HK}.
Both the Galerkin comparison in
\cite[arXiv version, Theorem~3.1]{EHK} and its application in
\cite[Proposition~3.3]{E} require $\ep<c(\omega_f/\omega_A)\zeta$,
with splitting parameter $\zeta>0$, fixed $0<c<1$ and
negative rate bounds $\omega_A,\omega_f$. We give the resulting
frequency restriction in Section~\ref{sec:statements}.
On our interval each such graph has finite dimension.
Zacharis \cite[\S1.6, p.~54]{Z} asks whether Galerkin approximation
of these graphs persists past the fold. For a linear
fast-reaction system on $\R^n$, Kuehn, Lehner and Sulzbach
obtain an infinite-dimensional graph by a Fourier calculation
\cite[arXiv version, Theorem~3.3]{KLS}.

Our PDE chart retains all slow modes with their original diffusion rates.
High slow modes may decay faster than some fast modes.
We use the term \emph{slow manifold} for a locally invariant
continuation from a graph close to the attracting equilibria
with a separate exponential tracking estimate. Normal domination
over all tangent directions would be stronger. Even on the
incoming strip it would constrain the number of free slow modes
(Proposition~\ref{prop:dom}). The starting coordinates retain
information about the past. Even the small displacement from
elliptic equilibrium matters. Translate the elliptic graph by a
constant so that at homogeneous data it gives the entrance value
of our chosen homogeneous orbit. Prescribing this translated
graph exactly precludes a locally invariant $C^1$ PDE continuation
through that orbit (Theorem~\ref{thm:prescription}).

At positive time the image of a bounded entrance ball under
parabolic evolution is relatively compact while the orbits stay
in a common bounded neighborhood. An open embedded section in
infinitely many variables cannot lie in this image. A local
tangent projection would map a relatively compact subset onto a
set containing a ball.

To obtain an open section we add one high slow mode at a time.
As in the integral equation for invariant foliations
\cite[(4.19)]{CLL}, the unknown is a difference of solutions.
Our mixed conditions \eqref{increment} prescribe its normalized
coefficient in the added mode at the observation time. Later
additions may change this coefficient in the final slow field.
In rows of lower diffusion rate the difference vanishes at the
terminal time. In all remaining rows except the prescribed one
it vanishes at the initial time. A fast and a slow rate may
coincide, but then the two frequencies are far apart, which
reduces their coupling by multiplication.

We require the solution difference to vanish for a zero prescribed
coefficient and to depend differentiably on that coefficient at
entry. On an interval of length $\pi$, take any bound
$\bar J\ge2$ with $\ep\log\bar J\to0$. Proposition~\ref{prop:costJ}
gives a smooth pair for which the entrance estimate \eqref{entry}
fails along one sequence for all $2\le J\le\bar J$.

For point sets we compare orbits at equal fast mean near the fold.
In the planar problem of \cite[Theorem~2.1(1) and Remark~2.11]{KS}
the slow displacement has a leading term of order $\ep^{2/3}$.
We derive the PDE delay and its coefficient
in \eqref{inner}. For tangents we must normalize the transported
variations. Two high inputs at frequencies $j,k$ can generate a
low mode $j-k$ at second order, even when $j=k$. This contribution
can dominate a column attenuated by heat flow. We test
$j-k\in\{0,1,2\}$ to exclude simultaneous cancellation.

\head{Organization}
Section~\ref{sec:statements} specifies the selection problem and
the three theorems. Sections~\ref{sec:pass} and~\ref{sec:comparison}
give estimates for families of trajectories through a moving fold.
We use them to construct and compare the open charts in
Sections~\ref{sec:construction}--\ref{sec:embedding} and to prove
the sharp set bounds in Section~\ref{sec:sets}.
Sections~\ref{sec:waves} and~\ref{sec:planes} treat the effect of
high frequencies on tangent spaces. Section~\ref{sec:resolution}
reduces joint convergence of the tangent spaces to a test on finite
matrices. This reduction also applies to the inverse differentials
in relative norm. We give rank criteria for a ball and for a
coefficient box. Appendix~\ref{app:boundary} treats the borderline
of the fixed-ball criterion. Appendix~\ref{app:starting} explains
why nearly coincident diffusion rates can require a large $J$.

\head{Conventions and notation}
All spaces are real. Products carry the Hilbert norm.
The parameter $t$ is fast time and $\theta=\ep t$ is slow time.
A dot denotes a fast-time derivative. We write $C,c$ for positive
constants that may change between estimates. Unless indicated,
they are independent of rank and of small positive $\ep$.
We use $\lesssim$ for an upper bound up to such a factor and
$\asymp$ for two such bounds. Constants in a Sobolev estimate
may depend on the fixed orders in that estimate.

\section{The sections and the three limit statements}\label{sec:statements}

We first fix the physical scales and describe the data on which
the manifolds depend. The choice of domain is relevant even to
the Hausdorff limit, since the singular family is relatively compact
away from the entrance.

\subsection{Equations and the original slow splitting}
On $I=(-L/2,L/2)$ let $\Delta$ be the Neumann Laplacian.
We use the average inner product, with
\[
 e_0=1,\quad e_j(x)=\sqrt2\cos(j\pi(x+L/2)/L)\quad(j\ge1),
 \qquad \mu_j=(j\pi/L)^2,\quad q_j=1+\mu_j .
\]
Fix the entrance order $h>1/2$. For real $i$ put
\begin{equation}\label{space}
 X^i=\big\{w:\nn wi^2=\textstyle\sum_{j\ge0} q_j^i w_j^2<\infty\big\},
 \qquad w_j=\av{w e_j},\qquad \unit{j}=q_j^{-h/2}e_j .
\end{equation}
The spaces use even periodic reflection, with the corresponding
compatibility conditions at high orders. In particular $X^2$
is $H^2(I)$ with the Neumann conditions. Negative orders are defined
by duality under the average pairing. Write $P_N$ for projection
onto $0\le j<N$, $P_\infty=\id$, $\Pi_N=\id-P_N$,
$Q=\Pi_1$ and $W^i=QX^i$. Thus $\unit j$ is a unit vector
in $X^h$.
For $1\le N\le\infty$ we solve in $(P_N X^h)^2$
\begin{equation}\label{eq}
 \begin{aligned}
 u_t&=\Delta u+P_N f(u,v,\ep),
 & f&=u^2-v+O(\ep+|uv|+v^2+|u|^3),\\
 v_t&=\ep\{\Delta v-1+P_N Qg(u,v,\ep)\}.
 \end{aligned}
\end{equation}
We assume $f,g$ are smooth scalar functions near zero and compose
before taking means and projections. All locators for \cite{E}
refer to the journal version. Its (6)--(7) assume a mean-zero
higher slow reaction vanishing quadratically in $v$. We use the
mean subtraction on p.~6. For $g=v^2r$ with $r$ smooth,
$\nn{Qg}h\le C\nn vh^2$ locally. We also allow general smooth $g$.
In \cite[(8), (10), (12d)]{E}, $v_1$ is the constant mode
coefficient and $H^v_k$ is the $k$th coefficient of the higher
slow reaction for $k\ge2$. The bound in \cite[(15)]{E},
$H^v_k=O(v_1v_k,v_i v_j)$ for $2\le i,j,k\le k_0$, would require
$H^v_k=0$ for constant $v$. Even $g=uv^2$ can violate this
requirement since $Qg=b^2 Qu$ for $v=b$.

We write
\begin{equation}\label{clock}
 a=\av u,\quad y=Qu,\qquad b=\av v=b_0-\theta,\quad z=Qv.
\end{equation}
The entrance is $b=b_0$ near the negative constant root
$u_b=-\sqrt{b_0}+O(b_0)$ of $f(u_b,b_0,0)=0$. The exit is $a=\rho$,
with $b$ free. We choose $L$ first, then small fixed $b_0,\rho>0$.
Set $p_{\rm b}=f_u(u_b,b_0,0)<0$, $q_{\rm b}=f_v(u_b,b_0,0)<0$. Write $U_N(v)$
for the attracting equilibrium near $u_b$,
\begin{equation}\label{ell}
 \Delta U_N+P_N f(U_N,v,0)=0.
\end{equation}
At $(u_b,b_0,0)$ the fast linearization on $P_NX^h$ is
$\Delta+p_{\rm b}$. Its inverse gains two derivatives uniformly
in $N$, giving a common implicit function neighborhood.
We continue this branch up to its local fold.

In \cite[(8), (32), (42)--(44)]{E} the half-length is $L/2$.
The coefficients of (32) with index $j+1$ are $\sqrt2$ times ours.
For the section parameter $p_0$ there we take
\[
 b_0=p_0^2/\sqrt2,\qquad \rho=p_0/\sqrt2 .
\]
The entrance interval is
$|a+\sqrt{b_0}|<C^{\rm in}_{u_1}/\sqrt2$. Its width must allow
for the displacement of $u_b$ and the fast graph. At both sections
the widths for $y_j,z_j$ are those at index $j+1$ divided by
$\sqrt2$. In particular the slow restriction in (44) becomes
\begin{equation}\label{box}
 |z_j|\le c_j\ep^{4/3},\qquad c_j=C^{\rm in}_{v_{j+1}}/\sqrt2,
 \qquad 1\le j<N.
\end{equation}
The closed box \eqref{box} lies in the closed $W^h$ ball of radius
$R$ about zero exactly when
$\ep^{4/3}(\sum_{1\le j<N}q_j^h c_j^2)^{1/2}\le R$, by simultaneous
saturation. For $c_j\asymp1$ and $N\ge2$ the left side has order
$\ep^{4/3}N^{h+1/2}$. The fast widths and the outgoing widths
must separately contain the fields under consideration.

The equation rank $N$ and the dimension $K$ of the free slow
space in \cite[Propositions~3.1, 3.3]{E} play different roles.
On the attracting strip $u\le\omega_A<0$ fix
$\omega_A+L_f<\omega_f<0$. In (25) and the line following it,
$L_f$ is the smaller of the bounds on the derivative of the
modified fast reaction as a map $H^2\times L^2\to L^2$ and
as a map $H^2\times H^2\to H^2$.
The splitting parameter $\zeta>0$ in (26)--(27) determines
\[
 Y_S^\zeta=P_K L^2,\quad Y_F^\zeta=\Pi_K L^2,\qquad
 \mu_{K-1}\le|\omega_A|/\zeta<\mu_K .
\]
Thus $K=k_0+1$ in (26), whereas $N=k_0$ in (32).
Over $P_Kv$ the PDE graph (20) prescribes $(u,\Pi_K v)$ and
the rank-$K$ graph (29) prescribes $u$. The restriction
$\ep<C(\omega_f/\omega_A)\zeta$ with fixed $0<C<1$ implies
$\ep\mu_{K-1}<C|\omega_f|$, hence $\ep K^2=O(1)$ as the split
moves to higher modes \cite[Remark~3.4]{E}. In our construction
$J$ separates two kinds of free coordinates within the slow space.

For passage from (44) to (43), \cite[Theorem~4.3, p.~13]{E}
fixes $k_0$ before choosing $\ep_0(k_0)$. The authors state
$|v_1^{\rm out}|=O(\ep^{2/3})$ in the first line of (45), then
transversality of $C_\ep$ to $\Delta^{\rm out}$ and exponential
contraction when only the first fast input varies.
The rescaled half-length in \cite[\S6, (112)]{E} is
$(L/2)\ep^{1/6}$. We work in the original spatial variable
with fixed gap $\mu_1>0$.

\subsection{An open chart and the orbits from its entrance}
Let $\Ball_N(r)$ be the open ball of radius $r$ about zero in
$P_N W^h$ and $\Ball(r)=\Ball_\infty(r)$. We seek charts
\[
 \Psi_N(t,\xi)=(u_N(t,\xi),b_0-\ep t+z_N(t,\xi)),\qquad
 \xi=c+x,\quad c=P_J\xi,\quad x=\Pi_J\xi,\quad \xi\in\Ball_N(r).
\]
Here $J=J(\ep)$ is finite and common to all ranks. In the chart
coordinates we write $c=\sum_{1\le i<J}\widehat c_i\unit i$ and
$x=\sum_{j\ge J}x_j\unit j$, using $X^h$ units. The bounds in \eqref{box} refer to the ordinary coefficients
in \eqref{space}. Along an orbit $c$ is constant, while $x$ varies. In particular the construction
will give $x(t)=e^{\ep t\Delta}x(0)$ when $g=0$.

\begin{definition}\label{def:sets}
Let $\tau_N(\xi)$ be the first hit of $a=\rho$ along
$t\mapsto\Psi_N(t,\xi)$ at \emph{fixed} $\xi$.
Let $\Gamma_N^\ep(\xi)$ be the oriented solution arc from
$\Psi_N(0,\xi)$ to its own first hit of $a=\rho$. Define
\begin{equation}\label{sets}
 \begin{aligned}
 \M_N^\ep&=\{\Psi_N(t,\xi):\xi\in\Ball_N(r),\ 0\le t\le\tau_N(\xi)\},\\
 \Reach_N^\ep&=\bigcup_{\xi\in\Ball_N(r)}\operatorname{im}\Gamma_N^\ep(\xi).
 \end{aligned}
\end{equation}
Local invariance means that the forward orbit from each point,
including an entrance point, stays on the manifold up to its
first hit of $a=\rho$. A $C^1$ embedding uses the subspace
topology and has injective differential with closed complemented
range. A section is a regular level in a local extension of
the chart. At entry we take the entire local level $b=b_0$.
At either section we use the full tangent of the extended chart.
\end{definition}

For $g=0$ compare $\M_N^\ep$ and $\Reach_N^\ep$ at a common
time before exit. In the two coordinates of Figure~\ref{fig:open}
the available points form an open disk of radius $r$. The points
reached from the entrance form an open ellipse with semiaxes $r$
and $r e^{-\ep\mu_j t}$. At $t=0$ the two regions coincide.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,>=Latex,x=1cm,y=1cm]
 \foreach \X/\bval/\captext in {0/1/{$t=0$},4.42/.48/{$\ep\mu_jt=\log(1/0.48)$},8.84/.10/{$\ep\mu_jt=\log 10$}}{
 \begin{scope}[shift={(\X,0)}]
 \fill[ocean!8] (0,0) circle (1.18);
 \fill[rust!24] (0,0) ellipse (1.18 and {1.18*\bval});
 \draw[axis] (-1.47,0)--(1.5,0) node[right] {$\widehat c_i$};
 \draw[axis] (0,-1.4)--(0,1.45) node[above] {$x_j$};
 \draw[branch] (0,0) circle (1.18);
 \draw[rust,dash pattern=on 3pt off 2pt,line width=1.05pt] (0,0) ellipse (1.18 and {1.18*\bval});
 \node at (0,-1.72) {\captext};
 \end{scope}}
 \draw[branch,fill=ocean!8] (.1,-2.51) rectangle (.76,-2.29);
 \node[anchor=west] at (.83,-2.4) {open chart};
 \draw[rust,dashed,thick,fill=rust!24] (4.31,-2.51) rectangle (4.97,-2.29);
 \node[anchor=west] at (5.05,-2.4) {reached from the entrance};
\end{tikzpicture}
\caption{Section before any orbit exits ($g=0$, $1\le i<J\le j<N$, $X^h$ units).}
\label{fig:open}
\end{figure}

For $C^1$ comparison we adjoin the missing slow directions,
and use $0\le\sigma\le1$ to normalize the duration at fixed labels.
For $\xi\in\Ball(r)$ put
\begin{equation}\label{lift}
 \widehat\Psi_N(t,\xi)=\Psi_N(t,P_N\xi)+(0,\Pi_N\xi),\qquad
 \Phi_N(\sigma,\xi)=\widehat\Psi_N(\sigma\tau_N(P_N\xi),\xi).
\end{equation}
For an injective differential $D$ bounded below let
$D^\dagger=(D^*D)^{-1}D^*$ be its inverse on its range, extended by
zero on the orthogonal complement. Then $DD^\dagger$ projects
orthogonally onto the tangent. Without \eqref{lift} the gap between
a finite plane and an infinite plane is always one.

We use a single family in all three theorems. It is specified by
Construction~\ref{construction} with one choice of cutoff and
the dimension in \eqref{chooseJ} for all ranks at a given $\ep$.

\begin{main}\label{thm:A}
For \eqref{eq} with $h>1/2$ and the fixed sections above, there
exist $r,\ep_0>0$ and a family of charts for all $0<\ep\le\ep_0$,
$1\le N\le\infty$, with the following properties.
\begin{enumerate}
\item The chart in \eqref{sets} embeds a locally invariant manifold
of dimension $N$ at finite rank, modeled on $\R\times W^h$ at
infinite rank. Both the fixed-label curves $t\mapsto\Psi_N(t,\xi)$
and the solution arcs $\Gamma_N^\ep(\xi)$ hit the exit transversely,
and $\Reach_N^\ep\subset\M_N^\ep$. The entrance is a graph $u=H_N^\ep(z)$
over a domain containing $\Ball_N(r/2)$, with
\begin{equation}\label{entry}
 \nn{z_N(0,\cdot)-\id}{C^1}
 +\nn{u_N(0,\cdot)-U_N(b_0+\cdot)}{C^1}\le C\ep
\end{equation}
on $\Ball_N(r)$ in order $h$. Nearby trajectories are tracked
exponentially as in Proposition~\ref{prop:tracking}.
\item At every fixed $0<\ep\le\ep_0$, $\Phi_N\to\Phi_\infty$ uniformly
in $C^1([0,1]\times\Ball(r),(X^h)^2)$. The operators
$(D\Phi_N)^\dagger$
and $D\Phi_N(D\Phi_N)^\dagger$ converge uniformly in operator norm
to their PDE counterparts. The inverse bounds may depend on $\ep$.
\end{enumerate}
\end{main}

\subsection{The joint limit of point sets}
For $\ep=0$ write $\bar v(0)=b_0+\xi$ and follow the reduced equation
\begin{equation}\label{red}
 \bar v_\theta=\Delta\bar v-1+P_N Qg(U_N(\bar v),\bar v,0)
\end{equation}
up to the fold at slow time $T_N(\xi)$. The singular arc
$\Arc_N(\xi)$ follows $(U_N(\bar v),\bar v)$, then the outgoing
fast orbit with $v$ frozen at $\bar v(T_N(\xi))$, ending at $a=\rho$.
The fast orbit in \eqref{fastarc}, constructed using
Lemma~\ref{lem:frozen} in Section~\ref{sec:pass}, approaches
the fold in backward time. Put
\[
 \Sing_N^0=\bigcup_{\xi\in\Ball_N(r)}\operatorname{im}\Arc_N(\xi),
 \qquad \Sing^0=\Sing_\infty^0.
\]
Let $d_{\HH,s}$ denote Hausdorff distance in $(X^s)^2$. Set limits
are understood up to closure. For oriented arcs parametrized on
$[0,1]$ put
\[
 d_{\ord,s}(C_1,C_2)=
 \inf_{\pi}\sup_{0\le w\le1}\nn{C_1(w)-C_2(\pi(w))}s,
\]
where $\pi$ ranges over increasing homeomorphisms of $[0,1]$.
This distance controls the distance between images and matches
endpoints. It also controls slow time by \eqref{clock}.
The exponent in the set error depends on the fast reaction near entry.
Define
\begin{equation}\label{exponent}
 \beta_h=
 \begin{cases}
 1&\text{if $f_{vv}(\cdot,\cdot,0)=0$ near $(u_b,b_0)$},\\
 \min(h,1)&\text{otherwise},
 \end{cases}
 \qquad \lambda_h=\min(\beta_h,2/3).
\end{equation}
In the first case the entrance and an initial regular strip are
taken inside that neighborhood. In all cases take $r$ sufficiently
small after fixing $h,L,f,g,b_0,\rho$.

\begin{main}\label{thm:B}
For the family of Theorem~\ref{thm:A}, $-h\le s\le h$ and $N<\infty$,
\begin{align}
 d_{\HH,s}(\M_N^\ep,\M_\infty^\ep)
 &\asymp d_{\HH,s}(\Reach_N^\ep,\Reach_\infty^\ep)
 \asymp \sup_{\xi\in\Ball(r)}
 d_{\ord,s}(\Gamma_N^\ep(P_N\xi),\Gamma_\infty^\ep(\xi))
 \asymp N^{s-h},\label{rankrate}\\
 d_{\HH,s}(\M_N^\ep,\Sing^0)
 &\asymp d_{\HH,s}(\Reach_N^\ep,\Sing^0)
 \asymp \sup_{\xi\in\Ball(r)}
 d_{\ord,s}(\Gamma_N^\ep(P_N\xi),\Arc_\infty(\xi))
 \asymp \ep^{\lambda_h}+N^{s-h}.\label{joint}
\end{align}
At fixed $N<\infty$ both sets tend to $\Sing_N^0$ as $\ep\downarrow0$.
For $s<h$ both iterated limits and the joint limit are $\Sing^0$.
Over finite ranks the error in \eqref{joint} tends to zero precisely
when $s<h$, $\ep\to0$ and $N\to\infty$ for fixed $s$.

For $N=\infty$ the reached sets and matched arcs have error
$\asymp\ep^{\lambda_h}$ even at $s=h$. The complete chart has
this order for $s<h$. Its distance to $\Sing^0$ in order $h$
stays bounded below by a positive constant.
\end{main}

In particular $N\asymp\ep^{-\lambda_h/(h-s)}$ balances the errors
when $s<h$. To make rank error smaller than the fold delay one needs
$N^{s-h}=o(\ep^{2/3})$ in \eqref{rankrate}. For instance, for a
Neumann $H^2$ ball measured in $L^2$ the two errors in
\eqref{joint} are $\ep^{2/3}$ and $N^{-2}$, of equal order at
$N\asymp\ep^{-1/3}$. The sets in these estimates use
\eqref{sets} with no extra axes.

\subsection{Tangent planes at prescribed slow data}
Let $0<R\le r/4$ and let $w\in W^h$, $\nn wh\le R$. We prescribe
$z(0)=P_Nw$, hence $u(0)=H_N^\ep(P_Nw)$, and take the first hit of
$a=\alpha$, $0\le\alpha\le\rho$. Let $E_N^\ep(\alpha,P_Nw)$ be
the tangent to $\M_N^\ep$ there, including the time direction.
In $(X^h)^2$ set
\begin{equation}\label{gapdef}
 \begin{aligned}
 \widehat E_N^\ep&=E_N^\ep\oplus(\{0\}\times\Pi_N W^h),\qquad
 \gap(E,F)=\nm{\operatorname{pr}_E-\operatorname{pr}_F},\\
 G_N^\ep(\alpha,R)&=\sup_{\nn wh\le R}
 \gap\big(\widehat E_N^\ep(\alpha,P_Nw),E_\infty^\ep(\alpha,w)\big),
 \end{aligned}
\end{equation}
where $\operatorname{pr}$ denotes orthogonal projection.
The two points are matched by their physical slow input, which need
not agree with their chart labels. The same definition at $R=0$
uses the homogeneous input alone.

\begin{main}\label{thm:C}
For the same selection as in Theorems~\ref{thm:A} and~\ref{thm:B}
and each fixed $0<R\le r/4$, uniformly for $0\le\alpha\le\rho$,
\begin{equation}\label{iter}
 \lim_{\ep\downarrow0}\lim_{N\to\infty}G_N^\ep(\alpha,R)=0,\qquad
 \lim_{N\to\infty}\lim_{\ep\downarrow0}G_N^\ep(\alpha,R)=1 .
\end{equation}
One can take $J=\lceil\exp(B/\ep)\rceil$ with $B$ sufficiently
large. In fact $G_N^\ep\to1$ uniformly for $N<J$ as $\ep\downarrow0$.
These conclusions persist if the supremum is restricted by
$|w_j|\le c_j\ep^{4/3}$ for all $j\ge1$, with $c_j>0$ and
$\log^+(1/c_j)=o(j^2)$.
\end{main}

\subsection{How the three proofs use the chart}
In Diagram~\ref{diag:proofs}, $K=N,\infty$ denotes equation rank.
Passage (Proposition~\ref{prop:pass}) and the solution differences
of Construction~\ref{construction} give one chart at each rank.
Lemma~\ref{lem:recover} recovers the labels, \eqref{propagate}
advances the actual orbit and Proposition~\ref{prop:tracking}
gives tracking. Holding the labels fixed instead gives the
parametrizations in \eqref{lift}.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Latex,
 card/.style={draw=ink!60,rounded corners=2pt,align=center,inner sep=4pt,
              fill=ink!3,minimum height=1.08cm},
 use/.style={ink,->,densely dashed,line width=.75pt},
 map/.style={ocean,->,line width=.9pt},
 go/.style={rust,->,line width=1.5pt}]
 \node[card,text width=3.12cm] (p) at (1.86,0)
   {Passage\\Prop.~\ref{prop:pass}};
 \node[card,text width=4.45cm,draw=ocean,fill=ocean!5] (s) at (6.49,0)
   {Construction~\ref{construction}\\$\Psi_K(t,c+x)$};
 \node[card,text width=4cm] (a) at (11.96,0)
   {\textbf{A(1)}\enspace Embedding\\invariance and tracking};
 \draw[use] (p)--(s);
 \draw[use] (s)--(a);
 \node[card,text width=5.95cm] (f) at (3.36,-1.85)
   {\textbf{A(2)}\enspace Fixed labels, fixed $\ep>0$\\
    Add slow axes \eqref{lift}, compare $D\Phi_K$.};
 \node[card,text width=6.64cm] (b) at (10.76,-1.85)
   {\textbf{B}\enspace $\Reach_K^\ep\subset\M_K^\ep$ in \eqref{sets}, no added axes\\
    Compare points and arcs \eqref{rankrate}--\eqref{joint}.};
 \draw[use] (5.2,-.56)--(5.2,-.92)-|(f.north);
 \draw[use] (7.79,-.56)--(7.79,-.92)-|(b.north);
 \node[anchor=west] at (.58,-2.98)
   {\textbf{C}\enspace Physical input at both ranks \eqref{physical}};
 \node[anchor=east,ink] at (14.16,-2.98) {observe each orbit at $a=\alpha$};
 \node (w) at (.9,-3.92) {$w$};
 \node (q) at (2.32,-3.92) {$P_Kw$};
 \node (x) at (6.36,-3.92) {$c_K+x_K(0)$};
 \node (y) at (10.35,-3.92) {$\Psi_K(t,c_K+x_K(t))$};
 \node (e) at (13.67,-3.92) {$\widehat E_K^\ep$};
 \draw[map] (w)--(q);
 \draw[map] (q)--node[above] {$z_K(0,\cdot)^{-1}$}(x);
 \draw[go] (x)--node[above] {\eqref{propagate}}(y);
 \draw[map] (y)--(e);
 \node[card,text width=4.03cm] (zero) at (2.30,-5.79)
   {\textbf{C}\enspace $N\to\infty$ first\\A(2) and paired points\\gap $\to0$ in \eqref{iter}};
 \node[card,text width=4.14cm] (one) at (7.09,-5.79)
   {\textbf{C}\enspace $N<J$, $\ep\to0$\\low mode and\\relative column error\\gap $\to1$ in \eqref{iter}};
 \node[card,text width=4.22cm] (test) at (11.93,-5.79)
   {\textbf{Joint tests}\enspace $N\ge J$\\gap \eqref{test} and relative\\inverse error \eqref{invtest}};
 \draw[ink,densely dashed,thick] (zero.north |- 0,-4.61)--(13.67,-4.61);
 \draw[ink,densely dashed,thick] (e.south)--(13.67,-4.61);
 \foreach \t in {zero,one,test}
   \draw[use] (\t.north |- 0,-4.61)--(\t.north);
 \draw[use] (.44,0 |- f.south)--(.44,-4.83)-|(1.24,0 |- zero.north);
 \draw[use] (.7,-7.06)--(1.53,-7.06) node[right] {uses results};
 \draw[map] (5.29,-7.06)--(6.12,-7.06) node[right,ink] {maps data};
 \draw[go] (9.64,-7.06)--(10.47,-7.06) node[right,ink] {follows an orbit};
\end{tikzpicture}
\diagramcaption{How the same chart enters the three limits (schematic).}
\label{diag:proofs}
\end{figure}

For Theorem~\ref{thm:B} we use Lemmas~\ref{lem:comparison}
and~\ref{lem:rank} for equal-mean comparison and truncation,
together with \eqref{arcerror}. The delay lower bound uses
\eqref{homexit} and \eqref{height}. Only for $\lambda_h=h<2/3$
do we need Lemma~\ref{lem:lag} on the physical entrance ball
$\Ball(r/4)$.

In Theorem~\ref{thm:C} a common $w$ can give different labels
$\xi_K=z_K(0,\cdot)^{-1}(P_Kw)$. Each entrance inverse is
$4/3$-Lipschitz in $X^h$ since
$\nm{D_\xi z_K(0,\xi)-\id}\le1/4$ by \eqref{entry} for all small $\ep$.
At the hits of $a=\alpha$ we evaluate $(D_{t,\xi}\widehat\Psi_K)^\dagger$
in fast time at the current labels. Lemma~\ref{lem:recover} bounds
this inverse uniformly in $K$ for fixed $\ep$. The bound may grow
as $\ep\downarrow0$ because heat flow can shorten a transported column.

For fixed $\ep$ we use $\nn{\Pi_N w}{h-1}=O(N^{-1})$ and
\eqref{level}, then smoothing at positive slow ages to recover
$X^h$ convergence at the hits. In the reverse order of limits,
Lemmas~\ref{lem:pair}--\ref{lem:turn} detect a low mode in a
shortened column, and Lemma~\ref{lem:relative} controls errors
relative to its length.

\section{Passage through a spatially dependent fold}\label{sec:pass}

We need estimates uniform both in the entrance field and in the
projection. To compare a finite and an infinite equation later,
we also allow
\begin{equation}\label{interpolation}
 \PP=P_N+\lambda\Pi_N,\qquad 0\le\lambda\le1,
\end{equation}
in place of $P_N$ in \eqref{eq}, acting on the full spaces. These
operators preserve constants, commute with the heat semigroup and
are contractions at every order. We use the same substitution
in \eqref{ell} and \eqref{red} and denote the resulting singular
arc by $\Arc_\PP$. At $\lambda=0$ the range of $P_N$ is invariant.
No projection property is required at intermediate $\lambda$.
We suppress $\PP$ on the equilibria and the other local functions
in this section.

\subsection{Estimates on the Neumann scale}
The threshold $h>1/2$ gives absolute summability of the Fourier
coefficients of the even extension by Cauchy--Schwarz. In the
convolution for a product one can put the weight of order $h$ on
a largest input frequency at a bounded cost. Young's inequality
then gives the algebra estimate. Interpolation with order zero
and duality give
\begin{equation}\label{mult}
 \nn{w d}i\le C\nn wh\nn di,\quad -h\le i\le h .
\end{equation}
Interpolation here follows by applying the three-lines lemma
to finite matrices conjugated by powers of $(q_j)$ and using
density. We also use
\begin{equation}\label{heat}
 \nn{e^{t\Delta}\Pi_n}{X^i\to X^i}\le e^{-t\mu_n},\qquad
 \nn{e^{t\Delta}}{X^i\to X^{i+l}}\le C_l(1+t^{-l/2})
 \quad(t>0,\ l\ge0).
\end{equation}
Both bounds follow from the multipliers.

On the full space with \eqref{interpolation}, the fast
linearization at $(u_b,b_0,0)$ is $L_{\PP}=\Delta+p_{\rm b}\PP$.
Put
$\PP e_j=\chi_j e_j$, $r_j=\mu_j+|p_{\rm b}|\chi_j$ and
$c_b=\min(|p_{\rm b}|,\mu_1)$. On the retained modes $\chi_j=1$
and on the tail $\chi_j=\lambda$. Thus $r_j\ge c_b>0$ and for every $i$
\begin{equation*}\tag{3.3a}\label{projected}
 \nn{e^{tL_{\PP}}}{X^i\to X^i}=e^{-t\min_j r_j},
 \qquad \nn{L_{\PP}^{-1}}{X^{i-2}\to X^i}
 =\sup_j q_j/r_j\le 1+c_b^{-1}.
\end{equation*}
For finite $N$ the difference from $\Delta+p_{\rm b}$ has norm
$(1-\lambda)|p_{\rm b}|$ on $X^i$, attained on $e_N$. We therefore
keep $\PP$ in $L_{\PP}$.

For smooth scalar functions $D$ on a bounded range and $m\ge h$,
\begin{equation}\label{composition}
 \nn{D(w)-D(0)}m\le C_m\nn wm
\end{equation}
on bounded $X^h$ balls, also for vector inputs. To see this, extend
$D$ smoothly on a larger range and set $S_k=P_{2^k}$,
$D_k=S_{k+1}-S_k$. Telescope the compositions. The $k$th
difference is $A_k D_k w$ with $A_k$ an average of $D'$.
Absolute summability gives
$\|\partial_x^l A_k\|_\infty\le C_l2^{kl}$ for integers $l\ge0$.
Hence
\[
 \nn{D_n(A_kD_k w)}0\le C_l\min(1,2^{(k-n)l})\nn{D_kw}0
\]
by the product rule. For $l>m$ the kernel after weighting by
$2^{(n-k)m}$ is summable. The constant terms are bounded by the
mean value inequality and Cauchy--Schwarz. This proves
\eqref{composition}. Applied to derivatives it gives smooth
composition in $X^h$ by Taylor's formula. The mild equations
therefore have unique local solutions and the usual variational
equations by contraction on continuous paths, with uniform local
time on smaller balls. Interior spatial regularity follows by
successively gaining one derivative in \eqref{heat}.

\subsection{The outgoing fast orbit}
For a fixed $v$, the mean-zero fast modes have a spectral gap even at
contact. To follow $a$ away from its equilibrium we need their
invariant graph. At its equilibria this graph must agree with the elliptic
equation. We write $F_v$ for differentiation in the whole field
$v=b+z$ and $F_b=F_v[1]$ for differentiation in its mean.

\begin{lemma}\label{lem:frozen}
On a common neighborhood in $\R\times X^h$ there is a $C^3$ map
$G(a,v)\in W^h$ with bounded derivatives, $G(a,b)=0$ on constants,
such that
\begin{equation}\label{G}
 \begin{split}
 F(a,v)&=\av{f(a+G(a,v),v,0)},\\
 \Delta G+Q\PP f(a+G,v,0)&=G_a F .
 \end{split}
\end{equation}
All small equilibria are on this graph. Their equation $F=0$ is
$b=\BP(a,z)$, with $\BP_{aa}\ge c>0$. Put
\begin{equation}\label{fold}
 a_f(z)=\arg\min_a\BP(a,z),\qquad b_f(z)=\BP(a_f(z),z),
 \qquad H(v)=b-b_f(z).
\end{equation}
Then $|a_f|+|b_f|\le C\nn zh^2$. For small $H>0$ the attracting
root has the form
\begin{equation}\label{root}
 a_-(v)=a_f(z)-\sqrt H\,D(\sqrt H,z),\qquad
 c\le D\le C,\quad F_a(a_-(v),v)\le-c\sqrt H ,
\end{equation}
with $D$ uniformly Lipschitz.
\end{lemma}

\begin{proof}
Cut off $f(u,v,0)+v$ smoothly in $\nn uh^2/d^2$, keeping it
unchanged up to $d$ in norm and zero beyond $2d$. The resulting
$n(u,v)$ has Lipschitz constant $O(d)$ in $u$ for $\nn vh\le d$.
With $v=b+z$ fixed, solve on $t\le0$
\[
 \begin{aligned}
 A(t)&=a+\int_0^t(-b+\av{n(A+y,v)})\dd l,\\
 y(t)&=\int_{-\infty}^t e^{(t-l)\Delta} Q\PP[-v+n(A+y,v)]\dd l .
 \end{aligned}
\]
For $5\omega<\mu_1$, $\omega>0$, the contraction constant in the
supremum norm with weight $e^{k\omega t}$ is bounded by
$Cd((k\omega)^{-1}+(\mu_1-k\omega)^{-1})$ for $1\le k\le5$.
Choose $d$ small. The linear equations for variations have the
same contraction bound. A product of variations of respective
orders $k_i$ is bounded with weight of index $\sum k_i$, counting
parameter increments as order one. Induction gives bounded
variations of order $k$ in weight $k$. In the Taylor remainder
after linearizing the derivative of order $k-1$ each inhomogeneous
term contains either two differences or a lower Taylor remainder.
It is quadratic in the increment in weight $k+1$. Absorbing the
linear term proves $C^3$ regularity at $t=0$.

Set $G(a,v)=y(0)$. Time translation gives local invariance. The
graph orbit is differentiable in $X^h$ through its mean, hence
\eqref{G} follows from the mild equation. Constant histories include
all equilibria, and for $v=b$ the solution has $y=0$. Now
$F_b(0,0)=-1$, $F_a(0,0)=0$, $F_{aa}(0,0)=2$ and
$F_v(a,b)[z]=0$ for $\av z=0$ by averaging. Thus
$\BP_{aa}(0,0)=2$ and $\BP_z(a,0)=0$ by implicit differentiation.
The claims at the minimum follow. Taylor's formula with integral
remainder factors $\BP-b_f$ by $(a-a_f)^2$ with a positive $C^1$
factor. Inverting the signed square root gives \eqref{root}.
\end{proof}

In \eqref{red} use $U(v)=a_-(v)+G(a_-(v),v)$ and write $T$ for
the first zero of $H(\bar v)$. Put
\begin{equation}\label{contact}
 \begin{aligned}
 v_*&=\bar v(T),\qquad a_*=a_f(Qv_*),\qquad u_*=a_*+G(a_*,v_*),\\
 V_*&=\Delta v_*-1+\PP Qg(u_*,v_*,0),\\
 \kappa&=\tfrac12 F_{aa}(a_*,v_*),\qquad
 \nu=F_v(a_*,v_*)[V_*],\qquad \Lambda=(\kappa\nu)^{1/3}.
 \end{aligned}
\end{equation}
At $v_*$ the fast arc is
\begin{equation}\label{fastarc}
 (a+G(a,v_*),v_*),\qquad a_*\le a\le\rho .
\end{equation}
Indeed $F(a,v_*)\asymp(a-a_*)^2$ for $a>a_*$, so the backward
orbit remains local and tends to the fold. Any such local orbit
has a bounded past and solves the history equations in the proof of
Lemma~\ref{lem:frozen}, by integrating the fluctuation from $-\infty$.
Thus \eqref{fastarc} is independent of
the extension used there.

\subsection{Uniform passage and speed}
The orbit estimates allow the initial fast field to vary independently.
Only the comparison of the entire arc with the singular arc needs
preparation. Set $\eta=\ep^{1/3}$. Write $\Ai$ for the Airy
function decaying at $+\infty$ and $\zeta_A$ for the least positive
zero of $\Ai(-\,\cdot\,)$. The first pole of
$W(\Lambda\tau)$, where $W(s)=\Ai'(-s)/\Ai(-s)$, is at
$\tau=\zeta_A/\Lambda$.

\begin{prop}\label{prop:pass}
For small fixed $d_u,d_v>0$ consider data
\begin{equation}\label{startball}
 v(0)=\bar v(0)=b_0+z_0,\qquad
 \nn{z_0}h\le d_v,\qquad \nn{u(0)-u_b}h\le d_u .
\end{equation}
Uniformly for \eqref{interpolation}, $b_0/2<T<2b_0$ and
$\kappa,\nu\asymp1$. The positive-parameter orbit has a transverse
first exit $t_e$ with $\dot a(t_e)\ge c_\rho>0$. There is a fixed
$\theta_b\in(0,b_0/4)$ on the regular attracting strip such that
from $\theta_b$ through exit,
\begin{equation}\label{velocitycone}
 p=a_\theta\ge c>0,\qquad q=y_\theta,\quad \nn qh\le d_1 p,
 \qquad \nn{z_\theta}h\le d_1 .
\end{equation}
Here $d_1$ may be made arbitrarily small by shrinking the data
bounds and then $\ep_0$. On compact intervals of $\tau$ separated
from and before the first pole, at $\theta=T+\eta^2\tau$,
\begin{equation}\label{inner}
 \begin{aligned}
 (a-a_*)/\eta&=\frac{\Lambda}{\kappa}
          \frac{\Ai'(-\Lambda\tau)}{\Ai(-\Lambda\tau)}+o(1),\\
 (v-v_*)/\eta^2&=\tau V_*+o_{X^h}(1),\qquad
 \ep t_e=T+\eta^2(\zeta_A/\Lambda+o(1)).
 \end{aligned}
\end{equation}
If $\nn{u(0)-U(v(0))}h\le C_0\ep$, the solution arc $\Gamma^\ep$
and the singular arc $\Arc_{\PP}(z_0)$ of \eqref{red}, \eqref{fastarc}
satisfy
\begin{equation}\label{arcerror}
 d_{\ord,h}(\Gamma^\ep,\Arc_{\PP}(z_0))\le C\ep^{\lambda_h}.
\end{equation}
\end{prop}

\begin{proof}
We estimate the fluctuations first. We then obtain the incoming
velocity, follow the attracting root to the fold scale, and
match the two outgoing passages.

\step{1}{Interior bounds}
While the means are in a small box and $\theta\le3b_0$, subtraction
of the constant reaction and the gap $\mu_1$ give
\begin{equation}\label{fluc}
 \nn{y(t)}h\le C e^{-ct}\nn{y(0)}h+
 C\int_0^t e^{-c(t-l)}\nn{z(l)}h\dd l .
\end{equation}
We absorbed the small multiplier $f_u$. In the slow mild equation
the source is bounded by $C(\nn yh+\nn zh)$. Gronwall in slow time
gives $\nn yh+\nn zh\le C(d_u+d_v)$, justifying the smallness used
in \eqref{fluc}. For the reduced equation $\nn{QU(v)}h\le C\nn zh$
by Lemma~\ref{lem:frozen}, so the same slow bound holds.

On intervals separated from zero slow time the fluctuation bounds
hold at any fixed higher order, with constants depending on the
separation. Indeed apply \eqref{heat} on successive interior
intervals in the respective time variables, gaining one derivative
each time. The gap makes the fast convolution integrable over long
intervals. For the reduced equation use $\Delta QU=-Q\PP f$ and
\eqref{composition}. In particular $\nn{z_\theta}h\le C(d_u+d_v)$
there. Before a small fixed positive slow age both heights remain
positive by \eqref{fold}. Thereafter on both paths
\[
 -3/2\le H_\theta=-1-Db_f(z)[z_\theta]\le-1/2 .
\]
Thus the reduced solution exists up to the asserted $T$ and has a
limit at $T$ in every fixed higher order by the velocity bound and
interpolation. By \eqref{root} the reduced mean is uniformly
$1/2$-H\"older near $T$, so $\bar v_\theta$ is uniformly continuous
there in $X^h$. Since $F_v(0,0)[V]=-\av V$ and $\av{V_*}=-1$,
both coefficients in \eqref{contact} are close to one.

\step{2}{Initial relaxation and the sign of the velocity}
On a short fixed slow interval near $b_0$ write $M_d$ for
multiplication by $d$. In the equation for $u-U(v)$ the fast
operator is $L_\PP+\PP M_d$, with $d$ the average of
$f_u(\cdot,v,\ep)-p_{\rm b}$ between $U(v)$ and $u$. While $u,v$
are close to $u_b,b_0$, respectively, \eqref{mult} gives
$\nn{\PP M_d}{X^h\to X^h}<c_b/2$. Hence the decay rate is at least
$c_b/2$ by \eqref{projected} and Duhamel's formula. The forcing is
$O_{X^h}(\ep)-\ep DU[v_\theta]$, where, at $(U(v),v,0)$,
\[
 DU[v_\theta]=-(\id+L_\PP^{-1}\PP M_{f_u-p_{\rm b}})^{-1}
                 L_\PP^{-1}\PP(f_v v_\theta).
\]
The first inverse is bounded by a Neumann series on $X^h$,
since $\nn{L_\PP^{-1}}{X^h\to X^h}\le1/c_b$ and the same small
multiplier bound applies. By \eqref{projected} it suffices to
bound $f_v v_\theta$ in $X^{h-2}$. We have $\nn{v_\theta}{h-2}\le C$.
For $h\ge1$ use \eqref{mult}. For $h<1$ in the affine case of
\eqref{exponent}, $f_v$ depends only on $U(v)$, bounded in
$X^{h+2}$ by \eqref{ell}. Apply \eqref{mult} with algebra order $h+2$.

In the remaining case $h<1$, we first estimate $v$ in $X^{2-h}$.
The gain of $2-2h$ derivatives in the slow mild equation costs at
most $C(1+\theta^{h-1})$ by \eqref{heat}. Thus
\[
 \nn{v_\theta}{-h}+\nn{f_v v_\theta}{-h}+\nn{DU[v_\theta]}h
 \le C(1+\theta^{h-1})
\]
by \eqref{mult} and $X^{-h}\subset X^{h-2}$. This singularity is
integrable, so we may start at positive time and pass to zero
in the mild equation. In all cases
\begin{equation}\label{strip}
 \nn{u-U(v)}h\le C e^{-ct}\nn{u(0)-U(v(0))}h+
                 C\ep^{\beta_h}(1+t)^{\beta_h-1}.
\end{equation}
For the second term split the convolution with
$l^{\beta_h-1}$ at $t/2$. Its integral in slow time is $O(\ep)$.
These bounds continue the solution through the chosen strip,
where $a$ stays negative by smallness of the strip and the
initial perturbation.

Fix $\theta_b$ with room on both sides inside the strip. At
$\theta_b/4$ interior regularity gives $\nn{u_\theta}h\le C/\ep$.
The equation
\begin{equation}\label{speed}
 (u_\theta)_t=\Delta u_\theta+\PP(f_u u_\theta+f_v v_\theta)
\end{equation}
gives the same stable operator for $u_\theta-q_{\rm b}/p_{\rm b}$,
now with $d=f_u-p_{\rm b}$. Its source
$\PP[(f_u-p_{\rm b})q_{\rm b}/p_{\rm b}-(f_v-q_{\rm b})+f_v z_\theta]$
is arbitrarily small from $\theta_b/4$ to the end of the strip
by Step~1 if we first shorten the strip and then reduce the data
bounds and $\ep_0$.
The initial contribution at $\theta_b/2$ is at most
$C\ep^{-1}e^{-c_b\theta_b/(8\ep)}$. Hence $u_\theta$ is close to
$q_{\rm b}/p_{\rm b}>0$ there.

In the remaining box write $m=\nn qh$. Since $f_u(0,0,0)=0$,
\eqref{mult} and \eqref{composition} give
$\nn{M_{f_u}}{X^h\to X^h}\le\delta$ for some $\delta<\mu_1/4$.
While $p>0$, \eqref{speed} and the heat gap imply
\[
 \dot p\ge-\delta p-C d_2 m+1/2,\qquad
 D_t^+m\le-(\mu_1-\delta)m+C d_2(p+1)
\]
with $d_2=C'(d_u+d_v)$, since the nonconstant
multipliers and $z_\theta$ are $O(d_2)$. For prescribed small
$d_1$ the upper derivative of $m-d_1p$ is negative at $m=d_1p$
when $d_2$ is sufficiently small. In this cone $\dot p>0$ at a
sufficiently small positive lower boundary. This proves
\eqref{velocitycone} as long as the solution stays in the box.
On the reduced branch $a_-(\bar v)$ also increases after
$\theta_b/2$, since $F_v[\bar v_\theta]\ge1/2$ and $F_a<0$.

\step{3}{Distance to the moving fold}
With $e=y-G(a,v)$, \eqref{G} gives from $\theta_b/4$ onwards
\[
 e_t=\Delta e+(Q-G_a\av{\cdot})\PP(f_u(a+G,v,0)e)
                +O_{X^h}(\nn eh^2+\ep).
\]
The source includes $-\ep G_v[v_\theta]$ and the linear
perturbation has norm less than $\mu_1/2$. Hence
\begin{equation}\label{closefast}
 \nn eh\le C\ep,\qquad \dot a=F(a,v)+O(\ep)
 \qquad(\theta\ge\theta_b/2).
\end{equation}
Write $d=H(v)$. Up to $d=D_0\eta^2$ with $D_0$ sufficiently large,
\begin{equation}\label{trackroot}
 |a-a_-(v)|\le C\ep/d .
\end{equation}
Indeed by \eqref{root} the upper fast derivative of the absolute
error $w$ is at most $-c\sqrt d\, w+Cw^2+C\ep/\sqrt d$.
At $w=C_1\ep/d$ the negative term dominates for $C_1$ large and
then $D_0$ large. This increasing barrier starts above the error
by \eqref{strip}.

Up to the earlier of this endpoint and $T$, comparison of square
roots in \eqref{root} gives
$|a_-(v)-a_-(\bar v)|\le C\nn{v-\bar v}h/\sqrt d$.
By \eqref{strip}, \eqref{trackroot} and the slow integral equation,
\begin{equation}\label{closeslow}
 \nn{v-\bar v}h\le C\ep(1+|\log d|).
\end{equation}
In Gronwall's inequality the integral of $d^{-1/2}$ is bounded and
that of $d^{-1}$ costs $O(1+|\log d|)$. The barrier endpoint occurs
before $T$, since otherwise \eqref{closeslow} would imply
$H(v(T))=o(\eta^2)$. Its distance in slow time from $T$ is
$\asymp D_0\eta^2$.

\step{4}{The inner solution and the exit}
Set $X=(a-a_*)/\eta$, $\tau=(\theta-T)/\eta^2$. At $\tau=-D$
for fixed $D$ larger than a suitable multiple of $D_0$,
\[
 X=-\sqrt{\nu D/\kappa}+O(D^{-1})+o_D(1),\qquad
 (v-v_*)/\eta^2=-D V_*+o_D(1).
\]
Indeed Taylor expansion of $F(a_-(\bar v),\bar v)=0$ and uniform
continuity of $\bar v_\theta$ give the leading root. Its change
under \eqref{closeslow} is $O_D(\ep|\log\ep|/\eta)$ before scaling.
On bounded intervals where $X$ remains bounded,
$\nn{v-v_*}h=O_D(\eta^2)$. By the higher spatial bounds
$\nn{\Delta(v-v_*)}h=o(1)$, and therefore
$v_\theta=V_*+o_{X^h}(1)$. By \eqref{closefast},
\[
 X_\tau=\kappa X^2+\nu\tau+o(1).
\]
For the Airy quotient we have $W'=W^2+s$ and
$W(-D)=-\sqrt D-1/(4D)+O(D^{-5/2})$ by the Airy asymptotics
\cite[\S9.7(ii), (9.7.5)--(9.7.6)]{DLMF}. Its first pole at
$\zeta_A$ is simple, with $W(s)\sim1/(\zeta_A-s)$
\cite[\S9.9(i)]{DLMF}. The asymptotics give $W'>0$ for sufficiently
negative $s$. At a zero of $W'$ one would have $W''=1$, so
$W'>0$ all the way to the pole.

Compare $X$ with $(\Lambda/\kappa)W(\Lambda\tau)$.
On $[-D,-D_1]$ with $D_1$ fixed large, their sum is bounded
above by $-c\sqrt{-\tau}$ by \eqref{trackroot} and the root
expansion. The initial discrepancy contributes at most
$C D^{-1}\exp[-c'(D^{3/2}-D_1^{3/2})]$ in the limit at $-D_1$.
The integrated $o(1)$ tends to zero at fixed $D$. Letting
$D\to\infty$ and applying continuous dependence gives the first
two expansions in \eqref{inner}.

At $a-a_*=K\eta$ for large fixed $K$ the slow time is within
$C\eta^2$ of $T$. During an additional slow time at most
$C_2\eta^2/K$ we have $\nn{v-v_*}h\le C(1+C_2/K)\eta^2$.
Since $F(a,v_*)\ge c(a-a_*)^2$, \eqref{closefast} gives
$\dot a\ge c'(a-a_*)^2$ by fixing $C_2>2/c'$ and then $K$ large.
Integration continues the solution to $\rho$ within this interval.
We have taken $|a_*|<\rho/4$. The bound on $\dot a$ gives
transversality and the sign in \eqref{velocitycone} gives first
passage. Letting $K\to\infty$ proves the exit time expansion.
The same estimates allow a small fixed increase in $\rho$.

\step{5}{Matching at equal means}
For prepared data the equal-time errors on the initial strip are
$O(\ep^{\beta_h})$ by \eqref{strip} and the slow equation, improving
to $O(\ep)$ at fixed positive slow ages there. Match at equal times
up to $\theta_b/2$ and at equal fast means from $\theta_b$ onwards.
The starting time shift at $\theta_b$ is $O(\ep)$ by the reduced
speed bound. Linear interpolation of the change of time in between
costs $O(\ep)$ since the reduced fields are Lipschitz there.
Diagram~\ref{diag:means} shows the two comparisons.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[font=\small,x=1cm,y=1cm,>=Latex]
 \draw[axis] (0,0)--(12.36,0) node[right] {$a$};
 \draw[axis] (0,0)--(0,3.83) node[above] {$\theta=b_0-b$};
 \draw[ink!70,dotted] (0,2.54) node[left] {$T$}--(7,2.54);
 \draw[ink!70,dotted] (7,0) node[below,ink] {$a_*$}--(7,3.28);
 \draw[ink!70,dotted] (11.55,0) node[below,ink] {$\rho$}--(11.55,3.6);
 \draw[branch,flow=.78] (1.58,0) .. controls (3,1.78) and (5.3,2.54) .. (7,2.54);
 \draw[branch,flow=.72] (7,2.54)--(11.55,2.54);
 \draw[trajectory,flow=.15,flow=.89] (.82,0)
        .. controls (2.51,2.55) and (5.39,3.24) .. (7,3.28)
        .. controls (8.8,3.37) and (10.13,3.42) .. (11.55,3.44);
 \draw[ink!65,densely dashed] (0,.87) node[left,ink] {$\theta_b/2$}--(2.431,.87);
 \draw[ink!65,densely dashed] (0,1.74) node[left,ink] {$\theta_b$}--(2.478,1.74);
 \draw[<->,ink,thick] (1.283,.62)--(2.151,.62);
 \node[anchor=west] at (2.36,.60) {equal time};
 \draw[<->,ink,thick] (4.63,2.111)--(4.63,2.847);
 \node at (4.63,1.38) {equal mean};
 \draw[ink,thin,dotted] (4.63,1.63)--(4.63,2.11);
 \draw[<->,ink,thick] (9.42,2.54)--(9.42,3.386);
 \node[anchor=west] at (9.57,2.99) {$O(\eta^2)$};
 \node[ocean] at (9.25,2.14) {frozen fast arc};
 \node[ocean] at (8.57,1.02) {reduced arc};
 \draw[ocean,thin] (7.87,1.24)--(6.47,2.517);
 \node[rust] at (5.64,3.72) {positive $\ep$};
 \fill[ocean] (7,2.54) circle (2pt);
\end{tikzpicture}
\diagramcaption{Equal times up to $\theta_b/2$, equal means from $\theta_b$ (schematic, time axis not to scale, offsets enlarged).}
\label{diag:means}
\end{figure}

To justify the late comparison, until $d=D_0\eta^2$ the fast mean
is below $a_*$ by \eqref{trackroot}--\eqref{closeslow}, since the
reduced root is lower by order $\sqrt{T-\theta}$ near contact.
At a given actual mean $a$ on this part,
\[
 |b-\BP(a,z)|\le
 C\big(\sqrt d\,|a-a_-(v)|+|a-a_-(v)|^2\big)
 \le C\ep/\sqrt d\le C\eta^2 .
\]
From the barrier endpoint to $a_*$ we have $|a-a_*|\le C_{D_0}\eta$
by monotonicity and $\nn{v-v_*}h\le C_{D_0}\eta^2$. Taylor
expansion at the minimum gives the same residual estimate.
Replacing $v$ by $\bar v$ at the same time, extended constantly
after $T$, costs $O_{D_0}(\eta^2)$. For fixed $a$ the function
$\av{\bar v}-\BP(a,Q\bar v)$ has derivative at most $-1/2$ on
$[\theta_b/2,T]$ and vanishes at the matched reduced time. This bounds the
time shift by $C_{D_0}\eta^2$, allowing also an excess beyond $T$
of order $\eta^2$. Use \eqref{closefast} and Lipschitz continuity
of $G$ at equal means. For $a\ge a_*$ the time remains within
$C_{D_0}\eta^2$ of $T$, so \eqref{fastarc} gives the same field
error. The two matchings meet continuously in oriented arc
parameters. With $D_0$ fixed this proves \eqref{arcerror}.
\end{proof}

We use one particular homogeneous solution to anchor the manifold.
Let
\begin{equation}\label{hom}
 \dot A=f(A,b_0-\ep t,\ep),\qquad A(0)=a_i,\quad
 f(a_i,b_0,\ep)=\ep q_{\rm b}/p_{\rm b},\qquad a_i=u_b+O(\ep).
\end{equation}
The root near $u_b$ is unique. Writing $T_\alpha^A$ for the time
when $A=\alpha$, Proposition~\ref{prop:pass} gives
\begin{equation}\label{homexit}
 \ep T_\rho^A=b_0+\eta^2(\zeta_A+o(1)).
\end{equation}
Here $\kappa=\nu=1$. In fact $\dot A/\ep$ is bounded below by a
positive constant throughout the passage. Its derivative is
$f_u\dot A/\ep-f_v$ and $-f_v\ge1/2$. We extend $A$ a short
fixed time to the left of zero, where $\dot A=O(\ep)$.

\section{Uniform comparison and attraction}\label{sec:comparison}

The intrinsic error in \eqref{arcerror} would mask the effect of a
very large Galerkin rank. We compare positive-parameter orbits
directly. We then show how much of the initial fast displacement
can be removed by choosing a nearby orbit on an entrance graph.
Finally we examine the stronger requirement that normal
contraction dominate the possible growth of the inverse
tangent map.

\subsection{Variation of the time at a prescribed mean}
Let two solutions of \eqref{eq} satisfy \eqref{startball}, at rank
$N$ and at infinite rank, with initial distance $d$ in $(X^s)^2$.
Write
\begin{equation}\label{defcost}
 D=d+N^{s-h-2},\qquad -h\le s\le h .
\end{equation}
If the projections coincide, take $D=d$. We measure time
differences in slow units here.

\begin{lemma}\label{lem:comparison}
The oriented distance of the two solution arcs is at most $CD$.
There is a common level $a_c<0$ on the regular strip such that
at equal fast mean $\alpha\in[a_c,\rho]$,
\begin{equation}\label{level}
 |\theta_1-\theta_2|+\nn{y_1-y_2}s+\nn{v_1-v_2}s+
 |\dot a_1-\dot a_2|\le CD .
\end{equation}
\end{lemma}

\begin{proof}
Interpolate the data linearly and the equations by
\eqref{interpolation}. Let $\delta$ denote differentiation in
$\lambda$ at fixed time and $Z=\delta z$. The extra sources are
$\Pi_N f,\ep\Pi_N g$, zero for equal projections. On any interval
their mild contributions are bounded in $X^s$ by
\begin{equation}\label{tailforce}
 CN^{s-h}\int_0^\infty
 (e^{-\mu_Nt}+\ep e^{-\ep\mu_Nt})\dd t\le C'N^{s-h-2}.
\end{equation}
Both sources have zero mean. On the initial strip use $L_\PP$
from \eqref{projected}. The tail kernel in \eqref{tailforce}
still bounds its semigroup on $\Pi_N X^s$ since $r_j\ge\mu_j$.
By \eqref{mult} we can absorb $\PP M_{f_u-p_{\rm b}}$ in $X^s$
as in the proof of \eqref{strip}. Thus
$\sup_{l\le t}\nn{\delta u(l)}s\le C(D+\sup_{l\le t}\nn{Z(l)}s)$.
Gronwall in slow time bounds both suprema by $CD$, without any
sign assumption on a time derivative. Choose $a_c$ on the
homogeneous reduced orbit strictly after $\theta_b$ and before
the end of the strip. By reducing the data bounds, \eqref{strip}
and the positive speed give a first crossing of this level in
that same interval for every interpolated solution.

Restart at $\theta_b$ with $p,q$ as in \eqref{velocitycone}. At a
fixed mean the time variation is $-\sigma$ and the fast fluctuation
variation is $Y$, where
\[
 \sigma=\delta a/p,\qquad Y=\delta y-q\sigma .
\]
We keep $Z$ at equal time. Subtracting \eqref{speed} times $\sigma$
from the fast variation and putting
$B=f_u Y+f_v[Z+(1-z_\theta)\sigma]$ gives
\begin{equation}\label{variation}
 \begin{aligned}
 \dot\sigma&=\av B/p,\\
 \dot Y&=\Delta Y+Q\PP B-(q/p)\av B+\Pi_N f,\\
 \dot Z&=\ep\{\Delta Z+\PP Q[g_u(Y+(p+q)\sigma)+g_v Z]+\Pi_N g\}.
 \end{aligned}
\end{equation}
Here and in \eqref{tailforce} we omit the $\Pi_N$ sources
when the equations coincide. On $[\theta_b,\ep t_e]$ in slow time
we have $f_v$ close to $-1$ and $\nn{z_\theta}h\le d_1$
by \eqref{velocitycone}. Thus $\av{f_v(1-z_\theta)}\le-c$ there.
Also $|\av{f_u Y}|\le C(d_u+d_v)\nn Ys$ by $\av Y=0$ and
$\nn{Qf_u}h\le C(d_u+d_v)$. With stars denoting running suprema
from $t_b=\theta_b/\ep$, the first equation gives
\[
 \sigma^*\le C(D+Z^*)+C(d_u+d_v)Y^*,\qquad
 \int_{t_b}^t e^{-c\int_l^t p(r)^{-1}\dd r}\frac{\dd l}{p(l)}
 \le 1/c .
\]
The gap on nonconstant fast modes, \eqref{tailforce} and the
smallness of $f_u$ and $q/p$ give $Y^*\le C(D+Z^*+\sigma^*)$.
Absorption and the slow equation now yield
\[
 Z^*(t)\le CD+C\int_{\theta_b/\ep}^t
        \ep(1+p(l))(D+Z^*(l))\dd l .
\]
The integral of $\ep p$ is the increase of $a$. Thus all three
suprema are $O(D)$ by Gronwall. At equal mean the slow fluctuation
variation is $Z-z_\theta\sigma$, also $O(D)$.

Transversality gives differentiable crossing times locally in
$\lambda$. Integrating these estimates over $\lambda$ proves
\eqref{level}, including the speed since $\dot a=\av f$. To join
the comparisons, interpolate linearly in slow time between
$\theta_b$ and the respective crossings of $a_c$. The shift is
$O(D)$ and both velocities in slow time are bounded on this
regular subinterval by \eqref{speed} and the interior estimates.
\end{proof}

The restart matters for rough data. With $d_*=d_u+d_v$,
Step~1 and the slow smoothing estimate in Step~2 of
Proposition~\ref{prop:pass} give, for $\theta>0$ on the initial strip,
\[
 |\av{f_v z_\theta}|\le \nn{Q f_v}h\nn{z_\theta}{-h}
 \le C d_*^2(1+\theta^{\min(h-1,0)}).
\]
Indeed the slow fluctuation and its source have size $O(d_*)$ in
$X^h$, and $\Delta z\in X^{-h}$ costs at most $(2-2h)_+$ derivatives
of $z$ beyond $h$. Since $f_v$ is close to $-1$, for $h\ge1$
and small data we have $\av{f_v(1-z_\theta)}\le-c$ from entry,
using the $X^h,X^{-h}$ pairing at $\theta=0$.
For $1/2<h<1$ the power is sharp. Take the PDE with
$f=u^2-v+v^2$, $g=0$, $u(0)=u_b$, $z_0=d\unit j$ for fixed
$0<d<d_v$. Then
\[
 \av{f_v(1-z_\theta)}
 =-1+2(b_0-\theta)+2d^2\mu_j q_j^{-h}e^{-2\mu_j\theta}.
\]
At $\theta=\mu_j^{-1}$ the last term has order $d^2\theta^{h-1}$,
so even smooth individual data admit no common initial sign bound.

\subsection{Tracking after a small adjustment of the slow input}
The following estimate uses only the entrance graph. The auxiliary
spectral cutoff in its proof is independent of the cutoff $J$ used
to construct the manifold.

\begin{prop}\label{prop:tracking}
Suppose $H_N^\ep$ is uniformly Lipschitz on $\Ball_N(r/2)$ with
$\nn{H_N^\ep(0)-u_b}h=O(\ep)$. For sufficiently small fixed
$r',d_0>0$ let $\nn{z(0)}h<r'$ and
$d=\nn{u(0)-H_N^\ep(z(0))}h\le d_0$.
There is an orbit $(\widetilde u,\widetilde v)$ from the graph with
\[
 \nn{\widetilde z(0)-z(0)}h\le C\sqrt\ep\,d,\qquad
 \nn{(u,v)(t)-(\widetilde u,\widetilde v)(t)}h\le C e^{-ct}d
\]
through the earlier hit. The hit times in fast units and the exit
fields in order $h$ differ by at most $C e^{-c'/\ep}d$.
\end{prop}

\begin{proof}
Take $0<b_*<b_0/2$ small and $t_*=(b_0-b_*)/\ep$.
On $[0,t_*]$, by \eqref{strip}, \eqref{trackroot} on constants,
$p_A(t)=f_u(A(t),b(t),\ep)\le-c_1\sqrt{b_*}$ with $c_1$
independent of $b_*$. Choose $I_*$ so that
$\alpha=\ep(\mu_{I_*-1}+\mu_{I_*})/2\sim c_1\sqrt{b_*}/4$.
Put $P=P_N P_{I_*}$, $P'=P_N-P$ and use
$\nm r_*=\sup_{0\le t\le t_*}e^{\alpha t}\nn{r(t)}h$
for differences of paths.
Backward integration on $P$ and forward integration on $P'$ in
the slow fluctuation equation have bounds
\[
 \frac{\ep}{\alpha-\ep\mu_{I_*-1}},\qquad
 \frac{\ep}{\ep\mu_{I_*}-\alpha},
\]
both $O_{b_*}(\sqrt\ep)$. The forward fast integral for
$\Delta+p_A(t)$ has bound $C/\sqrt{b_*}$.

Keep $p_A(t)$ in the linear part. In the remaining reactions
replace $u-A$ and $z$ separately by smooth radial truncations
inside a small fixed neighborhood. Thus the remaining fast term
has Lipschitz constants $\delta,C$ in the two fields, with
$\delta$ arbitrarily small for fixed $b_*$. The slow feedback has
bounded Lipschitz constants. Extend the entrance by projecting its
argument onto a smaller closed ball. For the difference $r$ of
the given solution and the desired graph orbit impose
\[
 Pr_v(t_*)=0,\qquad P'r_v(0)=0,\qquad
 r_u(0)=u(0)-H_N^\ep(z(0)-Pr_v(0)).
\]
In the integral equations the two component differences of outputs
are bounded by
\[
 C_{b_*}(\delta\nm{\delta r_u}_*+\nm{\delta r_v}_*),\qquad
 C_{b_*}\sqrt\ep(\nm{\delta r_u}_*+\nm{\delta r_v}_*).
\]
The first bound includes the entrance slope. A large fixed weight
on the slow norm, then small $\delta,\ep$, give contraction. Hence
$\nm{r_u}_*+\nm{r_v}_*\le C_{b_*}d$ and
$\nm{r_v}_*\le C_{b_*}\sqrt\ep\,d$.

For small $r',d_0$ the adjusted input lies in the original domain.
To remove the truncations, use the negative $p_A$ on the graph
orbit. The running supremum of $\nn{\widetilde u-A}h$ is bounded by
$C_{b_*}(r'+\sqrt\ep\,d+\ep+\sup\nn{\widetilde z}h)$ until it
leaves the neighborhood. The slow equation and Gronwall bound both
suprema by $C_{b_*}(r'+\sqrt\ep\,d+\ep)$. This precludes a first
departure, and the difference estimate does the same for the
given orbit.

Fix a reaction Lipschitz bound $C_2$ through a slightly enlarged
exit, independent of $b_*$. Choose $b_*$ at the outset with
$2 C_2 b_*<c_1\sqrt{b_*}(b_0-b_*)/16$. By \eqref{inner} and
$T=b_0-b_f(Qv_*)$, both hits have $|\ep t_e-b_0|<b_*/2$ for
small data and $\ep$. Over the remaining at most $2b_*/\ep$
units of fast time the bound becomes
$C_{b_*}d\exp(-\alpha t_*+2C_2 b_*/\ep)\le C e^{-ct}d$.
Near exit $\dot a$ is bounded below. The equation and
\eqref{velocitycone} also give
\begin{equation*}\tag{4.4a}\label{speedupper}
 |\dot a|=|\av f|\le C,\qquad
 \nn{\dot y}h\le d_1|\dot a|,\qquad
 \nn{\dot v}h\le\ep(1+d_1).
\end{equation*}
The time to the later hit is therefore $O(e^{-c'/\ep}d)$ in fast
units, with the same bound for the difference of exit fields.
\end{proof}

\subsection{A restriction on normal domination}
The slow adjustment in Proposition~\ref{prop:tracking} uses only
modes below a cutoff of order $\ep^{-1/2}$. This scale also occurs
if one asks for normal contraction to dominate all tangential
contraction. To relate the question to the splitting of
\cite[(20), (29)]{E}, consider locally invariant $C^1$ graphs of
$(u,\Pi_K v)$ over $P_K v$ at rank $N\ge K$, with $K$ finite.
Along an orbit on the graph let $T(t)$ be the linearized flow
from time zero on its tangent spaces and $R(t)$ the induced flow
on the quotient by those spaces. Use order $h$ throughout. Write
$u_-(b)$ for the negative homogeneous root of $f(u,b,0)=0$ and
$\gamma(b)=-f_u(u_-(b),b,0)$.

\begin{prop}\label{prop:dom}
Suppose the graphs have uniformly bounded slopes and contain
homogeneous solutions starting at $b=b_0$, $a(0)\to u_b$ as
$\ep\downarrow0$, over a common incoming interval of positive
slow length. If $\nm{R(t)}\nm{T(t)^{-1}}\le C$ throughout this
interval, then for any sufficiently short fixed slow length
$\theta_0>0$ in it,
\begin{equation}\label{domrate}
 \limsup_{\ep\downarrow0}\ep\mu_{K-1}
 \le \frac1{\theta_0}\int_0^{\theta_0}
                        \gamma(b_0-\theta)\dd\theta <\gamma(b_0).
\end{equation}
For fixed $\ep>0$ and $t>0$, suppose the slopes are uniformly
bounded and the homogeneous solutions stay in a common local
box through time $t$. Then $\nm{R(t)}\nm{T(t)^{-1}}\to\infty$
as $K\to\infty$.
\end{prop}

\begin{proof}
The fast constant vector $(1,0)$ has quotient norm at least
$c>0$ by the slope bound. Along a homogeneous orbit its image
is a multiple of that vector, since $Q$ removes constants. Thus
\[
 \nm{R(t)}\ge c\exp\left(\int_0^t f_u(a(l),b(l),\ep)\dd l\right).
\]

In reversed slow time the linearized flow on the base has generator
$-\Delta+B$ with $\nm B\le C_0$ by the same slope bound. Start
at the final time in a unit vector of frequency $K-1$. Write
$r$ for the norm in that frequency and $s$ for the norm on
the other base modes. While $r>0$ we have
\[
 r'\ge\mu_{K-1}r-C_0(r+s),\qquad
 D^+s\le\mu_{K-2}s+C_0(r+s).
\]
For large $K$ the spectral gap exceeds $4C_0$, so $s\le r$
persists. Hence $\nm{T(t)^{-1}}\ge c e^{\ep t(\mu_{K-1}-2C_0)}$.
This proves the fixed-parameter claim by boundedness of $f_u$.

On the short incoming strip, scalar contraction gives
$|a-u_-(b)|\le C(e^{-ct}|a(0)-u_b|+\ep)$. Thus $f_u$ differs
from $-\gamma(b)$ by $o(1)$ uniformly. Multiply the two lower
bounds, take logarithms at $t=\theta_0/\ep$ and divide by $t$.
Bounded ranks give zero in the limit superior along such
subsequences. Finally the smooth root expansion in $\sqrt b$
gives $\gamma'(b)=1/\sqrt b+O(1)>0$ for small $b$.
\end{proof}

Proposition~\ref{prop:dom} concerns graphs over the current
slow modes on the strip. For the open manifolds we will retain
some coordinates from an earlier time and use the tracking
estimate in Proposition~\ref{prop:tracking}.

\section{A choice of the open manifold}\label{sec:construction}

A slow Fourier coefficient with decay rate $\omega_j=\ep\mu_j$
can leave a much larger trace in a mode of rate below $\omega_j$.
We select the entrance by prescribing zero terminal change in each
such mode when adding the $j$th slow coordinate. The prescription
is made for an actual solution difference. To pose it even
for points with no bounded local past we first extend the equations.

\subsection{An extension preserving frequency tails}
Write $\mathcal H^i=X^i\times W^i$, $w=(u,z)$. Fix a small $d>0$
in the reaction neighborhood and then choose the sections and
data bounds small enough in terms of $d$. For a single field $w$ (either component)
define
\begin{equation}\label{cutoff}
 (\mathcal D w)_k=w_k\chi(\nn{P_{k+1}w}h^2/d^2),
\end{equation}
where $0\le\chi\le1$ is smooth, one up to $1$ and zero from $4$
onwards. A change in the tail now leaves lower coefficients
unchanged. With projections on both fields put
\begin{equation}\label{extended}
 \begin{aligned}
 D&=\diag((\mu_k)_{k\ge0},(\omega_j)_{j\ge1}),\\
 \mathcal F(t,w)&=(f(\mathcal D u,b(t)+\mathcal D z,\ep),
                  \ep Qg(\mathcal D u,b(t)+\mathcal D z,\ep)),\\
 \dot w&=-D w+\mathcal F_N(t,w),\qquad \mathcal F_N=P_N\mathcal F .
 \end{aligned}
\end{equation}
We use an extended interval. Both $t$ and the observation time
$\tau$ below are in fast units, with
\begin{equation}\label{interval}
 -\beta\le t\le\Tend=3b_0/\ep,\qquad
 0\le\tau\le T_o=5b_0/(2\ep).
\end{equation}
From here on $E$ in an estimate denotes $e^{C/\ep}$, with $C$
independent of $J,N$ and $0<\beta\le1$. We allow finitely many
increases of $C$. This convention matters when choosing $J$ in
Section~\ref{sec:embedding}.

The extension also gives a small off-diagonal coefficient when
the rates are close but the frequencies are far apart.

\begin{lemma}\label{lem:cutoff}
The source $\mathcal F$ on $\mathcal H^h$ is smooth and bounded
with bounded derivatives. For $-h\le i\le h$ its first two field
derivatives are bounded into $\mathcal H^i$ with one argument in
$\mathcal H^i$ and the others in $\mathcal H^h$. If any argument
is supported at frequencies at least $j$, then the output at
frequency $k\le j/2$, in units of order $i$, satisfies
\begin{equation}\label{remote}
 q_k^{i/2}|(\mathcal F^{(m)}[v_1,\ldots,v_m])_k|
 \le C j^{-h}\nn{v_1}i\prod_{\ell>1}\nn{v_\ell}h
 \qquad(m=1,2)
\end{equation}
for $i\ge0$. For $i<0$ this holds when $k\ge\gamma j$ with an
additional factor $C\gamma^{-|i|}$. The bounds hold also for a
partial time derivative, and on slow rows they gain a factor $\ep$.
\end{lemma}

\begin{proof}
The prefixes contributing to \eqref{cutoff} or its derivatives
are nested with norm at most $2d$. Thus the sum of $q_k^h w_k^2$
over their active indices is at most $4d^2$. A weak argument $p$
inside a derivative of the cutoff costs at most
$C q_k^{(h-i)/2}\nn pi$ by Cauchy--Schwarz on the prefix. This
is canceled by the change of output weight. If $p$ occurs as an
exterior coefficient, sum $q_k^i p_k^2$ instead. Taylor's formula
with the next derivative bound in the sum proves Fr\'echet
differentiability. Each differentiated cutoff involving a tail
argument vanishes below $j$.

Use \eqref{mult} for the composition. In a convolution group
together a factor carrying the tail and, separately, all remaining
factors. At output $k\le j/2$ the two input frequencies have
comparable absolute values at least $j/2$. Their norms are bounded
at orders $h,i$ in some order. Since $h+i\ge0$, Cauchy--Schwarz
gives $Cj^{-h-i}$ times the input norms before the output weight.
This gives \eqref{remote}. Partial time differentiation acts only
on $b(t)$.
\end{proof}

\subsection{The starting solutions and the added coordinates}
Let $J$ be large, $J_N=\min(J,N)$ and $\beta=J^{-2h-6}$.
For $c\in\Ball_{J_N}(2r)$ let $B^N(t,c)$ solve \eqref{extended} from
\begin{equation}\label{starter}
 B^N(-\beta,c)=\big(U_N(b_0+c)+A(-\beta)-u_b,c\big).
\end{equation}
The short past interval gives time differentiability at the
entrance even after adding the high coordinates. For $c=0$ this
is the homogeneous solution of \eqref{hom} as long as it remains
in the original neighborhood.

In \eqref{initialB} we take the $C^1$ norm in $c$ at order $h$.
In \eqref{varB} and \eqref{Bdiff}, $-h\le i\le h$ and the base
point remains in $\Ball_{J_N}(2r)$. We measure $D_c B^N$ from
$P_{J_N}W^i$ to $\mathcal H^i$ and compare the two ranks at the
same $c$ in \eqref{Bdiff}.
\begin{align}
 \nn{B^N(0,\cdot)-(U_N(b_0+\cdot)+a_i-u_b,\id)}{C^1}
      &\le C\beta(1+J^2),\label{initialB}\\
 \sup_t\nn{D_c B^N}{i\to i}+\sup_{t\ge1/2}\nn{\partial_t B^N}h
      &\le E,\qquad \sup_t\nn{\partial_t B^N}h\le E(1+J^2),
       \label{varB}\\
 \sup_t\nn{B^N(t,c)-B^\infty(t,c)}i&\le E N^{i-h-2}.
       \label{Bdiff}
\end{align}
Indeed $U_N$ and its first variations on bounded strong inputs
are bounded in $X^{h+2}$ by \eqref{ell}. Applying
$\nn{(e^{-tD}-\id)w}h\le t\nn{Dw}h$ at \eqref{starter} proves
\eqref{initialB}, also for the variations. The bound on the
derivative at order $i$ follows from the elliptic inverse and
\eqref{mult}, then Gronwall on \eqref{extended}. The initial velocity costs $C(1+J^2)$ by \eqref{starter}, and
its variational equation has bounded coefficients and source
$\mathcal F_{N,t}$. In the interior we can instead gain two
derivatives in successive heat integrals, using that
\eqref{cutoff} preserves higher bounds.
For a common slow field $v$ near $b_0$ the elliptic estimate is
\begin{equation*}\tag{5.8a}\label{ellrank}
 \nn{U_N(v)-P_NU_\infty(v)}i+\nn{\Pi_NU_\infty(v)}i\le C N^{i-h-2}
 \qquad (P_Nv=v).
\end{equation*}
Indeed $U_\infty$ is bounded in $X^{h+2}$. By \eqref{mult} the
residual from inserting $P_NU_\infty$ in \eqref{ell} costs at most
$C\nn{\Pi_NU_\infty}i$ in $X^i$. On the retained space invert
$\Delta+p_{\rm b}$ and absorb the small multiplier as in
\eqref{projected}. Now \eqref{tailforce} and Gronwall on the paths
give \eqref{Bdiff}. At fixed $\ep,J$ the
convergence also holds in $C^1$ in time and labels in order $h$,
since the initial velocities converge by \eqref{ell} and the limiting
paths and variations for the closed label ball form compact families.

For the rest of the construction write $x=\sum_{j\ge J} x_j\unit j$
in $X^h$ units, with $s_j=(0,\unit j)$, also denoting the slow
row by $s_j$. Use $\lambda_l$ for the rate of row $l$ in $D$ and
omit absent rows. The arguments of the chart are $(\tau,c+x)$.

\begin{construction}\leavevmode\label{construction}
Start with $B_{J-1}=B^N(\cdot,c)$ and for $J\le j<N$ put
$B_j=B_{j-1}+Y_j$, where
\begin{equation}\label{increment}
 \begin{aligned}
 \dot Y_j&=-D Y_j+\mathcal F_N(t,B_{j-1}+Y_j)-\mathcal F_N(t,B_{j-1}),\\
 (Y_j)_{s_j}(\tau)&=x_j,\\
 (Y_j)_l(-\beta)&=0 &&(\lambda_l\ge\omega_j,\ l\ne s_j),\\
 (Y_j)_l(\Tend)&=0 &&(\lambda_l<\omega_j).
 \end{aligned}
\end{equation}
Set
\begin{equation}\label{chart}
 \begin{aligned}
 \Psi_N(\tau,c+x)&=(0,b(\tau))+B^N(\tau,c)+(0,x)+\mathfrak R_N(\tau,c+x),\\
 \mathfrak R_N(\tau,c+x)&=\sum_{J\le j<N}(Y_j(\tau)-x_j s_j).
 \end{aligned}
\end{equation}
In particular $z_N=(B^N)^z+x+\mathfrak R_N^z$ at $\tau$.
For $N\le J$ the sum is empty and $x=0$.
\end{construction}

In Figure~\ref{fig:bc} each arrow starts at the datum for its
row. Only finitely many rows have smaller rate than $\omega_j$.
All nonprescribed rows of equal or higher rate integrate forward.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \draw[axis] (-.2,0)--(8.3,0) node[right] {$t$};
 \foreach \xx/\name in {0/{-\beta},3.2/{\tau},7.9/{T_{\Box}}}{
  \draw[ink!50,dashed] (\xx,-.08)--(\xx,3.36);
  \node[below] at (\xx,-.09) {$\name$};}
 \draw[trajectory,->] (7.9,2.9)--(0,2.9);
 \fill[rust] (7.9,2.9) circle (2pt);
 \node[rust,above] at (5.8,2.93) {zero terminal change};
 \node[anchor=east] at (-.28,2.9) {$\lambda_l<\omega_j$};
 \draw[branch,->] (3.2,1.85)--(0,1.85);
 \draw[branch,->] (3.2,1.85)--(7.9,1.85);
 \fill[ocean] (3.2,1.85) circle (2.25pt);
 \node[ocean,above,fill=white,inner sep=2pt] at (3.2,1.94)
   {$(Y_j)_{s_j}(\tau)=x_j$};
 \node[anchor=east] at (-.28,1.85) {slow row $s_j$};
 \draw[->,iris,line width=1pt] (0,.8)--(7.9,.8);
 \fill[iris] (0,.8) circle (2pt);
 \node[iris,above] at (1.67,.84) {zero initial change};
 \node[anchor=east] at (-.28,.8) {$\lambda_l\ge\omega_j,\ l\ne s_j$};
\end{tikzpicture}
\caption{Integration directions for the solution difference in \eqref{increment} (schematic).}
\label{fig:bc}
\end{figure}

\subsection{Near coincidence of diffusion rates}
Fix $\ep<1/16$. For $j$ large, the interval
$|\lambda-\omega_j|<d_\ep j$ with $d_\ep=c\ep$ sufficiently
small contains no other slow rate and at most one fast rate.
Indeed the slow gaps are $\ep\mu_1(2j\pm1)$ and the fast gaps
near $\omega_j$ have order $\sqrt\ep\,j$. Call this exceptional
fast row $f_j$ if present. Its index lies between
$\sqrt\ep\,j/2$ and $j/2$. Write $O_j$ for projection onto the
remaining rows, excluding $s_j,f_j$. Define
\begin{equation}\label{K}
 \begin{aligned}
 \alpha_h&=\min(h,1),\qquad \delta_h=\alpha_h-\tfrac12>0,\\
 K_{lj}&=(j+|\lambda_l-\omega_j|)^{-1}
                     +j^{-\alpha_h}{\bf1}_{l=f_j},\qquad
 P_j^Y(t)=e^{\omega_j(t-\tau)}Y_j(t).
 \end{aligned}
\end{equation}
The weight in \eqref{K} preserves both zero boundary data and the
value at $\tau$. For a single row we use $|\cdot|_i$ to denote its
magnitude in units of order $i$.

\begin{lemma}\label{lem:single}
For $J$ sufficiently large, each problem \eqref{increment} has
a unique mild solution on \eqref{interval} for any continuous
preceding path. For $-h\le i\le h$ it satisfies
\begin{equation}\label{single}
 \begin{aligned}
 \sup_t\nn{P_j^Y(t)}i&\le E q_j^{(i-h)/2}|x_j|,\\
 \sup_t\nn{P_j^Y(t)-(P_j^Y(t))_{s_j}s_j}i
    &\le E j^{-\alpha_h} q_j^{(i-h)/2}|x_j|,\\
 \sup_t|(P_j^Y(t))_l|_h&\le E K_{lj}|x_j|\qquad(l\ne s_j).
 \end{aligned}
\end{equation}
In the first line at $i=h$ the constant can be taken independent
of $\ep$.
\end{lemma}

\begin{proof}
The weighted equation has diagonal entries $-(\lambda_l-\omega_j)$.
Its source at $P$ is
\[
 e^{\omega_j(t-\tau)}\big[\mathcal F_N(t,B+e^{-\omega_j(t-\tau)}P)
                                     -\mathcal F_N(t,B)\big],
 \qquad B=B_{j-1}.
\]
Its Lipschitz bounds are those of $\mathcal F_{N,w}$, including
$E j^{-h}$ from $s_j$ to $f_j$ by \eqref{remote}. On each of the
two scalar rows solve with its own unknown in that row and trial
values elsewhere. The diagonal exponential is at most one in the
specified direction. Scalar Gronwall bounds the response to an
added source by $E$ times its integral norm. Integrate the trial
source on $O_j$ in the prescribed directions, at cost
$2/(d_\ep j)$ in supremum norm. The differences of the three
outputs, in the order $s_j,f_j,O_j$, are bounded in the
supremum of order $i$ by the matrix
\begin{equation}\label{matrix}
 E\begin{pmatrix}0&1&1\\j^{-\alpha_h}&0&1\\
                   j^{-1}&j^{-1}&j^{-1}\end{pmatrix}
\end{equation}
acting on the corresponding input differences. In the maximum norm with weights
$1,H,H^2$, the row sums are at most
$E(H^{-1}+H^{-2})$, $E(Hj^{-\alpha_h}+H^{-1})$ and
$E(H^2+H+1)/j$. Choose $H=16E$, then $J$ sufficiently large,
so all three are below $1/2$.

This gives a fixed point in order $h$. At order $i$ the only datum
has size $D_j=q_j^{(i-h)/2}|x_j|$, so the same inequalities give
$\sup_t\nn{P_j^Y}i\le E D_j$. In \eqref{matrix} the last row now
gives $\sup_t\nn{O_jP_j^Y}i\le E j^{-1}D_j$. Substitution in the
middle row gives $\sup_t|(P_j^Y)_{f_j}|_i\le E j^{-\alpha_h}D_j$.
This proves the second bound in \eqref{single}. On each row of
$O_j$ the integral costs at most $|\lambda_l-\omega_j|^{-1}$
so the third bound follows at $i=h$. Finally the slow
row has coefficient bounded by $C\ep$ and input from the other
rows bounded by $C\ep E j^{-\alpha_h}|x_j|$ at order $h$.
With $E J^{-\alpha_h}\le1$ scalar Gronwall on an interval of
length $O(1/\ep)$ gives the uniform constant.
\end{proof}

For $m\ge J$, \eqref{single} and Cauchy--Schwarz give
\begin{equation}\label{sum}
 \nn{\sum_{j\ge m}(Y_j(\tau)-x_j s_j)}i
      \le E m^{i-h-\delta_h}\nn xh .
\end{equation}
All sums stop at $N-1$ in finite dimension. For $t\ge\tau$ the
distinguished components lie on orthogonal rows and are bounded by
$C e^{-\omega_j(t-\tau)}|x_j|$. Thus $\sum Y_j(t)$ converges
uniformly on $[\tau,\Tend]$ for each input. Its sum added to $B^N$
solves \eqref{extended} by the forward mild equation. There is
no need to sum the paths at $t<\tau$.

For derivatives of the sum the estimate on a single column no
longer has the factor $|x_j|$. We use instead
\begin{equation}\label{rowsum}
 \left(\sum_l\left(\sum_{j\ge m}K_{lj}\right)^2\right)^{1/2}
                   \le E\,m^{-\delta_h}\log(2m).
\end{equation}
Indeed each exceptional row occurs for at most $C_\ep$ indices
$j$, by the slow gaps. Its total contribution is bounded by
$E(\sum_{j\ge m}j^{-2\alpha_h})^{1/2}$. For the first term
of $K_{lj}$ put $r_l=\sqrt{\lambda_l/(\ep\mu_1)}$. These numbers
have bounded multiplicity on unit intervals. If $r_l<m/2$ the
inner sum is at most $E/m$. Otherwise the ranges $j<r_l/2$ and
$j>2r_l$ contribute at most $E/r_l$ together, and inside the
middle range the summand is at most $E/[r_l(1+|j-r_l|)]$.
Squaring and summing gives \eqref{rowsum}.

\subsection{Differentiating at the current section}
The preceding path in \eqref{increment} can be very large before
$\tau$. A shifted derivative uses only the gap to the preceding
slow rate in that part of the interval. We give also a weak norm
version for later use at a prescribed physical input.

\begin{lemma}\label{lem:jets}
On $[0,T_o]\times\Ball_N(2r)$ the remainder $\mathfrak R_N$ is $C^1$.
At these base points we have, for every $m\ge J$,
\begin{equation}\label{jet}
 \nn{D_\xi\sum_{m\le j<N}(Y_j(\tau)-x_js_j)}{P_NW^i\to\mathcal H^i}
 \le E m^{-\delta_h}\log(2m),\qquad -h\le i\le h .
\end{equation}
For $i<h$ the derivative extends by density in the direction variable.
For $\tau\ge1$ the time derivative of the tail has the same bound
in order $h$. On the entire interval the latter estimate holds with
a constant depending also on $J,\beta$. For fixed $\ep,J,\beta$,
$\widehat\Psi_N\to\Psi_\infty$ uniformly in $C^1$ in order $h$ on
$[0,T_o]\times\Ball(2r)$. The limiting derivatives are uniformly
continuous there.
\end{lemma}

\begin{proof}
We first differentiate in finite dimension, estimate the response
on the three blocks of \eqref{matrix}, and sum before passing to
infinite rank.

\step{1}{Shifted sources}
Vary $(\tau,c,x)$ in a direction $(\delta\tau,c',x')$ of norm at most
one in order $i$, taking $i=h$ if $\delta\tau\ne0$. For any path $V=V(t,\tau,c,x)$ put
\[
 \partial V=D_{(\tau,c,x)}V[\delta\tau,c',x']+\delta\tau\partial_t V,\qquad
 Z_j=e^{\omega_j(t-\tau)}\partial Y_j .
\]
This varies the path at fixed $t-\tau$, so that $Z_j(\tau)$
is the derivative of the evaluation at $t=\tau$. Put
\[
 L_k=1+\sup_t e^{-\omega_k(\tau-t)_+}\nn{\partial B_k(t)}i,\qquad
 d_j^-=|\delta\tau|e^{-\omega_j(\beta+\tau)} .
\]
For a single step write $B=B_{j-1}$ and $F_0=\mathcal F_N$.
The equation for $Z_j$ has diagonal $-D+\omega_j$,
coefficient $F_{0,w}(t,B+Y_j)$ and additional source
\begin{equation}\label{jetsource}
 S=e^{\omega_j(t-\tau)}\big[
 (F_{0,w}(t,B+Y_j)-F_{0,w}(t,B))\partial B
 +(F_{0,t}(t,B+Y_j)-F_{0,t}(t,B))\delta\tau\big].
\end{equation}
The distinguished datum is $x'_j$. At either fixed endpoint $l$
the prescribed zero components have derivative data given by the
same components of
$\delta\tau\,e^{\omega_j(l-\tau)}[F_0(l,B+Y_j)-F_0(l,B)]$.
The unbounded diagonal drops out on these rows since $Y_j$ there
is zero. These calculations are justified by differentiating the
contraction on the original interval, where the moving endpoint
in the distinguished scalar integral contributes evaluation of a
continuous integrand.

With $L=L_{j-1}$, Lemma~\ref{lem:cutoff} and \eqref{single} give
\begin{equation}\label{jsbound}
 \nn Si\le C L
 \begin{cases}
 e^{-(\omega_j-\omega_{j-1})(\tau-t)},& t\le\tau,\\
 |x_j|,&t\ge\tau .
 \end{cases}
\end{equation}
For $t\le\tau$ we bound the two Jacobians separately and use
$\nn{\partial B}i\le L e^{\omega_{j-1}(\tau-t)}$. For $t\ge\tau$
we use the mean value formula, with $\partial B$ in order $i$
and $P_j^Y$ in order $h$. The past integral costs $EL/j$. In the future the $f_j$ row has the better bound
$E L|x_j| j^{-\alpha_h}$ by \eqref{remote} on the distinguished
part of $P_j^Y$ and \eqref{single} on its remainder.
On slow rows \eqref{jsbound} gains $\ep$. The past and future
boundary vectors have norms at most $Cd_j^-$ and $C|\delta\tau||x_j|$.
The terminal bound on $f_j$ gains $E j^{-\alpha_h}$.

\step{2}{Linear response}
Let $H_O$ be the diagonal propagation of the endpoint data on
$O_j$, and put $A_Z=\sup_t\nn{Z_j(t)}i$. The integral estimates
used in \eqref{matrix} yield
\begin{align}
 \nn{H_O(t)}i&\le C d_j^-e^{-d_\ep j(t+\beta)}
       +C|\delta\tau||x_j|e^{-d_\ep j(\Tend-t)},\label{edge}\\
 \sup_t\nn{O_j Z_j-H_O}i&\le(E/j)(A_Z+L).\label{Oblock}
\end{align}
On each of these rows one may replace $E/j$ by $E K_{lj}$.
Writing $a_s,a_f$ for the two scalar suprema in units of order $i$,
scalar Gronwall gives
\[
 \begin{aligned}
 a_f&\le E\left(d_j^-+j^{-\alpha_h}(a_s+L)
                      +\int\nn{O_jZ_j}i\dd t\right),\\
 a_s&\le C\big(|x'_j|q_j^{(i-h)/2}+|x_j|L+a_f\big)
       +E L/j+C\ep\int\nn{O_jZ_j}i\dd t .
 \end{aligned}
\]
Here the constant at $|x_j|L$ is uniform because the slow
coefficient and its source contain $\ep$ and
$\ep(\Tend+\beta)$ is bounded. The integral of \eqref{edge} is
at most $(E/j)(d_j^-+|x_j|)$. Absorbing small coefficients gives
$A_Z\le E L$. More precisely, \eqref{edge}--\eqref{Oblock}
then give $\int\nn{O_j Z_j}i\dd t\le E L/j$, so
$a_f\le E(d_j^-+j^{-\alpha_h}L)$. Substituting this into the
slow row gives
\begin{equation}\label{jetrows}
 \begin{aligned}
 a_s&\le C\big(|x'_j|q_j^{(i-h)/2}+|x_j|L\big)
                  +E(j^{-\alpha_h}L+d_j^-),\\
 \sup_t|(Z_j-H_O)_l|_i&\le E K_{lj}L+
            E{\bf1}_{l=f_j}d_j^-\qquad(l\ne s_j).
 \end{aligned}
\end{equation}
The same bounds for source responses apply with averaged
Jacobians satisfying Lemma~\ref{lem:cutoff}.

\step{3}{Summation}
For $k\ge j$, recovering $e^{-\omega_k(\tau-t)_+}\partial Y_j$
from $Z_j$ multiplies it by
\[
 e^{-(\omega_k-\omega_j)(\tau-t)_+-\omega_j(t-\tau)_+}\le1.
\]
In particular the future term in \eqref{edge} becomes at most
$C|\delta\tau||x_j|e^{-d_\ep j(\Tend-T_o)}$. Put
$L_k^*=\max_{J-1\le l\le k}L_l$ and
$D_*=1+L_{J-1}+\sum_{j\ge J}d_j^-$.
The distinguished rows are orthogonal. The other rows sum by
\eqref{rowsum}. We obtain from \eqref{jetrows}
\begin{equation}\label{gresum}
 L_k^*\le E D_*+E J^{-\delta_h}\log(2J)L_k^*
          +C\left(\sum_{j=J}^k |x_j|^2(L_{j-1}^*)^2\right)^{1/2}.
\end{equation}
Absorb the middle term and square. Iteration gives
$(L_k^*)^2\le E D_*^2\exp(C\nn xh^2)$ uniformly in $k,N$.
The constant in the last exponential is independent of $\ep$.

If $\delta\tau=0$, \eqref{varB} gives $D_*\le E$. For $\tau\ge1$ the
same holds since the initial $J^2$ cost for $t<1/2$ is multiplied
by at most $e^{-\omega_{J-1}/2}$ and $\sum e^{-\omega_j}\le E$.
Otherwise $\beta>0$ gives finiteness. At $t=\tau$ the distinguished
variation equals $x'_j$, which cancels in the remainder. Summing
the other bounds from $m$ gives \eqref{jet}, using also the
exponential tails in \eqref{edge}.

\step{4}{The limit of the derivatives}
For a fixed finite number of steps the parameters vary in compact
finite-dimensional sets after closing the balls. At each step
insert the projections of the infinite-rank solution into the
finite equations. It depends continuously on the parameters by
the contraction argument. Thus its tails and the tails of
its sources tend uniformly to zero by compactness.
Scalar Gronwall and the contraction \eqref{matrix} then give
uniform convergence of the paths. Starting with \eqref{varB}, solve the shifted linear equations
successively at infinite rank, with \eqref{jetsource} and the
endpoint data. They have unique continuous solutions by
\eqref{matrix}. Insert their projections into the corresponding
finite equations. For fixed $j$ all exponential factors are bounded. By the
same compactness, now including the unit sphere of directions,
and the linear response estimates, these variations converge.
This argument constructs the derivatives of the evaluations
without requiring time differentiability of an infinite sum
in the past. Uniform convergence of values and derivatives for
each finite prefix, \eqref{sum} and \eqref{jet} prove the claimed
$C^1$ limit after adjoining the slow identity. The uniform limit
of the finite-prefix derivatives is uniformly continuous.
The weak derivative bounds pass first on strong directions and
then by density.
\end{proof}

\subsection{Comparing the finite and infinite constructions}
We will need both a rank estimate for common labels and its
improvement when the labels are supported below $N/2$. The latter
will measure the effect of prescribing the physical input.

\begin{lemma}\label{lem:rank}
For $N\ge J$, $\xi\in\Ball_N(2r)$, uniformly in $0\le\tau\le T_o$,
\begin{equation}\label{match}
 \nn{\Psi_N(\tau,\xi)-\Psi_\infty(\tau,\xi)}i\le E N^{i-h-1},
 \qquad -h\le i\le h .
\end{equation}
If $J\le m\le N/2$ and $\xi=P_m\xi$, the bound improves to
$E N^{i-h-2}$.
\end{lemma}

\begin{proof}
Let $\delta$ denote the difference of the two constructions, with
absent rows extended by zero. For $J\le j<N$ put
\[
 b_j^*=\sup_t\nn{\Pi_N(P_j^Y)^\infty(t)}i,\qquad
 M_k=\sup_t e^{-\omega_k(\tau-t)_+}\nn{\delta B_k(t)}i .
\]
The omitted rows have rates at least $\omega_N$ and zero data
at $-\beta$ for each added difference. Project the weighted
source, using \eqref{single} at $h$, to find
\begin{equation}\label{omit}
 b_j^*\le E N^{i-h}\frac{|x_j|}{N^2-j^2},\qquad
 \sum_{J\le j<N} b_j^*\le E N^{i-h-1}
\end{equation}
by Cauchy--Schwarz and $N^2-j^2\ge N(N-j)$.

On retained rows first vary $Y_j$ at fixed preceding path using
the mean value formula. This gives an averaged Jacobian and
forcing bounded by $C b_j^*$ from the omitted rows. Next vary
the preceding path with $Y_j^\infty$ fixed. The source is the
first term in \eqref{jetsource} averaged along the segment of
preceding paths, with $\partial B$ replaced by $\delta B_{j-1}$.
It satisfies \eqref{jsbound} with $M_{j-1}$ in place of $L$,
including the improved $f_j$ bound from \eqref{remote} and the
slow factor $\ep$. The retained boundary differences vanish.

Split off the linear response to the omitted rows. With zero
boundary data, the estimates leading to \eqref{edge}--\eqref{jetrows}
bound each scalar response by $E b_j^*$ and the $O_j$ response
by $E b_j^*/j$. Indeed the new source costs $E b_j^*$ in each
scalar integral and $E b_j^*/j$ off the two rows, with the same
absorption as in \eqref{matrix}. For the remaining response apply
\eqref{jetrows} with $x'_j=d_j^-=0$ and $L=M_{j-1}$.
Thus \eqref{gresum} holds for the running maxima of $M_k$ with
additive term $E(M_{J-1}+\sum b_j^*)$ in place of $E D_*$.
Now $M_{J-1}\le E N^{i-h-2}$ by \eqref{Bdiff}, so squaring and
iterating with \eqref{omit} proves \eqref{match}. All subsequent
steps have zero distinguished data and vanish by uniqueness.

For a label supported below $m\le N/2$ one has
$b_j^*\le E N^{i-h-2}|x_j|$ for the active steps. The distinguished
and exceptional rows of the omission response sum in squares by
bounded multiplicity. The other retained rows cost $E b_j^*/j$
in norm by \eqref{Oblock}, summable by Cauchy--Schwarz. For the
omitted rows sum before estimating. At any prefix $k<m$ their
total is $\Pi_N B_k^\infty$ up to sign. Its initial norm is
$O(N^{i-h-2})$ by \eqref{ell} and \eqref{increment}, and the
full extended source is bounded in order $h$ even in the past.
Forward integration on the tail costs at most $E N^{i-h-2}$.
The weights of $M_k$ are at most one. Thus the additive term in
\eqref{gresum} is now at most $E N^{i-h-2}$. Absorption, squaring
and iteration give the improvement.
\end{proof}

\section{Embedding and invariance of the chart}\label{sec:embedding}

The preceding construction provides the values and derivatives of
a parametrization. To prove Theorem~\ref{thm:A} we must recover
its coordinates and verify that the actual forward orbit stays
inside the domain. The terminal conditions recover the starting
coordinates, while the current high modes give the remaining ones.

\subsection{Choice of the starting dimension}
All the preceding bounds denoted by $E$ may be included in one
$E_0=e^{C_0/\ep}$. Indeed the gaps off the two scalar rows cost
at most powers of $\ep^{-1}$, as do the weak normalizations in
\eqref{remote} and row multiplicities in \eqref{rowsum}.
The scalar integrals and starting paths require Gronwall on
length $O(\ep^{-1})$ with bounded coefficients. In \eqref{gresum}
the coefficient under the final iteration is independent of $\ep$.
We include in $E_0$ the finitely many analogous bounds used below
for starting variations and sums on positive time intervals.
Choose $B\ge1$ fixed and
\begin{equation}\label{chooseJ}
 J=\lceil e^{B/\ep}\rceil,\qquad
 E_0^{10}J^{-\delta_h}\log(2J)\le\ep^{10}
\end{equation}
with $B$ sufficiently large to meet the preceding thresholds
and this inequality for all small $\ep$. Constants in estimates
at arbitrarily high spatial orders later on may depend on the
order and need not be included in $E_0$. The bound near the entrance on the partial
time derivative in Lemma~\ref{lem:jets} is excluded from $E_0$.
Only its finiteness at fixed $\ep,J,\beta$ is needed.
We add the slow modes $J\le j<N$ one at a time. For each such $j$
the fast rows with terminal data in \eqref{increment} are exactly
those with $\mu_k<\omega_j$. By Proposition~\ref{prop:costJ} no
common bound with $\ep\log J\to0$ suffices for this rule over
the smooth class.

We first verify \eqref{entry}. At $t=0$ use \eqref{initialB},
\eqref{jet} and $a_i-u_b=O(\ep)$. To replace $c$ by $c+x$
inside $U_N$ observe that
\begin{equation}\label{ell-weak}
 \nn{DU_N(v)p}h+\nn{D^2U_N(v)[p,q]}h
                \le C\nn p{h-1}(1+\nn qh).
\end{equation}
This follows by differentiating \eqref{ell}, applying \eqref{mult}
at $h-1\ge-h$ and inverting the perturbed $\Delta+p_{\rm b}$.
Now $\nn x{h-1}\le C J^{-1}\nn xh$, also for unit variations
of $x$. This proves \eqref{entry}. The slow map fixes zero
and has derivative within $1/4$ of the identity. Inversion by
contraction on a closed subball gives the entrance on $\Ball_N(r/2)$
with
\begin{equation}\label{graphprep}
 \nn{H_N^\ep-U_N(b_0+\cdot)}{C^1(\Ball_N(r/2),X^h)}\le C\ep .
\end{equation}

\subsection{Recovery of the coordinates}
Choose $\lambda_*$ strictly between $\omega_{J-1}$ and $\omega_J$
at distance at least $c\ep J$ from every rate in $D$. Such a point
exists by taking the midpoint of a largest complementary interval,
since the slow gap has length $\asymp\ep J$ and contains a bounded
number of fast rates. Write $P_*$ for the spectral projection of
$D$ below $\lambda_*$ and $Q_*=\id-P_*$. In particular
$P_*Y_j(\Tend)=0$ for all $j\ge J$.

\begin{lemma}\label{lem:recover}
For fixed $\ep$ the maps $\Psi_N$ and their lifts on
$[0,T_o]$ and the corresponding balls of radius $2r$ are
bi-Lipschitz onto their images with constants independent of $N$.
Their differentials have closed complemented ranges.
\end{lemma}

\begin{proof}
For two starting solutions write $V$ for the difference. At
$t=0$, \eqref{initialB} gives
$\nn{P_*V}h\ge\frac12\nn{c_1-c_2}h$ from the low slow rows and
$\nn Vh\le C\nn{c_1-c_2}h$. Thus $\nn{Q_*V}h\le L_0\nn{P_*V}h$
for fixed $L_0>1$. At equality the upper derivative of
$\nn{Q_*V}h^2-L_0^2\nn{P_*V}h^2$ is bounded by
\[
 [-4c\ep J L_0^2+2C(L_0+L_0^2)(1+L_0)]\nn{P_*V}h^2 .
\]
This is negative at nonzero points by \eqref{chooseJ}. The
estimate follows by scalar products in the two blocks, using the
uniform Lipschitz bound of \eqref{extended}. Inside the cone,
$\frac{d}{dt}\nn{P_*V}h\ge-(\lambda_*+C(1+L_0))\nn{P_*V}h$
while the norm is positive. These inequalities preserve the cone
and give
\begin{equation}\label{conelow}
 \nn{P_* V(t)}h\ge\tfrac12 e^{-(\lambda_*+C(1+L_0))t}
                         \nn{c_1-c_2}h .
\end{equation}

Continue two chart points at equal $\tau$ by \eqref{extended}
to $\Tend$. Their low terminal components agree with those of
their starting paths, by forward summability and
\eqref{increment}. The Lipschitz estimate for forward evolution
and \eqref{conelow} bound $\nn{c_1-c_2}h$ by a fixed-$\ep$
multiple of the distance at $\tau$. Now project the slow field
in \eqref{chart} onto $\Pi_J$. The term $D_x\mathfrak R_N$ has
norm below $1/2$ by \eqref{jet}, and \eqref{varB} bounds the
dependence on $c$. This recovers $x$ with a Lipschitz bound.
For unequal times recover $\tau$ from $b_0-\ep\tau$ first and
use the uniform time derivative at fixed $\ep$. The lift simply
appends orthogonal slow coordinates.

The lower Lipschitz estimate passes to the differential by
difference quotients, using continuity at the time endpoints. Its range is closed and has an orthogonal
complement. Projection onto this range at each point followed by
the inverse function theorem gives a local graph, with subspace
topology by the inverse estimate.
\end{proof}

\subsection{Propagation of the high coordinates}
For $\tau\le\tau'\le T_o$ define $x_j(\tau')=(Y_j(\tau'))_{s_j}$.
The difference paths of \eqref{increment} are exactly the ones
obtained by prescribing these components at $\tau'$. This follows
by induction in $j$ and uniqueness in Lemma~\ref{lem:single},
which applies to arbitrary real distinguished data at each finite
step. In particular, applying \eqref{single} at the new observation
time in the slow row equation gives
\[
 |x_j'(\tau')+\omega_j x_j(\tau')|\le C\ep |x_j(\tau')| .
\]
Integrating and using $\omega_j=\ep\mu_j$ with $j\ge J$, we obtain
\begin{equation}\label{propagate}
 \begin{gathered}
 |x_j(\tau')|\le e^{-\omega_j(\tau'-\tau)/2}|x_j|,
 \qquad \nn{c+x(\tau')}h\le\nn{c+x}h,\\
 \text{the forward point at $\tau'$ is }\Psi_N(\tau',c+x(\tau')) .
 \end{gathered}
\end{equation}
The curve $x(\tau')$ is continuous in $W^h$ by dominated convergence.
Here the formula for the point follows by forward summation of
the paths. When $g=0$ each added slow component has precisely
the heat evolution used in Figure~\ref{fig:open}.

\begin{proof}[Proof of Theorem~\ref{thm:A}]
\partlabel{1}
Apply Proposition~\ref{prop:pass} to the starting paths $B^N$ from
time zero with a slightly larger exit level. For sufficiently small
sections and then $r,\ep_0$, these paths stay inside the region of
identity of \eqref{cutoff} with a fixed margin through the larger
crossing. By \eqref{chart}, \eqref{sum} and $\nn xh<2r$ the same
holds for the chart at each such time. The mean at fixed labels
differs from that of $B^N$ by $O(\ep^{10})$, and from time one so
does its partial fast-time derivative by \eqref{jet} and
\eqref{chooseJ}. The early strip stays strictly below $\rho$.
On the late interval \eqref{velocitycone} implies strict increase
at fixed labels and a unique first crossing, before $T_o$.
In a fixed neighborhood of $\rho$ both the partial speed and
the actual speed $\av f$ are bounded below by positive constants,
using also smallness of $x$. This holds for the enlarged chart
and hence at the section boundaries. A one-sided chart at time
zero extends locally as a $C^1$ map, for instance by
$2\Psi_N(0,\xi)-\Psi_N(-t,\xi)$ at $t<0$. This regularity
concerns the chart. Individual solutions starting from its
rough data need only be mild at zero.

The stopped portion is embedded by Lemma~\ref{lem:recover} and
the implicit function theorem. Along \eqref{propagate} the function
$t-\tau_N(c+x(t))$ is continuous and cannot vanish before reaching
the exit. Thus the orbit stays in the domain until its first hit
and the extension solves the original equation there. This proves
local invariance and $\Reach_N^\ep\subset\M_N^\ep$. The entrance
and tracking assertions follow from \eqref{graphprep} and
Proposition~\ref{prop:tracking}.

\partlabel{2}
At fixed $\ep$ use Lemma~\ref{lem:jets} on the common time interval.
Uniform separation before the exit neighborhood and the lower
speed bound there imply uniform convergence of the first hits.
Their derivatives are given by
\[
 D_\xi \tau_N=-D_\xi a_N/\partial_t a_N\quad
 \text{at }t=\tau_N,\qquad a_N=\av{u_N}.
\]
The same convergence holds for these derivatives after precomposition
with $P_N$, by uniform continuity of the limiting derivatives.
The chain rule gives convergence of \eqref{lift}. The coordinate
change $t=\sigma\tau_N(P_N\xi)$ has uniformly bounded inverse
differential at fixed $\ep$. Hence Lemma~\ref{lem:recover} gives a
common lower bound for $D\Phi_N$. Continuity of inversion in
$(D\Phi_N)^*D\Phi_N$ proves the operator assertions.
\end{proof}

\section{Sharp set estimates and the double limit}\label{sec:sets}

The two terms in \eqref{joint} have different origins. An omitted
entrance direction accounts for $N^{s-h}$. For the singular error
$\ep^{\lambda_h}$, the delay of the homogeneous orbit gives a
lower bound of order $\ep^{2/3}$. On rough data the error can
already be larger near entry, even with $O(\ep)$ preparation.

\subsection{A lower bound on the initial strip}
Take $j=j(\ep)$ with $\ep\mu_j\to1$ and a wave $\delta e_j$,
$\delta=d q_j^{-h/2}$, with fixed small $d>0$. Its $X^h$ norm
is $d$ and its mean square is $\delta^2\asymp\ep^h$. Heat flow
removes a fixed fraction of the amplitude in one unit of fast
time. This can separate the orbit from the entire singular family.

\begin{lemma}\label{lem:lag}
Let $1/2<h<1$ and suppose $f_{vv}(\cdot,\cdot,0)$ is nonzero
somewhere in every neighborhood of $(u_b,b_0)$. Fix $0<r'\le r$.
There exist $c>0$ and fluctuations $z_\ep$ in the ball
$\Ball(r')\subset W^h$ centered at zero such that the PDE solution
with $v(0)=b_0+z_\ep$ satisfies
\[
 \dist_{(X^{-h})^2}((u(1),v(1)),\Sing^0)\ge c\ep^h
\]
for each fixed $C_0>0$, all sufficiently small $\ep>0$ depending
on $C_0$, and every $u(0)$ with $\nn{u(0)-U_\infty(v(0))}h\le C_0\ep$.
\end{lemma}

\begin{proof}
For $v=b_0+c_1e_1+c_2e_2$ evaluate $(U_\infty(v),v)$ at
the left endpoint. By \eqref{ell} the derivative at
$(c_1,c_2)=(0,0)$ has columns
$\sqrt2(q_{\rm b}/(\mu_i-p_{\rm b}),1)^{\mathsf T}$, $i=1,2$.
Since $q_{\rm b}\ne0$ and $\mu_1\ne\mu_2$, the image with
$v-b_0\in\Ball(r'/2)$ contains a neighborhood of $(u_b,b_0)$
by the inverse function theorem. Thus we can choose such a
$v^0=b_0+z^0$ with $U^0=U_\infty(v^0)$ and
$B=f_{vv}(U^0,v^0,0)\not\equiv0$.

Let $\mathcal L=\Delta+f_u(U^0,v^0,0)$, $D_0=f_v(U^0,v^0,0)$
and $P=-\mathcal L^{-1}B/2$. This operator $\mathcal L$ is
self-adjoint and strictly negative. Fix $0<d<r'/2$ in the wave
above. Then $z_\ep=z^0+\delta e_j\in\Ball(r')$ since
$\nn{\delta e_j}h=d$. Uniformly on $[0,1]$,
\begin{equation}\label{lagv}
 v(t)=v^0+\delta e^{-\omega_jt}e_j+O_{X^h}(\ep)
\end{equation}
by smoothness of $v^0$ and the slow equation. Here
$\ep=o(\delta^2)$.

For smooth $D_0$, $\nn{D_0e_j}{-1}=O(j^{-1})$ by duality.
The coercive form estimate gives a bounded inverse for
$\mathcal L:X^1\to X^{-1}$. For $0\le l\le1$ Taylor expansion gives
\[
 \nn{U_\infty(v^0+\delta l e_j)-U^0}1=O(\delta/j+\delta^2).
\]
Indeed the term linear in the slow change costs $O(\delta/j)$
in $X^{-1}$, and the other terms cost $O(\delta^2)$ plus a small
multiple of the left side, which we absorb.
With the resulting supremum bound the surviving quadratic term
is $B\delta^2l^2e_j^2/2$ up to $o_{L^2}(\delta^2)$.
Since $e_j^2=1+e_{2j}/\sqrt2$ and $\delta/j=o(\delta^2)$,
\begin{equation}\label{lageq}
 U_\infty(v^0+\delta l e_j)=U^0+\delta^2l^2 P+o_{L^2}(\delta^2).
\end{equation}

The convolution of $\delta e^{-\omega_jt}D_0e_j$ against
$e^{t\mathcal L}$ is $O_{L^2}(\delta/j)$ by the
$Ct^{-1/2}$ bound from $X^{-1}$ to $L^2$ on $0<t\le1$,
from the spectral theorem and form norm equivalence. Heat
contraction in the supremum norm, \eqref{lagv} and the prepared
data first give $\|u-U^0\|_\infty=O(\delta)$. The quadratic
remainder in $L^2$ is thus bounded by
$C(\delta^2+\delta\nn{u-U^0}0)$. Gronwall gives
$\nn{u-U^0}0=O(\delta^2)$, so all quadratic terms involving
$u-U^0$ are $o_{L^2}(\delta^2)$. The oscillatory term $Be_{2j}$
is removed by the same convolution bound. We obtain in $L^2$
\[
 \delta^{-2}(u(t)-U^0)\longrightarrow
 e^{t\mathcal L}P+\int_0^t e^{(t-l)\mathcal L}e^{-2l}B/2\dd l .
\]
In \eqref{lagv} the $O_{X^h}(\ep)$ term changes $U_\infty$
by $O_{X^h}(\ep)=o_{L^2}(\delta^2)$ by the local elliptic
inverse. Thus \eqref{lageq} with $l=e^{-\omega_jt}$ gives
$e^{-2t}P$ for the scaled change of the current equilibrium. Subtraction gives
\[
 \delta^{-2}(u(t)-U_\infty(v(t)))\longrightarrow
 2\int_0^t e^{(t-l)\mathcal L}e^{-2l}P\dd l .
\]
At $t=1$ this is nonzero because the scalar spectral multiplier
is strictly positive and $P\ne0$. Hence the distance from the
current equilibrium in $X^{-h}$ is at least $c\delta^2$.
Any sufficiently close point of $\Sing^0$ lies on the initial
regular branch by its slow mean. Subtract \eqref{ell} at the
two slow fields. By \eqref{mult} the resulting fast operator
is a small perturbation of $\Delta+p_{\rm b}:X^{2-h}\to X^{-h}$
on this strip, so its inverse is uniformly bounded. Thus
\[
 c\delta^2\le \nn{u(1)-U_\infty(v(1))}{-h}
 \le \nn{u(1)-U_\infty(\bar v)}{-h}+C\nn{v(1)-\bar v}{-h}
\]
for every such point $(U_\infty(\bar v),\bar v)$. Since
$\delta^2\asymp\ep^h$, this proves the bound for the whole set.
\end{proof}

\subsection{Proof of the joint estimates}
We first compare the two positive-parameter charts without the
extra axes of \eqref{lift}. The two ranges $N\ge J$ and $N<J$
require different pairings. We then estimate the error of the
singular approximation, prove the matching lower bounds and
treat the endpoint $s=h$.

\begin{proof}[Proof of Theorem~\ref{thm:B}]
\step{1}{Rank error}
For $N\ge J$ use \eqref{match} at $P_N\xi$ and then \eqref{sum}
starting at $m=N$. Restoring the omitted labels changes no earlier
step. Thus at common times
\begin{equation}\label{setbound}
 \nn{\Psi_N(t,P_N\xi)-\Psi_\infty(t,\xi)}s\le C N^{s-h}
\end{equation}
by \eqref{chooseJ}. The mean error alone is at most
$E N^{s-h-\delta_h}$ since the omitted identity is purely slow.
Use these estimates first at $s=\pm h$, then interpolate with
the same pairing. In the exit neighborhood the fixed-label speed
of the mean is bounded below and the full partial time derivative
is bounded by \eqref{speedupper} for $B^N$ and \eqref{jet}
for the remainder.
The crossing times thus differ by at most $CE N^{s-h-\delta_h}$
in fast units. Pair any excess final interval with the opposite
endpoint. This proves the upper bound for the stopped sets in
\eqref{rankrate}. For actual arcs apply Lemma~\ref{lem:comparison}
at time zero with \eqref{setbound}.

For $N<J$ the finite chart consists of solution arcs. Compare
each point of the PDE chart first to $B^\infty(t,c)$ with its
slow mean restored. The cost including the final time adjustment
is $O(J^{s-h}+E J^{s-h-\delta_h})$. Conversely the starting
solutions belong to the chart at $x=0$. At entry the cost of
replacing $c$ by $P_N c$ and the full equation by rank $N$
is $O(N^{s-h})$. Indeed \eqref{initialB} costs $O(J^{-2h-4})$.
At $b_0+P_Nc$ the rank error is $O(N^{s-h-2})$ by \eqref{ellrank}.
The change of input costs $O(N^{s-h})$ by \eqref{mult} and the
elliptic inverse.
Apply Lemma~\ref{lem:comparison} to these starting solutions.
The same entrance comparison for the matched arcs at $\xi,P_N\xi$
includes $x$ and the remainder at zero, of cost $O(J^{s-h})$.
This proves all upper bounds in \eqref{rankrate}.

The PDE graph has an entrance point with slow fluctuation
$(r/4)\unit N$ by Theorem~\ref{thm:A}. Its distance to the
whole finite phase space in order $s$ is at least
$(r/4)q_N^{(s-h)/2}$. This gives all rank lower bounds.

\step{2}{Approximation by singular arcs}
Compare the PDE inlet at $\xi$ with $(U_\infty(b_0+\xi),b_0+\xi)$
using \eqref{entry} and Lemma~\ref{lem:comparison}. Then
\eqref{arcerror} gives the $O(\ep^{\lambda_h})$ bound for the
reached arcs in order $h$. For the whole PDE chart compare with
the starting solution at $c$ as in Step 1. At every fixed $s<h$
the extra cost $C J^{s-h}+O(\ep^{10})$ is $O_s(\ep^{2/3})$ by
\eqref{chooseJ}. The reverse approximation follows from inclusion
of the reached arcs. For finite ranks use \eqref{rankrate} and
the triangle inequality, using just boundedness for the chart
at $s=h$. At fixed $N$ eventually $N\le J$. Then the finite
manifold consists of reached arcs and \eqref{arcerror} and
Lemma~\ref{lem:comparison} give convergence to $\Sing_N^0$
in order $h$.

\step{3}{Two lower bounds for the singular limit}
The singular entrance with label $(r/2)\unit N$ gives the bound
$cN^{s-h}$ against every finite point. For the delay use the
homogeneous orbit at every rank. At exit its mean $b$ is
$-(\zeta_A+o(1))\eta^2$ by \eqref{homexit}. Every singular point
satisfies
\begin{equation}\label{height}
 b\ge b_f(z)\ge-C\nn z0^2\ge-C\nn z{-h}\nn zh .
\end{equation}
Indeed at the minimizing equilibrium $\nn y0\le C\nn z0$ by
the nonconstant elliptic gap and smallness of $f_u$. Average
the Taylor formula about the means. Both linear terms vanish,
so $|f(a,b_f(z),0)|\le C\nn z0^2$. Since $f(a,0,0)\ge0$ and
$f_v\le-1/2$, the middle inequality follows. Thus the homogeneous
exit is at distance at least $c\eta^2$ even in order $-h$.

If $\lambda_h=h<2/3$, apply Lemma~\ref{lem:lag} with $r'=r/4$.
Since the slow entrance fixes zero, \eqref{entry} bounds the
label norm for $z_\ep\in\Ball(r/4)$ by $(4/3)\nn{z_\ep}h<r/3$, and $H_\infty^\ep(z_\ep)$
satisfies the preparation bound by \eqref{graphprep}. Thus the
point at $t=1$ lies in $\Reach_\infty^\ep\subset\M_\infty^\ep$
and has distance at least $c\ep^h$ from $\Sing^0$ in every
order $s\ge-h$ under consideration. By \eqref{rankrate} we
lose at most $CN^{s-h}$ at finite rank. Together with the
independent lower bound $c'N^{s-h}$ this gives the sum in \eqref{joint}
up to a constant.
These estimates apply also to the matched arcs, whose distances
dominate the Hausdorff distance of the reached unions.

\step{4}{Endpoint and order of limits}
For the complete PDE chart take $c=0$, $x=(r/2)\unit J$ at the
fixed-label exit. Its slow coefficient at $J$ has size at least
$r/3$ in order $h$ by \eqref{sum}, while $b\to0$.
For singular points with $|b|<b_0/3$ the slow field is bounded
in $X^{h+1}$ by positive-age smoothing, so that coefficient has
size $O(J^{-1})$. All other singular points are separated by
their mean. This proves the strong lower bound.
Finally, letting $\ep\downarrow0$ at fixed $N$ in \eqref{joint}
gives $d_{\HH,s}(\Sing_N^0,\Sing^0)\asymp N^{s-h}$.
Together with \eqref{rankrate} and Step 2 this proves both
orders of limits and the joint assertion.
\end{proof}

\subsection{How much of the chart is needed in the strong norm?}
The endpoint failure in Theorem~\ref{thm:B} depends on keeping
the entire high-frequency ball at late times. We can retain
neighborhoods of all reached points and quantify the cost of
their width. For a positive $C^1$ function $k=k_\ep$ on $[0,T_o]$
such that
\begin{equation}\label{width}
 k(0)=1,\qquad -\omega_J/2\le(\log k)'\le0,
\end{equation}
restrict the chart to $\nn ch^2+\nn xh^2/k(t)^2<r^2$.
Call the result $\M_N^\ep[k]$. By \eqref{propagate} and \eqref{width},
\[
 \frac{|x_j(t')|}{k(t')}\le
 e^{-(\omega_j-\omega_J)(t'-t)/2}\frac{|x_j(t)|}{k(t)}
 \le \frac{|x_j(t)|}{k(t)}\qquad(t'\ge t,\ j\ge J).
\]
Thus the restriction is open relative to the chart, is locally
invariant and contains $\Reach_N^\ep$.

\begin{cor}\label{cor:width}
For this restriction of the PDE manifold,
\begin{equation}\label{widthcost}
 d_{\HH,h}(\M_\infty^\ep[k],\Sing^0)\asymp
 \ep^{\lambda_h}+\sup_{0\le t\le\theta_b/(2\ep)}
                        \min\{\ep t,k(t)\}.
\end{equation}
Thus strong convergence holds exactly when $k(\delta/\ep)\to0$
for every $0<\delta\le\theta_b/2$. The choice $k(t)=e^{-t}$
attains order $\ep^{\lambda_h}$. The finite-rank orders in
\eqref{joint} are unchanged.
\end{cor}

\begin{proof}
The reached orbits give the first lower bound and the approximation
of $\Sing^0$ by chart points. At a fixed early $t>0$ in
\eqref{widthcost} take $c=0$, $x=(r/2)k(t)\unit j$, $j\to\infty$.
By \eqref{sum} the normalized slow component at $j$ tends in
magnitude to $(r/2)k(t)$. Singular points of age less than
$\ep t/2$ are separated in the slow mean. All others have
uniformly vanishing tails in order $h$ at fixed $\ep,t$ by
smoothing. This proves the second lower bound.

Comparison with the starting solution at $c$ costs
$C(\ep^{\lambda_h}+k(t))$ to the singular set, using also the
endpoint adjustment in Step~1 of the proof of Theorem~\ref{thm:B}.
At early times we can also compare to the point of $\Sing^0$
at entry with slow fluctuation $e^{\ep t\Delta}c+x$, of norm
less than $r$ by orthogonality.
The starting fluctuation differs from $e^{\ep t\Delta}c$ by
$O(\ep+\ep t)$ by \eqref{initialB} and the slow equation.
The fast error is $O(\ep^{\beta_h}+\ep t+J^{-1})$ by
\eqref{strip}, \eqref{sum} and \eqref{ell-weak}. Take the better
bound and use monotonicity of $k$ for later times. Splitting the
supremum at $\delta/\ep$, or at $|\log\ep|$ for $k=e^{-t}$,
gives the assertions. The finite-rank lower bounds in
Theorem~\ref{thm:B} hold already for the reached set.
\end{proof}

\subsection{The regularity threshold for unrestricted smooth reactions}
The assumption $h>1/2$ excludes concentration at the entrance.
For a statement over all smooth reactions this matters for existence
itself. The following example uses large pointwise values and makes
no assertion of failure for reactions with restricted growth.

\begin{example}\label{ex:rough}
For $0\le h\le1/2$ and fixed small $\ep>0$, take
$f=u^2-v+\exp(v^4)-1$ and $g=0$. Every $W^h$ ball about zero
contains a fluctuation $z$ for which no solution from $v(0)=b_0+z$
has a continuous fast mean and locally integrable mean source from
time zero. There are also finite-rank inputs $v(0)\to b_0$ in
$X^h$ whose first hit times tend to zero uniformly for
$u(0)\in P_NX^h$, $\nn{u(0)-u_b}h<d_u$, with fixed
$0<d_u<\rho-u_b$.
\end{example}

\begin{proof}
Set $z_j=\delta/[j(\log j)^{2/3}]$ for $j\ge2$, $z_1=0$.
Then $z\in W^{1/2}$ with arbitrarily small norm for small
$\delta>0$. At distance at most $c/n$ from the left endpoint
and $n^{-2}\le\theta\le2n^{-2}$, the modes through $n$ of
$e^{\theta\Delta}z$ contribute at least
$c'\delta(\log n)^{1/3}$ by positivity. The tail costs
$O(\delta(\log n)^{-2/3})$ by heat decay. Since
$v=b_0-\theta+e^{\theta\Delta}z$, the space-time integral of
the positive source in fast units is at least
\[
 \frac{c}{\ep n^3}
     \left(\exp(c'\delta^4(\log n)^{4/3})-1\right)\longrightarrow\infty.
\]
Use $\dot a\ge-b+\av{\exp(v^4)-1}$.

At rank $n+1$ take coefficients $(\log n)^{-5/8}/j$ for
$2\le j\le n$, all others zero. Their norm in order $1/2$
is $O((\log n)^{-1/8})$, while the height on the same rectangle
is at least $c(\log n)^{3/8}$. Since
$u_b-d_u<a(0)<u_b+d_u<\rho$, the divergent integral gives
a crossing by $2/(\ep n^2)$ uniformly on the fast ball. Breakdown before a hit
would contradict boundedness of $\int\nn u0^2\dd t$ from the
mean equation, since each fast forcing coefficient is bounded by
$C\nn u0^2+C_{n,\ep}$ at fixed rank. These data eventually satisfy
\eqref{box} with any fixed constant positive width at this $\ep$.
\end{proof}

\section{Two high frequencies and a low tangent direction}\label{sec:waves}

The point estimates never require division by the size of a
transported variation. In a tangent space this division can
amplify a small nonlinear effect. We compute it first for the
starting solutions, including the case of a prescribed elliptic
entrance. The same calculation will give the lower bound in
Theorem~\ref{thm:C}.

\subsection{The first and second variations on the homogeneous orbit}
Use $\mathfrak B(t,c)=(0,b(t))+B^N(t,c)$ from \eqref{starter}.
For $\beta>0$ its free starting frequencies are
$1\le j<\min(N,J)$. When $N>J$ the rows $J\le j<N$ of the
full chart correspond to current coordinates. For comparison we
also allow $\beta=0$ with $c\in\Ball_N(r)$, so every $1\le j<N$
is a starting frequency, even for $N=\infty$.
We use elapsed time $s=t+\beta$ from the start.
The coefficients of the variational equations are evaluated along
$(A(s-\beta),b_0-\ep(s-\beta),\ep)$. Superscripts $b$ and $i$
on reaction derivatives denote evaluation at
\begin{equation}\label{twobases}
 (u_b,b_0,0),\qquad (A(-\beta),b_0+\ep\beta,\ep),
\end{equation}
respectively. The elliptic derivatives use the first point even
when $\beta>0$. Put
\[
 m_l=(\mu_l-p_{\rm b})^{-1}\ (l\ge0),\qquad
 d_l=q_{\rm b} m_l\ (l\ge1),\qquad d_0=0 .
\]
In particular $m_0=(-p_{\rm b})^{-1}$. The slow mean has zero
variation at fixed time.

For a free starting frequency $j$, write $(U_j,Z_j)$ for the ordinary
cosine coefficients of $D_c\mathfrak B(t,0)[e_j]$ in frequency
$j$. By \eqref{ell} and spatial diagonality,
\begin{equation}\label{mode}
 \frac{d}{ds}\binom{U_j}{Z_j}
 =\begin{pmatrix} -\mu_j+f_u& f_v\\ \ep g_u&\ep(-\mu_j+g_v)\end{pmatrix}
 \binom{U_j}{Z_j},\qquad
 (U_j,Z_j)(0)=(d_j,1).
\end{equation}
Let $\Phi_l^0(s)$ be the fundamental matrix in mode $l$ with
$\Phi_l^0(0)=\id$. For $l=0$ use only the scalar fast equation
with coefficient $f_u$. We will use
\begin{equation}\label{boundmode}
 |U_j/Z_j|\le C/(1+\mu_j),\qquad
 Z_j(s)\asymp e^{-\ep\mu_j s}.
\end{equation}
Indeed the slope $R=U_j/Z_j$ solves
\[
 R'=[-(1-\ep)\mu_j+f_u-\ep g_v]R+f_v-\ep g_u R^2 .
\]
Since $|f_u|<\mu_1/4$, the interval $|R|\le C/(1+\mu_j)$
contains the initial slope and is invariant for $C$ sufficiently
large and then $\ep$ small. The slow equation on this line gives
\eqref{boundmode} since $\ep s$ is bounded.

Take any two free starting frequencies $j,k$ and put $l=|j-k|$.
Since the first variations stay in their own modes, the second
variation can have only the frequencies $l,j+k$. The coefficient
$\gamma_l=\av{e_j e_k e_l}$ is one if $l=0$ and $1/\sqrt2$
otherwise. At elapsed time $S$, pull the coefficient at $l$ of
$D_c^2\mathfrak B(S-\beta,0)[e_j,e_k]$ back by $\Phi_l^0(S)^{-1}$
and divide by $\gamma_l$. Ordering the inputs so $j\ge k$, we get
\begin{equation}\label{pair}
 \begin{aligned}
 C_{jl}={}&
 \binom{m_l[f_{vv}^b+f_{uv}^b(d_j+d_k)+f_{uu}^b d_jd_k]}{0}\\
 &+\int_0^S \Phi_l^0(s)^{-1}
 \binom{D^2 f(s)[(U_j,Z_j),(U_k,Z_k)]}
       {\ep D^2 g(s)[(U_j,Z_j),(U_k,Z_k)]}\dd s .
 \end{aligned}
\end{equation}
Here we omit the slow row at $l=0$. The first term follows by
twice differentiating \eqref{ell}, and the integral by variation
of constants in \eqref{mode}. Thus the retained difference
coefficient is independent of the higher cutoff at common
$\beta,S$. No sum frequency can feed back into it at second order.

For a quantitative test we now restrict to $l=0,1,2$ with $k=j-l$.
Put
\[
 E_{jl}=(1,-d_l)C_{jl}\quad(l>0),\qquad E_{j0}=C_{j0}.
\]
For $l>0$ this scalar tests independence from the transported
line of the $l$th starting variation. For $l=0$, a nonzero
$E_{j0}$ gives a fast mean independent of the velocity, whose
slow mean is $-\ep$.

\begin{lemma}\label{lem:pair}
Let $M=\mu_j$ and take $j$ with $j,j-1,j-2$ free starting
frequencies. For $\beta=0$ with $\ep$ fixed sufficiently small
and $j\to\infty$, or for either choice of $\beta$ with
$\ep\downarrow0$ and $j\ge e^{1/\ep}/2$, one has
\begin{equation}\label{pairlb}
                  \max_{0\le l\le2}|E_{jl}|\ge c M^{-2}.
\end{equation}
The estimate holds uniformly at observations with
$0<c_0\le\ep S\le C_0$ in the homogeneous passage, including a
slightly enlarged exit. At fixed $\ep$ any fixed interior time
$S>0$ is allowed. The component at $j+k$, if retained, is bounded
in order $h$ by $M^C e^{C/\ep-c\ep M S}$.
\end{lemma}

\begin{proof}
The three columns $(m_l)_{l=0}^2$, $(1)_{l=0}^2$ and
$(d_l)_{l=0}^2$ are independent. Indeed the last column agrees
with $q_{\rm b} m_l$ except at $l=0$, and $m_1\ne m_2$.
We separate their coefficients at the first three possible orders
in $M^{-1}$. Polynomial factors in $\ep^{-1}$ are harmless at
these frequencies.

\step{1}{A short time expansion}
For $r=Ms$ set
\[
 F_2(r)=e^{-\ep r},\qquad
 F_1(r)=q_{\rm b} e^{-r}+f_v^i\frac{e^{-\ep r}-e^{-r}}{1-\ep}.
\]
For $n=j,k$ we have
\begin{equation}\label{scaled}
 |M U_n(r/M)-F_1(r)|+|Z_n(r/M)-F_2(r)|
 \le C M^{-1/2}(1+r)^2 e^{-\ep r/2}.
\end{equation}
To see this, put $a_n=\mu_n/M=1+O(M^{-1/2})$.
By \eqref{boundmode} both scaled components are bounded by
$C e^{-\ep a_n r}$. The equation for the second component
has diagonal $-\ep a_n$ and a perturbation bounded by
$C\ep M^{-1}e^{-\ep a_n r}$. Integrating it and changing $a_n$
to one gives the claimed bound for $Z_n$. The first component
starts at $q_{\rm b}+O(M^{-1/2})$ and has equation
\[
 (M U_n)_r=-a_n M U_n+f_v Z_n+M^{-1} f_u M U_n .
\]
Since $|f_v(r/M)-f_v^i|\le Cr/M$, convolution with $e^{-r}$
gives \eqref{scaled}.

The low inverse propagator is $\id+O(s e^{Cs})$. Its exponential
factor is absorbed in $e^{-\ep r/4}$ from the high-mode decay
for large $M$. Thus moments of every fixed order after the
rescaling cost at most $C\ep^{-C}$, and extending the model
integrals to infinity costs exponentially little in $M$.
At the sum frequency $j+k$ use the propagator bound
$e^{(C-\ep\mu_{j+k})(S-s)}$ and \eqref{boundmode} in the
variation formula. Together with the initial elliptic term this
gives the stated high-output bound.

\step{2}{Separation of the three low outputs}
Write $S_f=f_{vv}^i$, $S_g=g_{vv}^i$. If $f_{vv}^b\ne0$ then
$E_{jl}=m_l f_{vv}^b+O(\ep^{-C}/M)$ by \eqref{pair}. Otherwise
\begin{equation}\label{order1}
 M E_{jl}=2q_{\rm b} f_{uv}^b m_l+S_f/(2\ep)-d_l S_g/2
                        +O(\ep^{-C}M^{-1/2}).
\end{equation}
Indeed only $F_2^2$ enters the integral at this order.
Independence of the three columns proves \eqref{pairlb} if
$f_{uv}^b\ne0$.

Suppose also $f_{uv}^b=0$. For $D=f,g$ let
\[
 I_D=\int_0^\infty
   \big(r\,\dot D_{vv}^i F_2(r)^2+2 D_{uv}^i F_1(r)F_2(r)\big)\dd r ,
\]
where the dot is the derivative along the homogeneous orbit at
elapsed time zero. We claim
\begin{equation}\label{order2}
 \begin{aligned}
 M^2 E_{jl}={}&q_{\rm b}^2 f_{uu}^b m_l+
       M\big(S_f/(2\ep)-d_l S_g/2\big)+I_f-d_l\ep I_g\\
 &+O\big(\ep^{-C}M^{-1/2}(1+M(|S_f|+|S_g|))\big).
 \end{aligned}
\end{equation}
In the rescaled integral with its factor $M$ use
$D_{vv}(r/M)=D_{vv}^i+(r/M)\dot D_{vv}^i+O(r^2/M^2)$.
Changing the inverse propagator to the identity costs one further
factor $(r/M)e^{Cr/M}$. The two terms with one fast input yield
$2D_{uv}^iF_1F_2$ and the term with two fast inputs costs
$O(\ep^{-C}/M)$. The errors from \eqref{scaled} are bounded by
the remainder displayed in \eqref{order2}. All coefficients in
the leading terms other than $m_l,d_l$ are common to the three
outputs.

If $\max_l M^2|E_{jl}|\to0$ on a subsequence, the second and third
coordinates in the basis of the three columns give
$M(|S_f|+|S_g|)\le C\ep^{-C}$ by absorption, since
$|I_f|+|I_g|\le C\ep^{-C}$. The error in \eqref{order2} is
then $o(1)$. The first coordinate $q_{\rm b}^2 f_{uu}^b$ is nonzero,
a contradiction.
\end{proof}

\subsection{An extra direction in a low mode}
Let $\mathcal L_l=\operatorname{span}\{(e_l,0),(0,e_l)\}$,
including the two means when $l=0$. On the homogeneous starting
orbit the velocity spans a line in $\mathcal L_0$. The starting
derivatives span one line in $\mathcal L_l$ for each free starting
frequency $l$. We next find nearby points where two tangent
vectors approximate a whole low pair. We use the identity
for closed subspaces $F_1,F_2$ with projections $P_1,P_2$
\begin{equation}\label{gapnorm}
 \nm{P_1-P_2}=\max\{\nm{(\id-P_2)P_1},\nm{(\id-P_1)P_2}\}\le1 .
\end{equation}
Indeed $(P_1-P_2)^2$ is block diagonal on $F_1\oplus F_1^\perp$
with blocks $P_1(\id-P_2)P_1$ and $(\id-P_1)P_2(\id-P_1)$.

\begin{lemma}\label{lem:turn}
Take the observations of Lemma~\ref{lem:pair}. Let $S_0$ be
the homogeneous elapsed time to a level $0\le\alpha\le\rho$,
or a fixed positive interior elapsed time at fixed $\ep$. Put
\begin{equation}\label{turnscale}
 \vartheta=\ep S_0,\qquad
 d=\exp(-M\vartheta+\sqrt j).
\end{equation}
There is $l\in\{0,1,2\}$ such that, at the corresponding observation
from $c=d'e_{j-l}$ with $d/2\le |d'|\le2d$, the span of the
velocity and the label derivatives of $\mathfrak B$ contains
vectors within $o(1)$ of every unit vector of $\mathcal L_l$.
The approximation is uniform in the stated levels.
\end{lemma}

\begin{proof}
Choose $l$ by \eqref{pairlb} at $S_0$ and let $k=j-l$.
The first three label derivatives on unit inputs are bounded
by $E$ on the small ball by the elliptic inverse and differentiated
mild equations. At interior observation times the velocity and its
first variations have the same bound, by two successive gains of
one derivative in \eqref{heat}. At fixed $\ep$ constants may depend
on the interior time. The elapsed observation time $S$ differs from
$S_0$ by at most $E j^C d$, using \eqref{velocitycone} at a level.
In particular $M|S-S_0|\to0$.

Expand $D_c\mathfrak B(S-\beta,c)[e_j]$ at $c=0$ with $S$ held
fixed. Its constant term is $O_{X^h}(j^C e^{-M\vartheta})$ by
\eqref{boundmode}. Its linear term is $d'$ times the mixed
variation of \eqref{pair}, and its remainder is $O_{X^h}(E j^C d^2)$.
The mixed variation may be evaluated at $S_0$ at the same error
cost by interior regularity. By Lemma~\ref{lem:pair}, apart from
the low term $d'\gamma_l\Phi_l^0(S_0) C_{jl}$ the total error is
bounded by
\begin{equation}\label{turnerror}
 E j^C\big(e^{-M\vartheta}+d^2+d e^{-c M\vartheta}\big).
\end{equation}
Here and below a scalar fast mean is placed in its fast row.

For $l>0$ take the companion column $D_c\mathfrak B[e_l]$ at
the same point. Its difference from the homogeneous column
$\Phi_l^0(S_0)(d_l,1)^{\mathsf T}$ is $O_{X^h}(E j^C d)$.
For $l=0$ take the velocity, whose homogeneous slow mean is
$-\ep$, with the same perturbation bound. Divide the first
column by $d'$ and leave the companion unscaled. The ideal two
columns in $\mathcal L_l$ have absolute determinant
\[
 \gamma_l |\det\Phi_l^0(S_0)|\,|E_{jl}|\quad(l>0),\qquad
 \ep|\Phi_0^0(S_0)|\,|E_{j0}|\quad(l=0).
\]
These quantities are bounded below by $e^{-C/\ep}M^{-2}$ up to a
fixed factor, by the bounded low equations and \eqref{pairlb}.
The ideal inverse therefore costs at most $E j^C$. Multiplying
the scaled errors by that bound gives $o(1)$ by \eqref{turnscale},
since $e^{-\sqrt j}$ beats all such factors. Applying the ideal
inverse to any unit vector in the pair proves the assertion.
\end{proof}

Figure~\ref{fig:pair} shows the subtraction behind the determinant.
Let $V=\gamma_l\Phi_l^0(S_0)C_{jl}$ and let $T_l$ be the ideal
companion, the homogeneous velocity for $l=0$. In the low pair,
$V^\perp=V-\av{V,T_l}_h T_l/\nn{T_l}h^2$. Subtracting this same
multiple of the actual companion from the scaled column in the
proof gives $V^\perp$ up to the errors there.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \begin{scope}[shift={(0,.15)}]
  \draw[axis] (0,0)--(5.95,0);
  \foreach \xx/\lab/\markercol in {.94/l/rust,4.04/k/ocean,4.98/j/ocean}{
   \draw[\markercol,line width=1.2pt] (\xx,0)--(\xx,.64);
   \fill[\markercol] (\xx,.64) circle (1.8pt);
   \node[below] at (\xx,0) {$\lab$};}
  \draw[ink] (4.04,.84)--(4.04,.97)--(4.98,.97)--(4.98,.84);
  \draw[->,rust,thick] (4.51,1.04) .. controls (3.73,2.52)
          and (1.31,2.48) .. (.94,.78);
  \node[ink] at (2.72,2.57) {$l=j-k$};
  \node[ocean] at (4.6,-.77) {high inputs};
  \node[rust] at (1.03,-.77) {low output};
  \node[ink] at (2.95,-1.27) {frequency (positions only)};
 \end{scope}
 \begin{scope}[shift={(8.48,.16)}]
  \draw[axis] (-1.35,0)--(3.25,0) node[right] {$Z_l$ (slow)};
  \draw[axis] (0,-1.06)--(0,2.58) node[above] {$U_l$ (fast)};
  \draw[branch] (-1.16,.58)--(2.15,-1.075);
  \draw[trajectory,->] (0,0)--(.9,1.8);
  \draw[iris,dashed,thick,->] (0,0)--(2,1.25);
  \draw[ink,densely dotted,thick,->] (2,1.25)--(.9,1.8);
  \draw[ink,thin] (.18,-.09)--(.27,.09)--(.09,.18);
  \node[rust,anchor=west] at (.68,2.16) {normal $V^\perp$};
  \node[iris,anchor=west] at (2.01,1.23) {mixed $V$};
  \node[ocean,anchor=west] at (2.17,-1.09) {old line $\R T_l$};
 \end{scope}
 \node[align=center,ink] at (6.62,-2.02)
  {$\nn{(U_j,Z_j)(S_0)e_j}h\asymp q_j^{h/2}e^{-M\vartheta}$
   \qquad $\nn{d'V^\perp}h\gtrsim M^{-2}e^{-C/\ep}e^{-M\vartheta+\sqrt j}$};
\end{tikzpicture}
\caption{Difference frequency and normal projection in $\mathcal L_l$ (schematic, $l>0$).}
\label{fig:pair}
\end{figure}

In ordinary mode coefficients
$\nn{V^\perp}h=q_l^h|\det(V,T_l)|/\nn{T_l}h$.
Since $\nn{T_l}h\le C$, the determinant bound and
\eqref{turnscale} give the second estimate in Figure~\ref{fig:pair}.
The first follows from \eqref{boundmode}. The ratio, homogeneous
to normal, is at most $E j^C e^{-\sqrt j}=o(1)$.
By \eqref{turnerror} the column after subtraction and normalization
approaches $V^\perp/\nn{V^\perp}h$.

\subsection{A prescribed entrance at fixed positive parameter}
The estimate \eqref{graphprep} allows an $O(\ep)$ correction
to the elliptic graph. We now prescribe the spatially constant
translation that takes the homogeneous entrance to $(a_i,b_0)$
at every rank. We set
\begin{equation}\label{raw}
 u(0)=U_N(b_0+w)+a_i-u_b,\qquad v(0)=b_0+w,\qquad w\in\Ball_N(r).
\end{equation}
Let $\mathcal T_N^\ep$ be the union of the resulting stopped orbits.
For $N<\infty$ it is an embedded locally invariant manifold, since
the slow mean determines time and the finite-dimensional flow
has a smooth local inverse along each segment.

\begin{theorem}\label{thm:prescription}
For each pair of reactions in \eqref{eq}, fix any sufficiently
small $\ep>0$. No locally forward invariant embedded $C^1$ PDE
manifold through the homogeneous passage has \eqref{raw} as its
entrance section near $w=0$ in the sense of
Definition~\ref{def:sets}. At any fixed common interior
time $t>0$ or level $0\le\alpha\le\rho$, the tangent projections of
$\mathcal T_N^\ep$, with the missing slow axes adjoined and input
$P_Nw$, do not converge uniformly on any neighborhood of zero.
Nevertheless for finite $N$ and $-h\le s\le h$,
\[
 d_{\HH,s}(\mathcal T_N^\ep,\mathcal T_\infty^\ep)\asymp N^{s-h},
 \qquad
 d_{\HH,s}(\mathcal T_N^\ep,\Sing^0)\asymp\ep^{\lambda_h}+N^{s-h}
\]
with uniform constants.
\end{theorem}

\begin{proof}
Take $\beta=0$. Suppose such a manifold exists. Local invariance
and continuity of the semiflow give a short time interval and a
neighborhood of zero in which all these orbits lie in the manifold.
At any fixed interior time in that interval, the columns in
Lemma~\ref{lem:turn} belong to its tangent by differentiability
in the input and in positive time. For the PDE let $j\to\infty$,
passing to a subsequence with the same $l$. The inputs tend to
zero in order $h$ and the observed points tend to the homogeneous
point. Tangent projections of an embedded $C^1$ manifold are
continuous by a local graph representation. Thus its homogeneous
tangent contains $\mathcal L_l$. Now let the observation time
decrease to zero, again taking a constant $l$ on a subsequence.
The entrance tangent would contain $(e_l,0)$. But the slow mean
is a submersion on this manifold since the homogeneous velocity
has slow mean $-\ep$. The kernel of its differential on the entrance tangent space
is exactly the tangent to \eqref{raw}. This is the graph of
$DU_\infty(b_0)$ and contains no nonzero pure fast vector.

In finite dimension let $j=N-1\to\infty$. For an observation
on a level, the tangent of the full manifold contains the same
fixed-time columns evaluated at the hit. At $w=0$ the lifted
plane has only a line in $\mathcal L_l$. At the inputs of
Lemma~\ref{lem:turn} the gap from that plane tends to one by
testing a unit normal to this line. Uniform convergence would
give continuity at zero of the limit of the projection fields,
contradicting this separation.

For the sets, apply Lemma~\ref{lem:comparison} to the two physical
inputs. The elliptic label and rank errors at entry are
$O(N^{s-h})$ and $O(N^{s-h-2})$ by Step~1 of the proof of
Theorem~\ref{thm:B} and \eqref{ellrank}. By \eqref{hom},
the translation in \eqref{raw} is $O(\ep)$, so \eqref{arcerror}
gives the singular upper bound. The omitted direction and
\eqref{height} at the homogeneous exit give the rank and delay
lower bounds. When $\lambda_h=h<2/3$, the same translation
allows us to apply Lemma~\ref{lem:lag} to the PDE with
\eqref{raw} on $\Ball(r/4)$. The lower bound passes to finite ranks by the
set comparison just proved, as in Step~3 for Theorem~\ref{thm:B}.
\end{proof}

\section{The two orders of tangent limits}\label{sec:planes}

For the selected manifold an estimate on the absolute size of
$D_c\mathfrak R_N$ is insufficient. A starting column at positive
slow age can be exponentially smaller than that bound. We first
compare each error with the transported column in the same direction.
This will also reduce comparison at larger ranks to a finite number
of columns.

\subsection{A relative estimate for the added coordinates}
Include the slow mean in $\mathfrak B$ as in Section~\ref{sec:waves},
and put $p_N=\min(N,J)$. For the starting family define
\begin{equation}\label{Fplane}
 F_N(t,c)=\ran(\mathfrak B_t,D_c\mathfrak B)(t,c)
                         +\big(\{0\}\times\Pi_{p_N} W^h\big).
\end{equation}
The added axes include the current slow coordinates as well as
any missing Galerkin directions. In this section $N$ may be
infinite.

\begin{lemma}\label{lem:relative}
For $1\le\tau\le T_o$, $\xi\in P_NW^h$, $\nn{\xi}h\le r$,
\begin{equation}\label{relative}
 \nn{D_c\mathfrak R_N(\tau,\xi)[v]}h
 \le E J^{-\delta_h}\log(2J)\,\nn{D_c\mathfrak B(\tau,c)[v]}h .
\end{equation}
As $\ep\downarrow0$ the gap between
$\ran D\widehat\Psi_N(\tau,\xi)$ and $F_N(\tau,c)$ tends uniformly
to zero. Here we use the extension in Lemma~\ref{lem:recover},
also at $\nn\xi h=r$ or beyond the stopping time.
\end{lemma}

\begin{proof}
When $N\le J$ the remainder vanishes. We include $N=J$ in
the following estimate on starting variations for later use.
Take $J\le N<\infty$.
For each $j\ge J$ choose a cut $\sigma_j$ between $\omega_{j-1}$
and $\omega_j$ at distance at least $c\ep j$ from every rate
of $D$, as in Lemma~\ref{lem:recover}. At $J$ take also a lower
such cut $\sigma'_J$, separated from $\sigma_J$ by $c\ep J$.
There is room for both in a largest complementary interval.
Write $P(\sigma)$ for projection below the cut, $Q(\sigma)=\id-P(\sigma)$.
For the partial paths in \eqref{increment} put
\[
 V_i(t)=D_c B_i(t)[v],\quad A_0=\nn{V_{J-1}(\tau)}h,\qquad
 H_0=\max_{J-1\le i<N}\nn{V_i(\tau)}h .
\]
Every $V_i$ solves a homogeneous variational equation with a bounded
perturbation of $-D$. At $-\beta$, $P(\sigma'_J)V_{J-1}$
contains the entire slow input $v$ and $\nn{V_{J-1}}h\le C\nn vh$.
The cone argument of \eqref{conelow}, now starting at $-\beta$,
gives for $-\beta\le s\le t$,
\begin{equation}\label{two}
 \begin{aligned}
 \nn{V_{J-1}(s)}h&\le C e^{(\sigma'_J+C)(t-s)}
                         \nn{P(\sigma'_J)V_{J-1}(t)}h,\\
 \nn vh&\le C e^{(\sigma'_J+C)(\tau+\beta)}A_0 .
 \end{aligned}
\end{equation}

For $i<j$ all added differences through $i$ have zero initial
value on $Q(\sigma_j)$. Thus
$\nn{Q(\sigma_j)V_{j-1}(-\beta)}h\le C\nn vh$.
On $[-\beta,\tau]$ integrate the equation for
$e^{-\sigma_j(\tau-t)}V_{j-1}(t)$ backwards below $\sigma_j$ and
forwards above it. The integral operator norm is at most
$C/(\ep j)$, so
\[
 \sup_{t\le\tau}e^{-\sigma_j(\tau-t)}\nn{V_{j-1}(t)}h
 \le C(H_0+e^{-\sigma_j(\tau+\beta)}\nn vh)\le C'H_0
\]
by the separation from $\sigma'_J$ in \eqref{two}.
After $\tau$ the forward bound is $E H_0$.
Consequently in \eqref{jetsource} the past source is bounded by
$C H_0 e^{-c\ep j(\tau-t)}$ and the future one by $E H_0 |x_j|$
with the extra $j^{-\alpha_h}$ on $f_j$. All boundary variations
are zero. The proof of \eqref{jetrows} and \eqref{rowsum} bounds
every partial derivative sum at $\tau$ by
$E H_0 J^{-\delta_h}\log(2J)$, since the distinguished variation
there is zero. Hence $H_0\le A_0+E H_0 J^{-\delta_h}\log(2J)$.
Absorption proves \eqref{relative}. The fixed-$\ep$ limit in
Lemma~\ref{lem:jets} gives the result for $N=\infty$.

For $W=b'\mathfrak B_t+D_c\mathfrak B[v]+(0,y)$ with
$y=\Pi_J y$, the slow mean gives $|b'|\le\ep^{-1}\nn Wh$.
Since $P(\sigma'_J)(0,y)=0$, \eqref{two} gives
\[
 |b'|+\nn{D_c\mathfrak B[v]}h+\nn yh\le C(1+E)\ep^{-1}\nn Wh .
\]
By \eqref{relative}, \eqref{jet} and \eqref{chooseJ} the derivative
of \eqref{chart} in the same directions differs by $o(1)\nn Wh$.
The reverse estimate follows by the triangle inequality. Apply
\eqref{gapnorm}.
\end{proof}

\subsection{Matching a physical input to its projected input}
For $\nn wh\le R$ let $\xi_N$ be the unique entrance label with
$z_N(0,\xi_N)=P_Nw$ and put
\begin{equation}\label{physical}
 c_N=P_J\xi_N,\qquad x_N(0)=\Pi_J\xi_N .
\end{equation}
The evolution in \eqref{propagate} preserves $c_N$. We also use
$T_N^B(\alpha,c)$ for the fast time when the \emph{starting}
trajectory $\mathfrak B(\cdot,c)$ has mean $\alpha$.

\begin{proof}[Proof of Theorem~\ref{thm:C}]
\head{Removal of the truncation first}
Fix $\ep>0$. The augmented entrance maps for the slow fluctuations
converge uniformly by Lemma~\ref{lem:jets} and have uniformly
Lipschitz inverses by \eqref{entry}. Thus
$\xi_N+\Pi_N w\to\xi_\infty$ uniformly. The corresponding fast
entrances converge in $X^h$. The slow entrances differ by $\Pi_N w$,
uniformly small in $X^{h-1}$. Apply Lemma~\ref{lem:comparison}
at $s=h-1\ge-h$ and interpolate with the interior higher bounds
at the common levels. The two actual points are now uniformly
close in order $h$, as are the times in fast units for this
fixed $\ep$. Their current labels remain in the chart ball
by \eqref{propagate}. By Lemmas~\ref{lem:recover} and~\ref{lem:jets}
the current coordinates are close, using zero extension of the
finite labels. Uniform continuity and convergence of the chart
differentials, with the common lower bound at fixed $\ep$, give
convergence of the lifted tangent projections. This proves the
first limit of \eqref{iter}. The same argument gives operator
norm convergence of the inverses of the lifted differentials at
the matched points, for this fixed $\ep$.

\head{Ranks below the starting dimension}
Take $j=J-1$, $S_0=T_\alpha^A+\beta$ and $d$ as in
\eqref{turnscale}. For the $l$ of Lemma~\ref{lem:turn} prescribe
$w=d e_k$, $k=j-l$. Then $\nn wh\to0$ uniformly and
$|w_k|\le c_k\ep^{4/3}$ under the stated width hypothesis, since
$\vartheta$ is bounded below and $\mu_j\asymp j^2$.

The PDE entrance preserves the subspace of fields supported on
frequencies $\{0,k,2k,\ldots\}$. Their even periodic extensions
have period $2L/k$. Smooth compositions and \eqref{cutoff}
preserve this subspace. For labels in it, the elliptic and mixed
equations preserve it by uniqueness. In particular $k\nmid m$
implies $x_m=0$ and hence $Y_m=0$ for $m\ge J$.
The contraction for the inverse slow entrance therefore stays
in the subspace when started at zero. Since $\xi_\infty$ has
zero mean and $2k\ge J$, only mode $k$ remains in $P_J\xi_\infty$.
Thus $c_\infty=d'e_k$ with $d'/d=1+O(\ep)$ by \eqref{entry}.
The current high label at
any observation is bounded in norm by $C\nn wh$. At the actual
crossing the time differs from $T_\alpha^A$ by $E j^C d$, by
\eqref{velocitycone}, \eqref{varB} and \eqref{jet}. The proof of
Lemma~\ref{lem:turn} uses only this time bound, so it applies
to the columns in \eqref{Fplane} at the actual time.
By Lemma~\ref{lem:relative} every unit vector of $\mathcal L_l$
has distance $o(1)$ to the true PDE tangent.

At rank $N<J$ the finite plane differs by $o(1)$ from its
homogeneous plane, uniformly even for bounded $N$. Indeed
$\nn{c_N}h\le C\nn wh$ and the same time bound holds. The
absolute change in the velocity and label derivatives is at most
$E j^C d$ by the starting variations and their interior time
derivatives. At $c_N=0$ the columns in normalized input units are
orthogonal and have lengths at least
$c\ep e^{-\vartheta\mu_{J-2}}$ by \eqref{boundmode} and the
slow mean. Dividing the perturbation by this bound costs at most
\[
 E j^C\exp\big(-\vartheta(\mu_{J-1}-\mu_{J-2})+\sqrt j\big)=o(1)
\]
since $\mu_{J-1}-\mu_{J-2}\asymp J$. The added axes do not change.
In $\mathcal L_l$ the finite homogeneous plane contains just one
line, possibly an adjoined slow axis. Test a unit normal to this
line in the pair. Its distance to the finite plane tends to one
and its distance to the PDE plane tends to zero. This proves
$G_N^\ep\to1$ for $N<J$ by \eqref{gapnorm}. Every fixed finite
$N$ eventually lies in this range, proving the second limit of
\eqref{iter} as well as the box assertion.
\end{proof}

\subsection{The transition on shrinking balls}
The large gap in Theorem~\ref{thm:C} occurs on an exponentially
small scale in $\mu_{J-1}$. We give its profile. The same estimate
will be useful when two omitted waves perturb a low starting
coordinate. Set
\begin{equation}\label{Mdef}
 n=J-1,\quad M=\mu_n,\quad
 \vartheta_\alpha=\ep(T_\alpha^A+\beta),\quad
 F^\circ=F_\infty(T_\alpha^A,0).
\end{equation}
Write $\vartheta=\vartheta_\alpha$. For $N\ge J$ the homogeneous
space $F_N(T_\alpha^A,0)$ is $F^\circ$ by diagonality. Let
$v_k=D_c\mathfrak B(T_\alpha^A,0)[\unit k]$, $1\le k\le n$.
These columns are mutually orthogonal, perpendicular to
the homogeneous velocity and to the added axes. By \eqref{boundmode},
$\nn{v_k}h\asymp e^{-\vartheta\mu_k}$.

Define a map $C(c):F^\circ\to(X^h)^2$ by
\begin{equation}\label{angleop}
 C(c)\frac{v_k}{\nn{v_k}h}
 =\frac{P_{\lfloor n/3\rfloor+1}
          D_c^2\mathfrak B(T_\alpha^A,0)[c,\unit k]}{\nn{v_k}h}
       \quad(3n/4<k\le n),
\end{equation}
zero on the orthogonal complement of these columns in $F^\circ$.
For any input mode $1\le i<J$ of $c$, the sum $i+k$ exceeds
$\lfloor n/3\rfloor$. Each surviving frequency $|i-k|$ is retained
at every $N\ge J$, with the same coefficient by \eqref{pair}.
Hence $C(c)$ is independent of $N\ge J$. With
$P^\circ=\operatorname{pr}_{F^\circ}$ set
\begin{equation*}\tag{9.6a}\label{normop}
 \mathcal J(c)=(\id-P^\circ)C(c),\qquad
 L_J(\alpha)=\sup_{c\in P_J W^h,\,\nn ch\le1}\nm{\mathcal J(c)},
 \qquad D(y)=y/\sqrt{1+y^2}.
\end{equation*}

\begin{prop}\label{prop:small}
Uniformly for $0\le\alpha\le\rho$,
$\log L_J(\alpha)=\vartheta_\alpha M+O(\log J)$.
As $\ep\downarrow0$ and $N\to\infty$ with $N<J$,
\begin{equation}\label{radius}
 G_N^\ep(\alpha,R)=D(RL_J(\alpha))+o(1)
             \qquad(0\le R\le r/4)
\end{equation}
uniformly in both variables.
\end{prop}

\begin{proof}
The upper estimate on $L_J$ follows from \eqref{boundmode} and
the bound $E$ on second variations. For the lower bound take
$j=n$ and choose $l$ attaining the maximum in \eqref{pairlb}
of Lemma~\ref{lem:pair}. At inputs $\unit{n-l},\unit n$ the
normal component in $\mathcal L_l$ has norm at least $J^{-C}$
before division by $\nn{v_n}h$. Indeed the determinant estimate
at the end of the proof of Lemma~\ref{lem:turn} loses at most
powers of $J$ under input normalization and division by the
companion length, since $e^{C/\ep}\le J^{C'}$ by \eqref{chooseJ}.
For $l=0$ the projection factor perpendicular to the velocity is
at least $c\ep$.

We detail the approximation of a starting plane for $N\ge J$.
Let $d_0=1/50$ and
$\nn ch\le R'\le e^{-(1-d_0)\vartheta M}$.
Use the crossing time $\tau=T_N^B(\alpha,c)$, or any time with
$|\tau-T_\alpha^A|\le E R'$. Map the homogeneous orthonormal
basis to the corresponding columns at $(\tau,c)$ divided by the
\emph{original} lengths and leave the high slow axes fixed.
This gives a map onto $F_N(\tau,c)$ of the form
\begin{equation}\label{graph}
 \id+C(c)+D_1,\quad
 \nm{D_1}\le e^{-2d_0\vartheta M},\qquad
 \nm{C(c)}\le e^{d_0\vartheta M+C/\ep}.
\end{equation}
For verification, the velocity changes by $O(E R')$ after
normalization since its original norm is at least $\ep$.
The homogeneous columns at the shifted time change by at most
$C(1+M)|\tau-T_\alpha^A|$ relatively by \eqref{mode}.
The Taylor remainder in $c$, including the time shift of the
linear term, costs $E e^{\vartheta M}(R')^2$. The linear terms
for $k\le3n/4$ cost $E e^{9\vartheta M/16}R'$. For $k>3n/4$
the second variation source at elapsed time $s$ is at most
$C e^{Cs-9\ep Ms/16}R'$ on unit inputs by \eqref{boundmode}.
On discarded output frequencies above $n/3$ the propagator
is bounded by $e^{(C-\ep M/9)s}$. Thus the discarded part,
including its initial value, costs at most
$E e^{8\vartheta M/9}R'$ after division. These estimates give
\eqref{graph} even allowing a factor $\sqrt J$ in summing
column errors. The time derivatives of variations used here
are bounded by $E$ by interior smoothing as in Lemma~\ref{lem:turn}.

Since $P^\circ C(c)$ has only low outputs, $C(c)P^\circ C(c)=0$.
Precomposing \eqref{graph} with $\id-P^\circ C(c)$ gives
$\id+\mathcal J(c)+o(1)$ in operator norm. The leading map has
minimum gain at least one. Thus the gap from $F^\circ$ equals
$D(\nm{\mathcal J(c)})+o(1)$ by \eqref{gapnorm}, or directly by
orthogonal decomposition of a vector on this graph.

Now let $N<J$ and $R_0=\exp[-\vartheta(M+\mu_{n-1})/2]$.
For $R\le R_0$ repeat the perturbation estimate for $N<J$ in the
proof of Theorem~\ref{thm:C}. Relative to the shortest homogeneous
column the error is at most
$E J^C R_0 e^{\vartheta\mu_{n-1}}=o(1)$ since $M-\mu_{n-1}\asymp J$.
The finite homogeneous plane differs from $F^\circ$ by
$O(N^{-2})=o(1)$ by \eqref{boundmode} and $N\to\infty$.
On the PDE side $\nn{c_\infty}h\le(1+C\ep)R$
and the time shift at the actual observation is at most $E R$.
Lemma~\ref{lem:relative} and \eqref{graph} therefore apply with
$R'=(1+C\ep)R$. Conversely all $\nn ch\le(1-C\ep)R$ occur with
$x=0$ by taking the corresponding physical input from \eqref{entry}.
Since $D((1+O(\ep))y)=D(y)+O(\ep)$ uniformly for $y\ge0$, this
proves \eqref{radius} up to $R_0$. Finally
$R_0L_J\to\infty$ by the first assertion, so monotonicity of
both sides in $R$ proves the result on larger balls.
\end{proof}

\section{Resolution of the tangent planes in a joint limit}\label{sec:resolution}

Theorem~\ref{thm:C} treats all ranks below $J$. For $N\ge J$
the two starting families have the same number of columns.
We keep $M=\mu_{J-1}$ as in \eqref{Mdef}. The
relative estimate in Lemma~\ref{lem:relative} yields an exact
asymptotic test for the gap in terms of those columns. A second
question is how many modes suffice to pass this test when a
physical slow input is projected. It is here that the interaction
of omitted modes in the \emph{slow} equation enters.

\subsection{A finite matrix test}
Let $N\ge J$ and use the lower cut $\sigma'_J$ in \eqref{two}.
Write $P$ for projection on the two fields retaining the slow
mean and all rows of $D$ below $\sigma'_J$. Thus $P$ retains
$J$ slow rows and $\asymp\sqrt\ep\,J$ fast rows. For $K=N,\infty$
and $c\in\Ball_J(2r)$ use the same orthonormal bases at both ranks.
In $\R\times P_JW^h$ take the unit fast-time vector followed by
the label vectors $\unit1,\ldots,\unit{J-1}$. In $\ran P$ use the
retained $\unit j$ in increasing order, first fast, then slow
including the mean. Define
\begin{equation}\label{polar}
 D_K(\alpha,c)=P(\mathfrak B_t,D_c\mathfrak B)(T_K^B(\alpha,c),c),
 \qquad U_K^o=D_K(D_K^*D_K)^{-1/2}.
\end{equation}
Here $\mathfrak B$ uses equation rank $K$ and the derivative in
$c$ is taken at fixed time, before evaluation. Write $s_{\min}$
for the least singular value.

\begin{theorem}\label{thm:test}
For the selected family, as $\ep\downarrow0$ with $N\ge J$,
\begin{equation}\label{test}
 G_N^\ep(\alpha,R)=
 \sup_{\nn wh\le R}
 \sqrt{1-s_{\min}\big(U_N^o(\alpha,c_N)^* U_\infty^o(\alpha,c_\infty)\big)^2}
   +o(1)
\end{equation}
uniformly for $0\le R\le r/4$, $0\le\alpha\le\rho$.
The labels are those of \eqref{physical}. The same estimate holds
on every nonempty subset of these input balls, even if it depends
on $\ep$ and $N$. In particular uniform
convergence of the planes is equivalent to uniform convergence of
this least singular value to one.
\end{theorem}

\begin{proof}
The first issue is the time change from the actual orbit to the
starting one. In \eqref{increment} the fast mean row has terminal
value zero. In the weighted equation for $t\ge\tau$ its source is
bounded by $E j^{-\alpha_h}|x_j|$, by \eqref{remote} on the
distinguished part and \eqref{single} on the remainder. Backward
integration gains $1/\omega_j$. Hence
\begin{equation}\label{meanchange}
 |\av{\mathfrak R_K^u(\tau,\xi)}|
 \le E\sum_{j\ge J} j^{-2-\alpha_h}|x_j|
 \le E J^{-2-\delta_h}\nn xh .
\end{equation}
At an actual observation time $\tau$ the current labels satisfy
\eqref{propagate}, so
$|\tau-T_K^B(\alpha,c_K)|\le E\ep^{-1}J^{-2-\delta_h}\nn{x(\tau)}h$
by \eqref{velocitycone}. This difference is small even compared
with the reciprocal of the largest retained rate.

For $V=D_c\mathfrak B[v]$ use \eqref{two} in the forward equation
on $\id-P$. Its rates are at least $\sigma'_J+c\ep J$.
At either time we obtain
\begin{equation}\label{Vtail}
 \nn{(\id-P)V(t)}h\le
 C\big(e^{-(c\ep J-C)(t+\beta)}+1/(\ep J)\big)\nn{PV(t)}h .
\end{equation}
The high part of $\mathfrak B_t$ is $O(E/(\sqrt\ep\,J))$ by
interior smoothing to order $h+1$. In a combination
$b'\mathfrak B_t+V$ the projected slow mean bounds $|b'|$ by
$\ep^{-1}$ times the projected norm. Thus discarding high rows
changes the vector by $o(1)$ of its norm, uniformly.
On the projected block,
$\nn{P\dot V}h\le C(1+\ep J^2)\nn{PV}h$ by \eqref{two} and
$\nn{\mathfrak B_{tt}}h\le E$. The time adjustment from
\eqref{meanchange} costs at most another relative $o(1)$. Indeed
for $PV$ the relative cost is bounded by $C u e^{Cu}$ with
$u=(1+\ep J^2)|\tau-T_K^B|$, and the factor to separate the time
column is bounded by $C(1+E)/\ep$, allowed by \eqref{chooseJ}.

By \eqref{two} and the slow mean $D_K$ is injective. Its range
is orthogonal to the common slow axes of frequencies at least
$J$. With these axes adjoined, Lemma~\ref{lem:relative} and the
preceding bounds give a gap $o(1)$ from the actual plane.
The $U_K^o$ are isometries. The squared distance of a unit vector
$U_\infty^o p$ from the other range is
$1-\nm{(U_N^o)^*U_\infty^o p}^2$. The reverse supremum is the
same since the cross matrix is square. This proves \eqref{test}.
\end{proof}

Only the final comparison in \eqref{test} is a matrix operation.
Its entries involve forward solutions at the two ranks and the
inverse entrance maps. Small absolute errors in these data can
change the test appreciably.

\subsection{The size of the inverse differential}
The same projected columns give a test for recovering increments
of the chart coordinates. For $K=N,\infty$ let
\[
 A_K=D_{t,\xi}\widehat\Psi_K,\qquad
 d_{\rm rel}(S,T)=\frac{\nm{S-T}}{\max(\nm S,\nm T)}
\]
for nonzero operators $S,T$. At any rank, evaluate $A_K$ on the
orbit in \eqref{gapdef} at the actual hit time $t_K^{\rm obs}$ for
$a=\alpha$ and the \emph{current} label, extended by zero at finite
rank. Differentiate before substituting either value. Both maps
$A_K:\R\times W^h\to(X^h)^2$ use the same fast-time and label
units as \eqref{polar}, extended to all modes. In particular we use
fast time here even though \eqref{lift} also defines a chart with
normalized duration. For general nonzero operators
$d_{\rm rel}(S,T)\le2$, with equality for $T=-S$. For our inverses put
\[
 I_N^\ep(\alpha,R)=\sup_{\nn wh\le R}
                  d_{\rm rel}(A_N^\dagger,A_\infty^\dagger).
\]

\begin{cor}\label{cor:inverse}
As $\ep\downarrow0$ the following estimates hold uniformly on
the balls and levels in Theorem~\ref{thm:test}. For $K\ge J$,
including $K=\infty$,
\begin{equation}\label{invcost}
         M^{-1}\log\nm{A_K^\dagger}=\ep(t_K^{\rm obs}+\beta)+o(1).
\end{equation}
For $N\ge J$ take $D_K=D_K(\alpha,c_K)$ from \eqref{polar}
with the labels in \eqref{physical}, $K=N,\infty$. Pointwise,
with uniform error,
\begin{equation}\label{invtest}
 d_{\rm rel}(A_N^\dagger,A_\infty^\dagger)
      =d_{\rm rel}(D_N^\dagger,D_\infty^\dagger)+o(1).
\end{equation}
For $N<J$ we have $d_{\rm rel}(A_N^\dagger,A_\infty^\dagger)\to1$
at $w=0$.
\end{cor}

\begin{proof}
For bounded below operators $S,T$ on a common domain, suppose
$\nm{(S-T)v}\le\eta\nm{Tv}$ for every $v$, with $\eta<1/2$.
Testing the two ranges on the same input gives a gap at most
$2\eta$. On $\ran T$ use $S^\dagger T-\id=S^\dagger(T-S)$,
and on its orthogonal complement use
$S^\dagger=S^\dagger\operatorname{pr}_{\ran S}$. Hence
\begin{equation}\label{relbound}
 \nm{S^\dagger-T^\dagger}\le3\eta\nm{S^\dagger}.
\end{equation}
The vector estimates in Lemma~\ref{lem:relative} and the proof
of Theorem~\ref{thm:test} give this hypothesis with $\eta=o(1)$
for $S=A_K$ and $T$ the orthogonal sum of $D_K$ with the
inclusion of the high slow axes. By \eqref{two} and the slow
mean, at $t_K=T_K^B(\alpha,c_K)$,
\begin{equation}\label{invbound}
 \nm{D_K^\dagger}\le E\exp((\sigma'_J+C)(t_K+\beta)).
\end{equation}

For a reverse estimate choose a cut $r'$ in the slow gap just
above $\lfloor(1-4\sqrt\ep)J\rfloor$, at distance at least
$c\ep J$ from every rate as in Lemma~\ref{lem:relative}.
Then $r'/(\ep M)\to1$. Fewer than $J-p$ rates of $D$ lie
below the cut whenever $1\le p=o(\sqrt\ep\,J)$, since at most
$\sqrt\ep\,J+1$ fast rates lie there. Some unit $X^h$ label
variation supported on $p\le j<J$ therefore has
$P(r')V(t_K)=0$ for $V=D_c\mathfrak B[v]$. For
$e^{r'(t+\beta)}V(t)$ integrate the lower rows backwards
and the rest forwards. The integral norm is $O(1/(\ep J))$
and the initial norm is bounded. Thus
\begin{equation}\label{nearmax}
       \nn{V(t_K)}h\le C e^{-r'(t_K+\beta)} .
\end{equation}
Together with $\sigma'_J/(\ep M)\to1$ and \eqref{meanchange}
this proves \eqref{invcost}. In particular the inverse norms
of $D_K$ diverge, so the common identity blocks do not affect
the relative difference. Equation~\eqref{invtest} follows by
\eqref{relbound} and the triangle inequality.

At $w=0$ and $N<J$ the finite inverse has norm at most
$C(\ep^{-1}+e^{\vartheta_\alpha\mu_{N-1}})$ by orthogonality
and \eqref{boundmode}. The PDE inverse has norm at least
$c e^{\vartheta_\alpha M}$ by testing the last starting column.
Their ratio tends to zero even for $N=J-1$. At this same input,
if also $N\to\infty$, the gap of the planes is $O(N^{-2})+o(1)$
by \eqref{boundmode} and Lemma~\ref{lem:relative}.
\end{proof}

\subsection{How omitted inputs affect the starting coordinates}
The two tests \eqref{test} and \eqref{invtest} evaluate the starting
differentials at $c_N$ and $c_\infty$. To compare them at one label
we must pay for the change of label. The reciprocal of the least
singular value can amplify this error exponentially by
\eqref{invcost}. A single estimate across the truncation loses
one power of $N$. We recover it by estimating first the neighboring
frequencies and then a lower block.

\begin{lemma}\label{lem:physical}
If $N\ge8J$, then
\begin{equation}\label{phys}
 \sup_{\nn wh\le r/4}\nn{c_N-c_\infty}h\le J^C N^{-2h-2}.
\end{equation}
\end{lemma}

\begin{proof}
Use $\tau=0$ in \eqref{increment}. For either rank discard the labels
of frequencies $\ge m$, $m\ge J$, and let $Y$ be the change of the
full path upon restoring them. At positive times the estimates
\eqref{single}, \eqref{sum} and the weak version of the proof of
Lemma~\ref{lem:jets} give
\begin{equation}\label{physicaltail}
 \sup_{0\le t\le\Tend}e^{\omega_m t}\nn{Y(t)}{-h}
 \le E m^{-2h},\qquad
 \sup_{0\le t\le\Tend}e^{\omega_m t}\nn{D_\xi Y(t)[p]}{-h}
 \le E\nn p{-h}.
\end{equation}
For the first estimate use orthogonality on distinguished rows
and $q_j^{-h}\le C m^{-2h}$ there. For the derivative,
\eqref{jetrows}--\eqref{gresum} apply to the variation of every
label, retaining $x_j$ in strong units and $x'_j$ in weak units
after multiplication by $q_j^{-h}$. The added weight is paid for
by $e^{-\omega_j t}$. Apply first to finite sums, then pass to
the limit on strong directions. Also
$\nn{Y(t)}h\le E e^{-\omega_m t}$.

The same bounds hold for the slow reaction difference and its
derivative, without the prefactor $\ep$, by Lemma~\ref{lem:cutoff}.
For the derivative use the last strong bound times the weak
variation of the preceding path. The low slow component vanishes
at $\Tend$. Integrate it backwards to zero. In order $-h$ the
resulting bounds, including operator norms on that space, are
\begin{equation}\label{taillabel}
 \begin{array}{c|cc}
     & Y^z(0) & D_\xi Y^z(0)\\ \hline
 P_m & E m^{-2h-1} & E/m\\
 P_{\lfloor m/2\rfloor} & E m^{-2h-2} & E/m^2 .
 \end{array}
\end{equation}
Indeed the gain on $P_l$ is at most
$\ep/(\omega_m-\omega_{l-1})$.
We also need inversion in the weak norm. At either rank $K$ write
$Z_K(\xi)=z_K(0,\xi)$. On $[-\beta,0]$ the starting variation in
$X^{-h}$ is bounded by a constant times the weak label norm, by
elliptic inversion, \eqref{mult} and Gronwall over length $\beta$.
The slow integral costs $C\ep\beta$ in this operator norm and
$\nm{(e^{\ep\beta\Delta}-\id)P_J}\le\ep\beta\mu_{J-1}$. Hence
\eqref{jet} and \eqref{chooseJ} give
\[
 \nn{D Z_K-\id}{-h\to-h}
 \le C\ep\beta(1+J^2)+E J^{-\delta_h}\log(2J)<1/2 .
\]
For $m\le K$ and labels $\xi,\xi'$ in the chart ball with
$\Pi_m\xi=\Pi_m\xi'$, integration on their segment gives
\begin{equation*}\tag{10.12a}\label{weakprefix}
 \nn{P_m(\xi-\xi')}{-h}
 \le2\nn{P_m(Z_K(\xi)-Z_K(\xi'))}{-h}.
\end{equation*}
Only the projected map with the higher labels held fixed is
inverted here.

Take $m=\lfloor N/2\rfloor$, $l=\lfloor m/2\rfloor$. The
physical entrance identities agree on $P_m$. Discarding labels
from $m$ onwards costs at most $E m^{-2h-1}$ there by
\eqref{taillabel}. For common labels below $m$ the rank cost is
$E N^{-2h-2}$ by the improvement in Lemma~\ref{lem:rank}.
Thus \eqref{weakprefix} gives
$\nn{P_m(\xi_N-\xi_\infty)}{-h}\le E m^{-2h-1}$.
On $P_l$ the same discard from $m$ costs only $E m^{-2h-2}$.
For the two prefixes below $m$ now compared at one rank, the
difference in the contributions from $l\le j<m$ costs at most
$E l^{-1}m^{-2h-1}$ by the derivative bound in \eqref{taillabel}
with threshold $l$. Applying \eqref{weakprefix} below $l$ gives
$\nn{P_l(\xi_N-\xi_\infty)}{-h}\le E N^{-2h-2}$.
Below $J$ the change to order $h$ costs $C J^{2h}$ and
$E\le J^C$, proving \eqref{phys}.
\end{proof}

\subsection{A sufficient rank on a fixed ball}
The time available for heat decay is measured by the largest
reduced contact age $\Theta_R=\sup_{\nn wh\le R} T_\infty(w)$.
Step~1 of Proposition~\ref{prop:pass} gives
$\sup_{\theta\le T_\infty(w)}\nn{\bar z(\theta)}h\le C R$.
Since $T_\infty(w)=b_0-b_f(\bar z(T_\infty(w)))$, \eqref{fold}
gives $\Theta_R=b_0+O(R^2)$. The next estimate concerns one
fixed smooth pair and Construction~\ref{construction}.

\begin{prop}\label{prop:upper}
For fixed $0<R\le r/4$, as $\ep\downarrow0$,
\begin{equation}\label{rankcond}
 (2h+2)\liminf\frac{\log N}{M}>\Theta_R
 \quad\Longrightarrow\quad
 \sup_{0\le\alpha\le\rho}
 \big(G_N^\ep(\alpha,R)+I_N^\ep(\alpha,R)\big)\longrightarrow0 .
\end{equation}
When $g=0$, the condition $\liminf_{\ep\downarrow0}
\frac{\log N}{M}>0$ suffices.
\end{prop}

\begin{proof}
In addition to \eqref{invbound} we need a comparison at a common
label $c\in\Ball_J(r)$, first at the same time and then at the
same level. Write $\mathfrak B_K$ for the starting fields at rank
$K$. For every fixed positive integer $p$ and $N\ge J$, from
$-\beta$ through the earlier crossing of a slightly enlarged exit,
\begin{equation*}\tag{10.13a}\label{commontime}
 \nn{\mathfrak B_N-\mathfrak B_\infty}h+
 \nn{D_{t,c}\mathfrak B_N-D_{t,c}\mathfrak B_\infty}
        {\R\times P_J W^h\to(X^h)^2}
 \le e^{C_p/\ep}J^{C_p}N^{-p}.
\end{equation*}
These are full fields and fixed-time derivatives. After projection
and evaluation at the respective level times we obtain
\begin{equation}\label{smooth}
 \nm{D_N(\alpha,c)-D_\infty(\alpha,c)}
        \le e^{C_p/\ep}J^{C_p}N^{-p}.
\end{equation}
Indeed $c$ and its unit input variations have order $h+l$ norms
at most $C_l J^l$. Successive elliptic gains of two derivatives
in \eqref{ell}, with \eqref{composition}, give polynomial
bounds in $J$ on the initial fast field and its derivative at
every fixed higher order. On the starting trajectories up to a
slightly larger exit, the cutoff is inactive. In order $h$ the
fields are bounded and first variations cost $E$. Successive
gains of one derivative in the two heat integrals give
$e^{C_l/\ep}J^{C_l}$ at order $h+l$, since each differentiated
source there requires only products at the preceding order.
The equations at two more orders give these bounds for velocities.

Project and subtract the elliptic equations and their variations.
Using \eqref{ellrank} with the tail estimated at order $h+p+2$
gives the initial error $C_p J^{C_p}N^{-p}$, also for the first
label derivatives. More explicitly, in the differentiated equation
the coefficient difference costs the field error in $X^h$ by
\eqref{mult}, and the same elliptic inverse applies.
The initial velocities have this error as well since \eqref{ell}
expresses $\Delta U_K$ by the projected reaction. In the evolution
and the variational equations, all tails, including those of the
velocity, cost $e^{C_p/\ep}J^{C_p}N^{-p}$. Subtraction and Gronwall
in $X^h$ prove \eqref{commontime}. On $[-\beta,0]$ the short
interval gives the bound $C_p J^{C_p}N^{-p}$.

For \eqref{smooth} the level shift costs at most the mean error
divided by $c\ep$ by \eqref{velocitycone}. Interior bounds on
$\partial_t D_{t,c}\mathfrak B_K$ absorb this cost after increasing
$C_p$. This argument continues through both crossings when the
field error is smaller than the margin to the enlarged exit.
Otherwise use the individual bounds, again increasing $C_p$.

For $N\ge J$, $\nn{c_K-P_Jw}h=O(\ep)$ for $K=N,\infty$ by
\eqref{entry}. The starting data at time zero thus differ in
order $h-1$ from $(U_\infty(b_0+w),b_0+w)$ by $O(\ep+J^{-1})$,
by \eqref{initialB}, \eqref{ell-weak} and \eqref{ellrank}.
Apply \eqref{level} and \eqref{inner} to bound both
starting ages $\ep(T_K^B+\beta)$ by $\Theta_R+o(1)$.
Since $\sigma'_J<\ep\mu_J$ and $\mu_J/M=1+O(J^{-1})$,
\eqref{invbound} is at most $\exp((\Theta_R+o(1))M)$.
The label change in the matrices costs $E\nn{c_N-c_\infty}h$
by the second variations, interior regularity and implicit
differentiation of the level time. Combine \eqref{phys} and
\eqref{smooth} with $p>2h+2$. Under \eqref{rankcond} the
matrix error times the larger inverse norm tends to zero.
Thus the ranges have gap $o(1)$ and their inverses have
relative error $o(1)$ by \eqref{relbound}. Now apply
\eqref{test} and \eqref{invtest}.
For $g=0$, $c_K=e^{-\ep\beta\Delta}P_J w$ for both ranks, so
one may use \eqref{smooth} alone with $p$ sufficiently large.
\end{proof}

\subsection{Resolution on the incoming coefficient box}
For the joint limit we impose the slow widths of \eqref{box}
on every mode of the physical PDE input and intersect this box
with a fixed ball. We take $L=\pi$, equivalently the translated
interval $[0,\pi]$, so $\mu_j=j^2$. Put
\begin{equation}\label{boxdata}
 \begin{aligned}
 \mathcal X_\ep&=\{w\in W^h:\nn wh\le R,\ |w_i|\le c_i\ep^{4/3}
                                            \text{ for all }i\ge1\},\\
 c_* q_i^{-h/2}&\le c_i\le C_*,\qquad c_*>0,\quad 0<R\le r/4,\\
 \vartheta_\rho&=\ep(T_\rho^A+\beta),\qquad
 \Delta_\ep=(2h+2)\frac{\log N}{M}-\vartheta_\rho .
 \end{aligned}
\end{equation}
Here $w_i$ are ordinary cosine coefficients. With the upper
widths in \eqref{boxdata}, smoothing at positive slow ages will
bound the effect of fluctuations on $\dot a$ by $O(\ep^{8/3})$.
This allows us to retain the homogeneous delay in the rank
condition. We take $\ep\downarrow0$, $N\to\infty$.

\begin{theorem}\label{thm:box}
Restrict the suprema in $G_N^\ep$ and $I_N^\ep$ to
$\mathcal X_\ep$. Then the following assertions hold.
\begin{enumerate}
\item If $\Delta_\ep\ge C\ep^{8/3}$ with $C$ sufficiently large,
both suprema tend to zero uniformly for $0\le\alpha\le\rho$.
\item Suppose for some fixed $B_0>0$ that
\begin{equation}\label{boxcond}
 |g_{vv}(a_i,b_0,\ep)|\ge J^{-B_0},\qquad
                  M\Delta_\ep/\log J\longrightarrow-\infty .
\end{equation}
Then at exit the gap tends to one along inputs whose norms
tend to zero faster than any power of $J^{-1}$. The relative
inverse error tends to one on these inputs if $N\ge J$, and
at zero input if $N<J$.
\end{enumerate}
\end{theorem}

\begin{proof}
\partlabel{1}
The lower bound on $\Delta_\ep$ implies $N\ge8J$ eventually
since $\vartheta_\rho\to b_0>0$. Let $d=\ep^{4/3}$ and
$1/2<s<\min(1,h)$. Then
$\nn w{-s}\le C d$ since $\sum q_j^{-s}<\infty$.
For $K=N,\infty$ one has
$\nn{c_K-P_Jw}h\le C\ep^{10}$ by \eqref{initialB}, \eqref{sum}
and \eqref{chooseJ}. The starting solutions at zero thus satisfy
\[
 |a(0)-a_i|+\nn{y(0)}{-s}+\nn{z(0)}{-s}\le C d
\]
by elliptic inversion at order $-s$. The proof of \eqref{fluc}
works also in this order by \eqref{mult}, giving
$\nn y{-s}+\nn z{-s}\le C d$. At fixed positive slow ages
gain $s$ derivatives in the heat integrals for the fluctuations.
The integrable singularity has exponent $s/2$ in the respective
time variables and the fast convolution has exponential decay.
Thus $\nn y0+\nn z0\le C d$ there.

The terms linear in $y,z$ vanish upon averaging. Hence at those
ages
\[
 |\dot a-f(a,b,\ep)|\le C(\nn y0^2+\nn z0^2)
 \le C d^2=C\ep^{8/3}.
\]
Scalar contraction on the second half of a regular strip gives
$|a-A|\le C d^2$
at its end. Thereafter $A(t\pm C_1d^2/\ep)$ are upper and lower
solutions for large $C_1$ since $\dot A\ge c\ep$ and
$-f_v\ge1/2$. Use the slightly enlarged exit in this comparison.
Thus the starting ages including $\ep\beta$ are at most
$\vartheta_\rho+C_1d^2$. By \eqref{invbound} the logarithm of
each inverse norm is at most $(\vartheta_\rho+C_2d^2)M$.
The matrix discrepancy is at most $J^{C_3}N^{-2h-2}$ by
\eqref{phys} and \eqref{smooth}. Since $\log J=o(d^2M)$, the product of the discrepancy with
either inverse norm tends to zero for $C>C_2$.
Apply \eqref{test}, \eqref{relbound} and \eqref{invtest}.

\partlabel{2}
For $N<J$ take $j=J-1$ and the input
$w=e^{-M\vartheta_\rho+\sqrt j}e_{j-l}$ of \eqref{turnscale}
in the proof of Theorem~\ref{thm:C} for ranks below $J$.
Its norm is $O(J^h e^{-M\vartheta_\rho+\sqrt j})$, smaller than
every power of $J^{-1}$ and admissible by \eqref{boxdata}.
Corollary~\ref{cor:inverse} treats the inverse at zero.

For $N\ge J$ we construct a physical input with zero projection
at rank $N$ that shifts the last few PDE starting coordinates.
We first arrange the shift using two high labels, then correct
the lower labels to impose the exact physical condition.

\step{1}{The omitted frequencies}
Let $j=J-1$, $\vartheta=\vartheta_\rho$ and $D=-M\Delta_\ep$.
Choose $\Xi$ with $\log J=o(\Xi)$ and
$\Xi=o(\min(D,J))$, and set $\delta=\exp(-\vartheta M+\Xi)$.
At $S_0=T_\rho^A+\beta$ choose $l$ maximizing $|E_{jl}|$ in
\eqref{pairlb} of Lemma~\ref{lem:pair} and set $i_0=j-l$.
By the first paragraph of the proof of Proposition~\ref{prop:small},
the component of
$D_c^2\mathfrak B(T_\rho^A,0)[e_{i_0},\unit j]$ normal to
$F^\circ$ in $\mathcal L_l$ has norm at least $J^{-C}$.
Replacing $\unit{i_0}$ by $e_{i_0}$ only increases the norm.
Among frequencies below $J$ only $i_0$ in the first slot
contributes there.

With $G_0=g_{vv}(a_i,b_0,\ep)$ take the high input labels
\begin{equation}\label{twohigh}
 \begin{aligned}
 k_*&=\left\lceil e^\Xi\max\{N,\exp(b_0M/[4(2h+2)])\}\right\rceil,\\
 y_*&=\gamma(e_{k_*}+\operatorname{sgn}(G_0)e_{k_*+i_0}),\qquad
 \gamma^2=\sqrt2\,\delta\,(k_*^2+(k_*+i_0)^2)/|G_0|.
 \end{aligned}
\end{equation}
Thus $k_*\ge e^{cM}$, $N/k_*\le e^{-\Xi}$ and
\begin{equation}\label{smalltail}
 \delta J^h+k_*^h\gamma\le e^{-cD}.
\end{equation}
Indeed $D\le\vartheta M$,
$(2h+2)\log k_*\le\vartheta M-c'D+O(\Xi)$ and
$\log(1/|G_0|)\le B_0\log J$.

In Diagram~\ref{diag:beats} the first product changes the slow
entrance $Z(\xi)=z_\infty(0,\xi)$ when we add $y_*$. We correct
the retained labels $p=P_N\xi$ to impose $P_Nw=0$ for $w=Z(p+y_*)$.
The second product then changes a tangent direction at exit.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \node[anchor=west] at (0,5.55) {\textbf{Entrance}\enspace Omitted labels};
 \draw[axis] (0,3.47)--(6.53,3.47);
 \foreach \X/\l in {1.25/i_0,4.60/k_*,5.85/{k_*+i_0}}
     \node[below] at (\X,3.43) {$\l$};
 \foreach \X in {4.60,5.85} \fill[ocean] (\X,3.47) circle (2.5pt);
 \fill[rust] (1.25,3.47) circle (2.5pt);
 \draw[ink] (4.6,3.70)--(4.6,3.81)--(5.85,3.81)--(5.85,3.70);
 \draw[->,rust,thick] (5.22,3.86) .. controls (4.35,5.04)
    and (1.35,5.02) .. (1.25,3.58);
 \node[rust] at (3.01,5.05) {$g_{vv}$};
 \foreach \X/\l in {2.16/J,3.28/N}{
   \draw[densely dashed,ink] (\X,3.30)--(\X,3.90);
   \node[below] at (\X,3.32) {$\l$};}
 \node[anchor=west,align=left] at (7.06,4.41)
  {Starting label\enspace $+\delta e_{i_0}$\\
   Induced change\enspace $-\delta e_{i_0}$ to leading order\\
   After correction\enspace $w=Z(p+y_*)$\\
   $P_Nw=0$, \quad $P_Jp=\delta e_{i_0}+o_{L^2}(\delta)$};
 \draw[ink!45,thin] (0,2.55)--(14.08,2.55);
 \node[anchor=west] at (0,2.17) {\textbf{Exit}\enspace Starting label and last column};
 \draw[axis] (0,.5)--(6.53,.5);
 \foreach \X/\l in {1.25/l,3.82/{i_0},5.07/j,6/J}
   \node[below] at (\X,.47) {$\l$};
 \foreach \X in {3.82,5.07} \fill[ocean] (\X,.50) circle (2.5pt);
 \fill[rust] (1.25,.5) circle (2.5pt);
 \draw[densely dashed,ink] (6,.32)--(6,1.16);
 \draw[ink] (3.82,.72)--(3.82,.83)--(5.07,.83)--(5.07,.72);
 \draw[->,rust,thick] (4.45,.87) .. controls (3.61,1.85)
   and (1.32,1.86) .. (1.25,.61);
 \node[rust] at (2.74,1.24) {$l=j-i_0$};
 \begin{scope}[shift={(8.34,.57)}]
   \draw[branch] (-1.05,.42)--(1.25,-.50);
   \draw[trajectory,->] (0,0)--(.52,1.30);
   \draw[iris,dashed,thick,->] (0,0)--(1.42,.94);
   \draw[ink,dotted,thick] (1.42,.94)--(.52,1.30);
   \draw[ink] (.15,-.06)--(.21,.09)--(.06,.15);
   \node[ink,anchor=east] at (-.30,1.18) {$\mathcal L_l$};
 \end{scope}
 \node[anchor=west,align=left] at (9.96,1.04)
  {Normal to the old line\\$j=J-1$, \ $l\in\{0,1,2\}$\\
   For $l=0$, $i_0=j$ and\\the velocity spans the line.};
\end{tikzpicture}
\diagramcaption{Two products on frequency axes (schematic for $N>J$, $l>0$, not to scale).}
\label{diag:beats}
\end{figure}
\step{2}{Cancellation in the slow entrance}
We claim
\begin{equation}\label{cancel}
 \nn{P_N Z(\delta e_{i_0}+y_*)}{-h}=o(J^{-h}\delta).
\end{equation}
With $\tau=0$ let $Y$ be the sum of the two nonzero differences
in \eqref{increment} added to the starting path at
$c=\delta e_{i_0}$. On $0\le t\le1$ the cutoff is inactive.
For $\omega=\ep k_*^2$, \eqref{single} gives
\begin{equation}\label{Yfree}
 \begin{aligned}
 \nn{Y(t)}h&\le J^C k_*^h\gamma e^{-\omega t},\qquad
 \nn{Y(t)}0\le J^C\gamma e^{-\omega t},\\
 \nn{Y(t)-(0,e^{\ep t\Delta}y_*)}0
    &\le J^C\gamma(k_*^{-\alpha_h}+t)e^{-\omega t}.
 \end{aligned}
\end{equation}
For the last bound use \eqref{single} off the distinguished
rows and integrate the weighted distinguished equation from
zero, where its value is prescribed. The source in the latter
equation is bounded by $J^C\gamma$ in ordinary units.

Separate the linear reaction matrix at the homogeneous solution
in the equation for $Y$ and denote the other source by
$(F_1,\ep F_2)$. Put $H_2(t)=G_0 Q[(e^{\ep t\Delta}y_*)^2]/2$.
Then
\begin{equation}\label{Yforce}
 \begin{aligned}
 \nn{(F_1,F_2)}{-h}
 &\le J^C(\gamma^2e^{-2\omega t}+\delta\gamma e^{-\omega t}),\\
 \nn{F_2-H_2}{-h}
 &\le J^C\big[(k_*^{-\alpha_h}+t+k_*^h\gamma)
           \gamma^2e^{-2\omega t}+\delta\gamma e^{-\omega t}\big].
 \end{aligned}
\end{equation}
Indeed the background differs from the homogeneous one by
$J^C O(\delta)$ in order $h$. Use
$L^2\cdot L^2\subset X^{-h}$ by duality in the quadratic terms,
with \eqref{Yfree}. A fast input costs the small factor in its
last line, the cubic remainder costs a supremum norm, and the
homogeneous coefficient changes by $O(t)$.

All linear diffusion rates on $P_N$ are at most $N^2=o(\omega)$.
The linearized homogeneous equation preserves the projection.
Integrate it backwards from $t=1$ in the weight $e^{\omega t/2}$.
The terminal contribution is at most $J^C\gamma e^{-\omega/2}$
and the integral costs $O(1/\omega)$, so the bounded linear
reaction can be absorbed. By \eqref{Yforce},
\[
 \sup_{0\le t\le1}e^{\omega t/2}\nn{P_N Y(t)}{-h}
                         \le J^C\gamma^2/\omega .
\]
Here $\delta/\gamma$ is exponentially small in $M$.
In the slow equation at zero the contribution from the linear
reaction is at most $J^C\ep\gamma^2/\omega^2$. Replacing $F_2$
by $H_2$ costs at most
\[
 J^C\frac{\ep\gamma^2}{\omega}
   (k_*^{-\alpha_h}+\omega^{-1}+k_*^h\gamma+\delta/\gamma)
                 =o(J^{-h}\delta)
\]
by \eqref{boxcond} and \eqref{smalltail}. Only frequency $i_0$
survives in $P_N H_2$. The tail after $t=1$ of its heat integral
is exponentially small. Thus its contribution is
\[
 -\ep\int_0^\infty e^{-\ep t\Delta}P_N H_2(t)\dd t
 =-\frac{|G_0|\gamma^2 e_{i_0}}
          {\sqrt2\,[k_*^2+(k_*+i_0)^2-i_0^2]}
 =-\delta e_{i_0}+o_{X^{-h}}(J^{-h}\delta).
\]
The starting slow component differs at zero from $\delta e_{i_0}$
by at most $C\beta(1+J^2)J^{-h}\delta$ in order $-h$ by the
short slow integral. This proves \eqref{cancel} without any
smallness assumption on the past of the two waves.

\step{3}{Exact matching and the gap}
Solve $P_N Z(p+y_*)=0$ for $p\in P_N W^h$. The derivative of
$Z-\id$ is smaller than $1/4$ in order $h$ by \eqref{entry},
so contraction on a ball of radius $C e^{-cD}$ gives $p$.
Apply \eqref{weakprefix} at PDE rank with $m=N$ and the same
tail $y_*$ on both labels. Together with \eqref{cancel} this gives
\[
 \nn{p-\delta e_{i_0}}{-h}=o(J^{-h}\delta),\qquad
 c_\infty=P_Jp,\qquad \nn{c_\infty-\delta e_{i_0}}0=o(\delta).
\]
The physical input $w=Z(p+y_*)$ satisfies $P_N w=0$ and
$\nn wh\le C e^{-cD}$. Hence $w\in\mathcal X_\ep$ by the lower
width bound and $D/\log J\to\infty$.

Use \eqref{graph} at the PDE starting crossing with
$R'=C J^h\delta$. By \eqref{angleop} and \eqref{normop} the
last normalized column of $\mathcal J(c_\infty)$ has normal
output at $l$ of size at least $J^{-C}e^\Xi$ by Step~1 and the coefficient at
$i_0$ just found. It tends to infinity. Thus the starting plane
has gap tending to one from $F^\circ$. By \eqref{meanchange},
\eqref{Vtail} and Lemma~\ref{lem:relative} the same holds for
the actual PDE plane. The finite input is zero, so its plane
has gap $o(1)$ from $F^\circ$ by the same estimates.

For the inverse take $y\in\ran D_\infty(\rho,c_\infty)$ with
$\nn yh=1$. Lift it by the same time and label coefficients to
$\widetilde y\in\ran(\mathfrak B_t,D_c\mathfrak B)$ at the PDE
starting crossing. Then $P\widetilde y=y$ and $\nn{\widetilde y}h\le C$
by \eqref{Vtail} and the slow mean. The coefficients of
$\widetilde y$ in \eqref{graph} have norm at most
$J^C e^\Xi$, since $\nm C\le J^C e^\Xi$ for these labels and
the map after precomposition with $\id-P^\circ C$ has minimum
gain at least $1-o(1)$. On all but the last column $C$ has
norm at most $J^C e^{\Xi-\vartheta(M-\mu_{j-1})}$. Even after
multiplication by the coefficient bound this is $o(1)$ since
$\Xi=o(J)$. Projecting onto the normal at $l$ bounds the last
coefficient by $J^C e^{-\Xi}$. Undoing the column normalizations
and using the homogeneous last column at rank $N$ gives
\[
 \nm{D_\infty^\dagger}\le
 J^C(e^{\vartheta M-\Xi}+e^{\vartheta\mu_{j-1}+\Xi})
 =o(e^{\vartheta M}),\qquad \nm{D_N^\dagger}\ge c e^{\vartheta M}.
\]
The relative error tends to one by \eqref{invtest}.
\end{proof}

\subsection{The delay in the rank condition}
The homogeneous age $\vartheta_\rho$ in \eqref{boxdata} has a
logarithmic correction depending
on $\lambda=f_{uuu}(0,0,0)/6$. In the present normalization,
\begin{equation}\label{logdelay}
 \vartheta_\rho=b_0+\zeta_A\ep^{2/3}
                    -(\lambda/3)\ep|\log\ep|+O(\ep).
\end{equation}
We give the calculation because \eqref{homexit} alone does not
resolve this scale. Put $X=A/\eta$, $s=(\theta-b_0)/\eta^2$
and recall $W(s)=\Ai'(-s)/\Ai(-s)$.
For $s\le-D_0$ with $D_0$ large, $|X|\le C\sqrt{-s}$ and
$X+W(s)\le-c\sqrt{-s}$ by \eqref{strip}, \eqref{trackroot}
on constants and the Airy asymptotics in Step~4 of the proof
of Proposition~\ref{prop:pass}.
The error in $X_s-X^2-s$ is at most $C\eta(1+|s|^{3/2})$ by
\eqref{eq}. Integrating the difference from $W$ with coefficient
$X+W$ from $-b_0/\eta^2$ gives $O(\eta)$ at $-D_0$, since the
initial $O(\eta^{-1})$ term decays exponentially. Continuous
dependence and $W'>0$ give the same bound for the shift in $s$
at fixed large positive $X_0$.

For $X_0\le X\le\rho/\eta$ the remaining $s$ interval is bounded
and
\[
 X_s=X^2+s+\lambda\eta X^3+O\big(\eta(1+X)+\eta^2 X^4\big).
\]
Let $s(X)$ invert the actual inner solution, so $X(s(X))=X$,
and let $W(s_A(X))=X$ for the Airy quotient. The denominators
in the inverse equations are at least $cX^2$. Expanding gives
\[
 (s-s_A)'=-\lambda\eta/X+
  O\big(\eta/X^3+\eta^2+|s-s_A|/X^4\big).
\]
Gronwall gives $|s-s_A|\le C\eta(1+\log X)$, so the integrated
remainder is $O(\eta)$. Since $s_A(\rho/\eta)=\zeta_A+O(\eta)$,
$\eta^3=\ep$ and $\ep\beta=o(\ep)$, this proves \eqref{logdelay}.

As a consequence, consider a smooth class admitting common choices
of sections, a common ball for the construction and a common $B$
in \eqref{chooseJ}. We require $|\lambda|<A_*$ for fixed $A_*>0$
and assume the class contains
\[
 f=u^2-v+\lambda u^3,\qquad g=\nu_0 v^2
      \quad(-A_*<\lambda<A_*)
\]
for one small nonzero constant $\nu_0$. Such common choices
are available, for instance, on bounded neighborhoods of these
pairs with common bounds on the finitely many derivatives used
in the construction. No uniform affine neighborhood in
\eqref{exponent} is needed here, since the passage estimates
hold with $\beta_h=\min(h,1)$ for all pairs. For either the
gap or the relative inverse error, uniform convergence on
$\mathcal X_\ep$ and $0\le\alpha\le\rho$ for every fixed pair
separately holds if and only if
\begin{equation}\label{boxiff}
 \liminf_{\ep\downarrow0}
 \frac{(2h+2)(\log N)/M-b_0-\zeta_A\ep^{2/3}}
      {\ep|\log\ep|}\ \ge\ A_*/3 .
\end{equation}
Indeed under \eqref{boxiff}, \eqref{logdelay} gives
$\liminf\Delta_\ep/(\ep|\log\ep|)\ge(A_*+\lambda)/3>0$
for each fixed $\lambda>-A_*$. Thus Theorem~\ref{thm:box}(1)
applies. If \eqref{boxiff} fails, choose $\lambda$ close enough
to $-A_*$ in the displayed family that
$\Delta_\ep\le-c\ep|\log\ep|$ on a subsequence. Then both
conditions in \eqref{boxcond} hold since $g_{vv}=2\nu_0\ne0$
and $M\ep|\log\ep|/\log J\to\infty$.
For an individual pair the failure criterion in
Theorem~\ref{thm:box}(2) requires the lower bound on $|g_{vv}|$
as well as the rank condition. Between the two criteria we
still have \eqref{test} and \eqref{invtest} for $N\ge J$.

\subsection{The strict threshold on a fixed ball}
We now replace the shrinking coefficient bounds by a fixed
ball about zero for each pair. The threshold differs from
\eqref{boxiff}.
In \eqref{rankcond} we can make $\Theta_R$ close to $b_0$
by reducing $R$, yet $\Theta_R$ can remain strictly larger
than $b_0$.

Take $L=\pi$ and a class of smooth pairs satisfying \eqref{eq}
that contains neighborhoods of $(u^2-v,0)$ and $(u^2-v-2v^2,0)$,
relative to \eqref{eq} in a sufficiently high finite $C^l$ norm
on a fixed local box. Assume common sufficiently small sections
and a common $J$ in \eqref{chooseJ} are available. These choices
use only finitely many derivative bounds. In particular we fix
$A_0=1/50$ first and include the smallness conditions at the
start of Appendix~\ref{app:boundary} in the choice of $b_0,\rho$.
The sections stay fixed for every subsequence and every radius.
Each pair may use its own smaller ball.

\begin{theorem}\label{thm:class}
Let $Z_N^\ep$ denote either $G_N^\ep$ or $I_N^\ep$. Along any
joint sequence $\ep\downarrow0$, $N\to\infty$, the following
are equivalent for each of the two choices.
\begin{enumerate}
\item Each pair admits a fixed $0<R\le r/4$ with
$\sup_{0\le\alpha\le\rho}Z_N^\ep(\alpha,R)\to0$.
\item One has
\begin{equation}\label{strict}
                (2h+2)\liminf \frac{\log N}{M}> b_0 .
\end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
\head{From (1) to (2)}
Take a subsequence on which $(2h+2)(\log N)/M$ tends to a
value at most $b_0$. For a value strictly below $b_0$ take
$f=u^2-v$, $g=\nu_0v^2$ with small fixed $\nu_0\ne0$.
By Theorem~\ref{thm:box}(2) convergence fails on every admissible
ball about zero, using for instance $c_i=1$. If the limit is $b_0$,
apply Proposition~\ref{prop:boundary} with $d=b_0/(2h+2)$.
Since $\Theta_R>b_0$, \eqref{threshold} gives failure for one
pair along one further subsequence on every sufficiently small
ball about zero, hence for all admissible radii by inclusion.

\head{From (2) to (1)}
For each pair take $R$ sufficiently small in \eqref{rankcond}
since $\Theta_R\to b_0$.
\end{proof}

Along a subsequence with $(\log N)/M\to b_0/(2h+2)$ the most
contracted directions at a nonconstant solution can mix many
Fourier modes.
In Theorem~\ref{thm:box} one omitted pair changes one starting
coefficient to leading order. In Appendix~\ref{app:boundary} we
need a displacement along $w_*$ in \eqref{rotates}. We realize it
with one pair per component in \eqref{manypairs} and verify the
resulting change in \eqref{effect}.

\section{Scope of the limits}\label{sec:scope}

At fixed small $\ep>0$ the answer to \cite[\S6]{E} depends on
the entrance. Theorem~\ref{thm:A} gives uniform $C^1$ convergence
of the augmented charts. The translation in \eqref{raw} preserves
the set rates \eqref{rankrate}--\eqref{joint} but precludes
uniform tangent convergence (Theorem~\ref{thm:prescription}).

The inverse convergence in Theorem~\ref{thm:A} uses normalized
duration at fixed $\ep$. In fast time for $K\ge J$ the inverse
norm grows according to \eqref{invcost}. The two relative errors
in \eqref{invtest} differ by $o(1)$. If either tends to zero,
so does the other, but this alone gives no vanishing bound for
the absolute error.

The rank criteria for Construction~\ref{construction} leave open
the optimal rank over all selections.
We have not identified our entrances with data obtained by
solving backward history equations for the split graphs
\cite[(20), (29)]{E}.

\appendix
\section{A fixed ball at the rank threshold}\label{app:boundary}

For $L=\pi$ the remaining case in the necessity proof of
Theorem~\ref{thm:class} is a subsequence with
$(\log N)/M\to b_0/(2h+2)$ at the threshold in \eqref{strict}.
We treat any positive finite limit to exhibit the dependence
on the contact time of a nonconstant solution.

Here are sufficient section bounds for the proof. Keep
$A_0=1/50$ and choose $C_h\ge1$ for both \eqref{mult} and the
embedding $X^h\subset L^\infty$. For $f=u^2-v-2v^2$ require that
$\gamma=-2u_b=2\sqrt{b_0+2b_0^2}$ satisfy
\begin{equation*}\tag{A.0}\label{fixedsections}
 5 C_h\gamma/A_0<1/2,\qquad
 \gamma\,\frac{2(2(5/A_0)^2+4)}{1.79 A_0}<1 .
\end{equation*}
Through a slightly enlarged exit we need
$4C_h\sup_t\nn uh<A_0/100$ and $\sup_t\nm{1+4v}_{L^\infty}\le2$,
with $\nn uh$ small enough for the adjoint contraction below.
On the homogeneous orbit $\nn uh=O(\sqrt{b_0}+\rho)$
and $\nn vh=O(b_0)$ for small $\ep$.
Choose the sections with strict margins there. The bounds persist
by \eqref{fluc}, \eqref{strip}, \eqref{velocitycone} and the short
evolution from \eqref{starter}, reducing only the ball and the
upper bound on $\ep$.

\begin{prop}\label{prop:boundary}
On a sequence with $(\log N)/M\to d\in(0,\infty)$ there are a
subsequence and a single smooth pair
\begin{equation}\label{flatpair}
 f=u^2-v-2v^2,\qquad g=\nu(\ep)v^2 ,
\end{equation}
where $\nu$ is flat at zero, such that $\Theta_R>b_0$ for every
sufficiently small fixed $R>0$ and, along the subsequence,
\begin{equation}\label{threshold}
 (2h+2)d<\Theta_R\quad\Longrightarrow\quad
 \left\{\, G_N^\ep(\rho,R)\longrightarrow1,\quad
                     \liminf I_N^\ep(\rho,R)>0\,\right\}.
\end{equation}
\end{prop}

Take a subsequence with $\ep$ decreasing at least geometrically,
and set $\nu=e^{-J}$ at its members. Smooth bumps equal to one
at the chosen parameters and supported on disjoint intervals of
lengths comparable with $\ep$ give one such smooth function after
weighting them by these values. Because $J\ge e^{1/\ep}$, the
function is flat and can be made arbitrarily small in any fixed
finite order by discarding finitely many terms.

The reduced fluctuation is $e^{\theta\Delta}w$. For a small first
cosine $z$ at $a=b=0$, \eqref{G} gives $G=-z+O_{X^h}(\nn zh^2)$,
since $\mu_1=1$. Thus $F=-\av{z^2}+O(\nn zh^3)$. The displacement
of the minimizing $a$ is quadratic. Consequently $b_f(z)<0$
and $\Theta_R>b_0$ by using a nonzero first cosine in the ball.
If $(2h+2)d<\Theta_R$, fix a cosine polynomial $w^0$ of norm
strictly below $R$ with
\begin{equation}\label{choicew}
                 \theta_0=T_\infty(w^0)>(2h+2)d .
\end{equation}
This follows from continuity of the contact time, here directly
from the heat formula, \eqref{fold} and the decreasing height.
We will find a starting label $c$ close to $w^0$ at which a change
of size $\exp(-(\theta_0+o(1))M)$ turns one direction of the
projected tangent through an angle tending to $\pi/2$.

\subsection{A starting label with a prescribed terminal normal}
Here $t$ is elapsed fast time from the start of \eqref{starter}.
The physical entrance is at $t=\beta$ and the rank-$N$ exit is
at $T=T_N^B(\rho,c)+\beta$. We write $B(t,c)$ for the two fields,
including the slow mean. All label derivatives of fields at $T$
are taken at fixed time before substitution. Set
\[
 p=\lceil\sqrt{A_0/\ep}\rceil,\qquad
 P_L=P_p Q,\qquad P_H=P_J-P_p .
\]
Write $D_L,D_H$ for derivatives with labels in these low and high
blocks. In particular $D_H a(T)$ denotes
$(D_H a)(T(c),c)$. Differentiating the identity $a(T(c),c)=\rho$
would include a time derivative as well.

We want a functional that vanishes on every projected tangent
column and takes value one on a pure fast vector of mean one.
We first arrange that $\delta a-mP_L\delta z$ vanishes on the
label columns. The low columns determine $m$, while the high
columns determine the correction $w_H$ to the starting label.
We can then cancel the velocity by adding a multiple of
$\delta b$, since $\dot b=-\ep$. Thus we set
\begin{equation}\label{mf}
 m=D_L a(T)(P_L D_L z(T))^{-1}.
\end{equation}

\begin{lemma}\label{lem:center}
One can choose $c=w^0+w_H$, $w_H=P_H w_H$,
$\nn{w_H}h=o(1)$, so that $\ep T\to\theta_0$ and
\begin{equation}\label{center}
 D_H a(T)-mP_L D_H z(T)=0,\qquad
 \nn m{L^2\to\R}\le e^{1.02 A_0 T}.
\end{equation}
\end{lemma}

\begin{proof}
We first solve the equation for the gradient of the terminal
mean at $\nu=0$, with a normalization removing its scalar growth.
We then estimate the change to $\nu=e^{-J}$.

\step{1}{A normalized adjoint}
For $\nu=0$ the slow variation is the heat operator and
$P_L D_H z=0$. Along the fast solution let
\begin{equation}\label{adj}
 -\dot\psi=\Delta\psi+P_N(2u\psi)+\lambda\psi,\qquad
 \lambda=-\av{2u\psi},\quad \psi(T)=1,\quad
 L(t)=\int_0^t\lambda(s)\dd s .
\end{equation}
The mean of $\psi$ is one. In the backward integral for $\psi-1$
the gap is one. On a unit ball in $X^h$ for $\psi-1$ the nonlinear
term has Lipschitz constant $C\sup_t\nn uh$. Hence contraction
gives a bounded solution with
$\sup\nn{\psi-1}h\le C\sup\nn{Qu}h$. In particular
$\nn\psi h\le2$, $\nm\psi_{L^\infty}\le2$, and $|\lambda|$ and the
multiplication norms of $2u$ on $X^h,L^2$ are below $A_0/100$
by the section bounds and the choice of ball. For
$\dot U=\Delta U+P_N(2uU)+D$ we have
\begin{equation}\label{adjid}
 e^{L(T)}\av{U(T)}=\av{\psi(0)U(0)}
                    +\int_0^T e^{L(t)}\av{\psi(t)D(t)}\dd t
\end{equation}
by differentiating the pairing.

Put $U=U_N(b_0+c)$ and recall $\gamma=-2u_b>0$. Set
$K_b=(-\Delta-P_N(2U\,\cdot))^{-1}$ on retained modes. With
$q^b=-1-4(b_0+c)$ and $q(t)=-1-4v(t)$, the $L^2$ gradient
representing $e^{L(T)}D_H a(T)$ is
\begin{equation}\label{gradient}
 \mathcal K(c)=P_H\left(q^b K_b\psi(0)
          +\int_0^T e^{L(t)}e^{\ep t\Delta}(q(t)\psi(t))\dd t\right)
\end{equation}
by \eqref{adjid}, self-adjointness and the elliptic derivative.
When differentiating the resulting map $\mathcal K(c)$ we include
the variation of $T(c)$ in the adjoint and the integral.

\step{2}{Invertibility on the high block}
We show
\begin{equation}\label{gradientbound}
 \nn{\mathcal K(w^0)}h=o(1),\qquad
 \nn{\id+(\gamma/4)D_H\mathcal K(c)}{h\to h}<1/2 .
\end{equation}
At $c=0$, $K_b1=1/\gamma$ and $\psi=1$.
Once the sections are fixed, $\gamma K_b\psi(0)$ is arbitrarily
close to one in $X^h$ on a small ball by elliptic continuity,
\eqref{fluc} and \eqref{adj}. On a unit high input the initial
fast variation is arbitrarily small in $X^h$ as the ball is
reduced and $p\to\infty$, by comparison with the multiplier
$q_{\rm b}/(\mu_j-p_{\rm b})$.

For the fast variation use the forward supremum norm weighted by
$e^{-A_0 t/8}$. The forcing by the constant part of $q(t)$ times
the slow variation has frequencies $\ge p$ and costs $O(1/\mu_p)$
after fast heat integration. The remaining forcing is small by
the ball size, and $2u$ is absorbed since its multiplier norm is
below $A_0/100$. Hence the weighted norm is arbitrarily small.
The same is true for the corresponding variations of $\psi,\lambda$
by differentiation in \eqref{adj}, since the backward nonconstant
gap exceeds $A_0/8$. The moving endpoint contributes boundary
data at most $C|DT|$ before weighting, using $\psi(T)=1$.
The first variations are uniformly bounded on $[0,\beta]$.
Starting at the physical entrance at elapsed time $\beta$,
we apply \eqref{level} with $s=h$ at the exit level $\rho$.
The resulting bound on the slow time difference gives
$\ep\nm{DT}\le C$ in elapsed fast time. Thus the weighted
boundary term tends to zero.

In the first term of \eqref{gradient}, the derivative of $q^b$
gives $-\id$ after multiplication by $\gamma/4$ up to an
arbitrarily small error. The other terms are small by the
preceding bounds and $DK_b=K_b P_N(2DU\,\cdot)K_b$. In the
integral the projected heat factor is at most $e^{-A_0 t}$.
The differentiated $\psi$ and $L$ cost an arbitrarily small
multiple of $(1+t)e^{A_0t/8}$. For $Dq=-4e^{\ep t\Delta}$ on
the high block, the integral before scaling costs at most
$8 C_h\int_0^\infty e^{-1.99A_0t}\dd t<5C_h/A_0$. This uses
both heat factors and $|\lambda|\le A_0/100$. After scaling,
\eqref{fixedsections} bounds this contribution by $1/8$.
The endpoint term is exponentially small. This proves the
derivative bound. At $w^0$ the elliptic term is bounded in $X^{h+1}$, as
are the fields on any bounded initial time interval since $w^0$
is a fixed polynomial. The same holds for $\psi$ by gaining one
derivative in the backward integral. The high projection
therefore tends to zero on that interval. The remaining integral
has a uniformly exponentially decaying bound. This proves the
first assertion in \eqref{gradientbound}.

\step{3}{The small feedback}
Changing from $\nu=0$ to $\nu=e^{-J}$ changes fields, crossing
times and the first three label derivatives by at most
\begin{equation}\label{tiny}
 e^{-J}e^{C/\ep}J^C\le e^{-J/2}.
\end{equation}
For the fields this holds in $X^h$, allowing input units in
$L^2$ on the first $J$ frequencies. Indeed each input conversion
costs at most $C J^h$. Apply Gronwall to the difference and
its variations over length $O(1/\ep)$, then differentiate the
level condition using positive-age smoothing. The comparison
extends to the two nearby terminal times by the margin beyond
exit. The same estimate holds for the adjoint by \eqref{adj}.

At zero feedback the inverse in \eqref{mf} has $L^2$ norm at
most $e^{A_0T}$ since $\ep\mu_{p-1}<A_0$. Perturbation gives
$2e^{A_0T}$ at the chosen feedback. On unit $L^2$ inputs the
fast variation at zero feedback is bounded by
$C(1+T)e^{A_0T/100}$ by the elliptic inverse and the potential
bound. This proves the claimed estimate for $m$. Differentiating
the inverse in \eqref{mf} costs at most $e^{C/\ep}J^C$ and
$P_LD_H z(T)$ is zero at $\nu=0$. Thus the gradient representing
$e^{L(T)}(D_H a-mP_LD_Hz)$ differs from $\mathcal K$ by at most
\eqref{tiny}, with a changed $C$, in $C^1$ in order $h$.
This includes the conversion of an $L^2$ gradient to $X^h$.
Consequently \eqref{gradientbound} holds for the corrected
gradient with $2/3$ in place of $1/2$. Adding $\gamma/4$ times
that gradient at $w^0+w_H$ to $w_H$ gives a contraction on a
ball of radius $o(1)$ about zero in the high block. The fixed
point proves \eqref{center}. Finally $\ep T\to\theta_0$ by
\eqref{initialB}, \eqref{level}, \eqref{inner} and \eqref{choicew}.
\end{proof}

\subsection{A large change in the projected range}
At the label from Lemma~\ref{lem:center}, write
$\mathcal A=P(B_t,D_c B)(T,c)$ with $P$ as in \eqref{polar} and
$F=\ran\mathcal A$. In the projected Hilbert space define
\[
 \mathcal N(\delta u,\delta b+\delta z)=
 \av{\delta u}-mP_L\delta z+
                \frac{\dot a-mP_L\dot z}{\ep}\,\delta b .
\]
Then $\mathcal N|_F=0$ by \eqref{mf} and \eqref{center}. Its norm is at
most $e^{1.04 A_0T}$ by the interior velocity bounds. Thus for
any projected pure fast vector $V$ with mean one,
\begin{equation}\label{normal}
                    \dist(V,F)\ge e^{-1.04 A_0 T}.
\end{equation}

Diagram~\ref{diag:normal} relates these three cancellations to the
change of range. For a linear functional $\ell$ on $F$, the
leading map in \eqref{rankone} adds $\chi V\ell(u)$ to $u\in F$.
If $v=\operatorname{pr}_F V$ and $\chi\ell(v)=-1$, then $-v$ maps
to $V-v$, normal to $F$. Lemma~\ref{lem:rotate} will also treat
the case of small $|\ell(v)|$.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,>=Latex,font=\small]
 \node[anchor=west] at (0,2.78) {\textbf{Columns of $F$}};
 \foreach \yy/\name/\reason in {2.07/low labels/{$m$ in \eqref{mf}},
     1.23/high labels/{$w_H$ in \eqref{center}},.39/velocity/{$\delta b$ term}}{
   \node[anchor=west] at (0,\yy) {\name};
   \node[anchor=west] at (2.26,\yy) {\reason};
   \draw[->,ink,thick] (4.61,\yy)--(5.63,{1.23+.42*(\yy-1.23)});}
 \node[draw=ink!65,rounded corners,fill=ink!3,minimum height=1.58cm]
    at (6.65,1.23) {$\mathcal N|_F=0$};
 \begin{scope}[shift={(9.14,.43)}]
   \draw[branch] (-.91,0)--(3.87,0) node[right] {$F$};
   \draw[rust,thin] (0,-.42)--(0,1.75);
   \node[rotate=90,rust] at (-.43,.91) {image};
   \draw[trajectory,->] (0,0)--(0,1.75);
   \draw[iris,dashed,thick,->] (0,0)--(2.53,1.75);
   \draw[ink,densely dotted,thick] (0,1.75)--(2.53,1.75)--(2.53,0);
   \draw[ink] (.18,0)--(.18,.18)--(0,.18);
   \fill[ocean] (2.53,0) circle (1.7pt);
   \node[ocean,below] at (2.53,0) {$v=\operatorname{pr}_F V$};
   \node[iris,right] at (2.53,1.75) {$V$};
   \node[rust,above] at (0,1.75) {$V-v$};
   \node[anchor=west] at (1.08,2.29) {$\chi\ell(v)=-1$};
   \node at (1.43,-.90) {$u\mapsto u+\chi V\ell(u)$};
   \node[anchor=west] at (2.66,.78) {$-v\mapsto V-v$};
 \end{scope}
\end{tikzpicture}
\diagramcaption{The annihilator and a plane section of the leading map (schematic).}
\label{diag:normal}
\end{figure}

We now find $V$ from the second variation on high inputs.
Estimates in this subsection use $L^2$ on inputs and $X^h$ on
outputs, unless indicated otherwise.

\begin{lemma}\label{lem:hess}
There is a bounded projected pure fast vector $V$ of mean one
and a bilinear form $\mathcal Q$ on the high block such that,
on unit high inputs $y,w$,
\begin{equation}\label{hess}
 \begin{aligned}
 P D_c^2 B(T,c)[y,w]&=V e^{-L(T)}\mathcal Q(y,w)
                                      +O_{X^h}(e^{-1.6 A_0T}),\\
 |\mathcal Q(y,w)|&\le C,\qquad \mathcal Q(w,w)\le-c_1<0.
 \end{aligned}
\end{equation}
Here $L$ in \eqref{adj} is computed at zero feedback at the same
center and time. For both inputs supported on $\ep\mu_i\ge3A_0$
the error is $O_{X^h}(e^{-4A_0T})$.
\end{lemma}

\begin{proof}
It suffices to work at $\nu=0$ by \eqref{tiny}. For unit high
input $w$ the first fast variation $U_w$ then has terminal mean
of modulus at most $e^{-J/3}$ by \eqref{center} and \eqref{tiny},
since $P_LD_Hz=0$ at zero feedback. The slow variation is
$Z_w=e^{\ep t\Delta}w$. We have
\begin{equation}\label{strongdamp}
 \begin{aligned}
 \nn{U_w(t)}0&\le C e^{-0.9 A_0t}\quad(0\le t\le T),\\
 \nn{U_w(t)}h+\nn{Z_w(t)}h&\le C\ep^{-C} e^{-0.9 A_0t}\quad(1\le t\le T).
 \end{aligned}
\end{equation}
Indeed use $e^{0.9 A_0t}$ as weight, integrate the mean backwards
and all other fast rows forwards. The integral norms before
multiplication by $2u$ are at most $1/(0.9 A_0)$ and
$1/(1-0.9 A_0)$. The initial elliptic derivative is small in
$L^2$ on the high block, by comparison with the constant multiplier
as in Lemma~\ref{lem:center} using the supremum norm of the
potentials. Let $X=\sup_t e^{0.9 A_0t}\nn{U_w(t)}0$.
Since $\nn{Z_w(t)}0\le e^{-A_0t}$, we have
\[
 X\le2+\big((0.9 A_0)^{-1}+(1-0.9 A_0)^{-1}\big)
              (2+A_0 X/100),
\]
including the weighted terminal datum. Thus $X\le5/A_0$.
Gain higher orders by \eqref{heat}, using the slow heat formula
and successive fast interior estimates on
intervals of fixed length. For inputs of rate at least $3A_0$
the same argument permits $2.7 A_0$ in place of $0.9 A_0$.

The second variation has zero slow part, initial fast value
$K_b P_N D(0)$ and fast forcing $P_N D(t)$, where
$D(t)=2U_y U_w-4Z_y Z_w$. Its terminal mean is
$e^{-L(T)}\mathcal Q(y,w)$ by \eqref{adjid}, with
\[
 \mathcal Q(y,w)=\av{(K_b\psi(0))D(0)}
               +\int_0^T e^{L(t)}\av{\psi(t) D(t)}\dd t .
\]
The integral is bounded in modulus by
$2(2(5/A_0)^2+4)/(1.79 A_0)$ by \eqref{strongdamp} and
$|\lambda|\le A_0/100$. On $y=w$ the initial term is at most
$-3/\gamma$ since $\gamma K_b\psi(0)$ is close to one in
supremum norm and $U_w(0)$ is small in $L^2$.
By \eqref{fixedsections} the integral costs less than $1/\gamma$.
This proves the bounds for $\mathcal Q$.

Let $\phi(t)$ be the fast solution of the homogeneous linear
equation from the constant one, multiplied by $e^{L(t)}$.
Then $\av{\psi(t)\phi(t)}=1$. The nonconstant gap absorbs the
small potential $2u+\lambda$ and the pairing controls the mean,
so $\nn{\phi(t)}h\le C$. Put $V=P(\phi(T),0)$, of mean one.
From the second fast variation subtract its pairing with $\psi(t)$
times $\phi(t)$. The remainder is orthogonal to $\psi(t)$ and
solves the fast linear equation with source
$P_N D(t)-\phi(t)\av{\psi(t)D(t)}$. Its mean is bounded by a
constant times its fluctuation. Thus the nonconstant equation
has damping at least $1/2$ in order $h$ for small sections.
For the first unit use the $L^2$ estimate with $L^1$ source by
\eqref{strongdamp}. The heat bound from $L^1$ to $L^2$ is
$C(1+t^{-1/4})$ by summing squared multipliers, also after
projection. The initial elliptic inverse from $L^1$ to $L^2$
is bounded by the same summation for $\Delta-\gamma$ and
perturbation on $L^2$. On the next unit gain higher orders by
interior smoothing. Thereafter the source in $X^h$ is bounded
by $C\ep^{-C}e^{-1.8 A_0t}$. This gives a final remainder of
order $e^{-1.6 A_0T}$. For the higher rates the exponent in
the source is $5.4 A_0<1/2$, giving the improved estimate.
\end{proof}

Let $H_1:F\to P_H L^2$ return the high input of
$\mathcal A^{-1}$ on $F$, and put $s=\nm{H_1}^{-1}$. We now
locate a nearby starting label at which the projected range
differs maximally from $F$.

\begin{lemma}\label{lem:rotate}
One has $s=\exp(-(\theta_0+o(1))M)$. There exist a unit high
input $w_*$ and a signed scalar $\delta$ with
$|\delta|=\exp(-(\theta_0+o(1))M)$ such that for
$c'=c+\delta w_*$,
\begin{equation}\label{rotates}
 \gap\big(F,\ran D_\infty(\rho,\widetilde c)\big)\longrightarrow1
 \quad\text{whenever}\quad
 P_J\widetilde c=\widetilde c,\quad
 \nn{\widetilde c-c'}0\le|\delta|e^{-3A_0T}.
\end{equation}
\end{lemma}

\begin{proof}
We estimate the least gain on high inputs, then use
Lemma~\ref{lem:hess} to deform the range and check stability
under the indicated errors.

\step{1}{Input bounds}
By \eqref{invbound}, $s\ge\exp(-(\theta_0+o(1))M)$.
For the reverse bound apply \eqref{nearmax} since
$p=o(\sqrt\ep\,J)$. Rescaling that high input to unit $L^2$
norm costs at most $C J^h$. Thus there is a unit high input
of terminal norm at most $C J^h e^{-r'T}$. Since
$r'/(\ep M)\to1$, this proves the estimate on $s$.

On unit vectors of $F$ the time coefficient has modulus at most
$\ep^{-1}$. The low input of $\mathcal A^{-1}$ in $L^2$ has norm
at most
\begin{equation}\label{slowin}
                 e^{1.04 A_0T}(1+e^{-J/3}/s).
\end{equation}
Indeed in the slow equation projected onto $P_L$ use the
$2e^{A_0T}$ inverse bound in Step~3 of Lemma~\ref{lem:center},
\eqref{tiny} for the high-to-low term and the time coefficient.
Furthermore, on frequencies in the high
block of rate below $3A_0$ the norm of $s H_1$ is at most
$e^{-J/4}$. To see this, compare the slow response with heat
on those rows. The inverse heat multiplier costs at most
$e^{3A_0T}$, the norm of $s$ times the entire input is bounded
by \eqref{slowin}, and the output and velocity terms after
scaling cost $O(s/\ep)$ before inversion. Apply \eqref{tiny}.

\step{2}{Rotation of the range}
Choose a unit $e\in F$ with $\nn{w_*}0=1$ for $w_*=sH_1e$.
Set $\chi_*=e^{1.25A_0T}$ and let $\delta=\chi s e^{L(T)}$
with $|\chi|\le\chi_*$. Let $\mathcal A(c')$ denote the same
projected differential at label $c'$ and the original time $T$.
On $F$ one has
\begin{equation}\label{rankone}
 \mathcal A(c')\mathcal A^{-1}=\id_F+\chi V\ell+O(|\chi|e^{-2.8 A_0T}),
 \qquad \ell=\mathcal Q(w_*,sH_1\,\cdot),
\end{equation}
where $\id_F$ means inclusion. In fact on the high inputs
use the $e^{-4A_0T}$ remainder in \eqref{hess} above rate $3A_0$
and the $e^{-J/4}$ input bound below it, with
$|L(T)|\le A_0T/100$. The low and time terms cost at most
$|\chi|e^{C/\ep}J^C(s+e^{-J/3})$ by \eqref{slowin}. The same
bound absorbs the Taylor remainder using the third derivative
and the size of $s$. By \eqref{hess}, $\nm\ell$ is bounded
above and below since $|\ell(e)|\ge c_1$.

Put $v=\operatorname{pr}_F V$. If $|\ell(v)|\ge1/\chi_*$ choose
$\chi=-1/\ell(v)$ and apply \eqref{rankone} to $-v$. The main output
is $(\id-\operatorname{pr}_F)V$. Its norm is at least
$e^{-1.04 A_0T}$ by \eqref{normal}, whereas the error is
$O(e^{-1.55 A_0T})$. If $|\ell(v)|<1/\chi_*$ take $\chi=\chi_*$ and
choose $e'\in F$ with $\ell(e')=1$, $\nm{e'}\le C$.
Apply the map to $-\chi_*v+(1+\chi_*\ell(v))e'$. The main output is
\[
 \chi_*(\id-\operatorname{pr}_F)V+(1+\chi_*\ell(v))e'.
\]
Its normal part diverges by \eqref{normal}, the tangential
part stays bounded, and the absolute error is at most
$C \chi_*^2 e^{-2.8 A_0T}=o(1)$. In both cases
$c_2\le |\chi|\le \chi_*$ for a fixed $c_2>0$, so $\delta$ has
the asserted size and the gap tends to one by \eqref{gapnorm}.

\step{3}{The perturbations in \eqref{rotates}}
A label perturbation bounded by $|\delta|e^{-3A_0T}$ in $L^2$
adds at most $C|\chi|e^{-2.9 A_0T}$ to \eqref{rankone}.
For its high part pair with the high input using \eqref{hess}.
For a low direction paired with a unit high input we use the
bound $C e^{A_0T/100}$ for the second variation in $X^h$ at $T$.
Indeed at $\nu=0$ the low first variation in $L^2$ is at most
$C(1+t)e^{A_0t/100}$ at elapsed time $t$. Paired with
\eqref{strongdamp}, the product is integrable against $e^{L(t)}$
in $L^1$ in space. Use \eqref{adjid} for the mean and the
complementary damping and smoothing in Lemma~\ref{lem:hess}
for the other components. The change in feedback costs
\eqref{tiny}. The remaining input terms obey \eqref{slowin},
as in Step 2. This proves the stated perturbation bound.

We may now use the PDE at the perturbed label. At the common
elapsed time $T$ apply \eqref{commontime} and then $P$. Since
$\log N=(d+o(1))M$ and $\nm{\mathcal A^{-1}}\le
\exp((\theta_0+o(1))M)$ by \eqref{invbound}, using \eqref{commontime}
at any fixed order $l>\theta_0/d$ gives an error below $e^{-J}$
after composition with $\mathcal A^{-1}$. The shift from $T$ to
the PDE starting level time is at most $\exp(-(\theta_0+o(1))M)$
by the field estimate, the label displacement and transversality.
For this shift $\Delta t$ use the relative bound $Cu e^{Cu}$,
$u=(1+\ep J^2)|\Delta t|$, in the proof of Theorem~\ref{thm:test}
following \eqref{Vtail}. Even with the factor $C(1+E)/\ep$ for
separating the time column, the change of plane is $o(1)$,
independently of the perturbed inverse norm.
\end{proof}

\subsection{Realizing the displacement by an omitted slow input}
We finally realize the displacement in Lemma~\ref{lem:rotate}
while keeping the projected physical input unchanged. The
independence of $g$ from $u$ in \eqref{flatpair} permits us to
use just the slow equation on a short interval.

\begin{proof}[Proof of Proposition~\ref{prop:boundary}]
We construct the physical input, recover its PDE starting label
and test the inverses in the direction of the rotation.
Let $w_N$ be the physical slow fluctuation of the rank-$N$
starting solution at the entrance, at the label $c$ of
Lemma~\ref{lem:center}. Write $w_*=\sum_{p\le i<J}w_i^*e_i$
from Lemma~\ref{lem:rotate}. Define
\begin{equation}\label{manypairs}
 \begin{aligned}
 k_i&=4(i+1)N,\qquad
 Y=\sum_{p\le i<J}(a_i' e_{k_i}+b_i' e_{k_i+i}),\\
 |a_i'|&=|b_i'|,\qquad
 \frac{\sqrt2\,\nu a_i'b_i'}{k_i^2+(k_i+i)^2}=\delta w_i^* .
 \end{aligned}
\end{equation}
Take $w=w_N+Y$. Then $P_Nw=w_N$, so the rank-$N$ entrance
has labels $c$ and zero high tail. Use the Fourier $\ell^1$
norm $\|\cdot\|_{\mathcal W}$ of the even extension and
$\sigma=\|Y\|_{\mathcal W}$. By \eqref{choicew} and
$|\log\nu|=J=o(M)$,
\begin{equation}\label{wnorms}
 \sigma\le C J^C N\sqrt{|\delta|/\nu},\qquad
 \nn Yh\le C J^C N^{h+1}\sqrt{|\delta|/\nu}=o(1).
\end{equation}
Thus $\nn wh<R$ by \eqref{initialB} and Lemma~\ref{lem:center}.

\step{1}{A short slow interval}
Use slow time $s=b_0-b$ from the physical entrance, and
$s_0=J^{-5}$. Let $Z$ be the PDE slow fluctuation from $w_N$,
and $Z+D$ that from $w$. We show
\begin{equation}\label{effect}
 \nn{D(s_0)-e^{s_0\Delta}\delta w_*}h\le|\delta|e^{-4A_0T}.
\end{equation}
The background $Z$ has bounds $C_l J^{C_l}$ at each fixed
spatial order by the short starting evolution and the slow
equation. Write $Y_0(s)=e^{s\Delta}Y$ and $L_1$ for the
linearized slow solution from $Y$. Then
\begin{equation}\label{linearY}
 \begin{aligned}
 \nn{Y_0(s)}{\mathcal W}&\le\sigma e^{-N^2s},\\
 \nn{L_1(s)-Y_0(s)}{\mathcal W}&\le C\nu\sigma/N^2,\\
 \nn{L_1(s_0/2)}{\mathcal W}&\le C_l J^{C_l}\sigma N^{-l}
                                             \quad(l\ge1).
 \end{aligned}
\end{equation}
The second bound follows by integrating $2\nu Q((b+Z)L_1)$
and using the algebra inequality in $\mathcal W$.
For the last one evolve the adjoint from $s_0/4$ back to zero
on unit $L^2$ vectors. In reversed time it gains $l$ orders
with norm $C_l J^{C_l}$ by successive heat estimates on intervals
of length comparable with $s_0$, using the higher multiplier
bounds on $Z$. Pair with $Y$ supported above $N$, then use
one more forward gain for the $\mathcal W$ bound.

For $R_2=D-L_1$ the additional source is $\nu QD^2$. From
\eqref{linearY} the integral of $\nn{L_1}{\mathcal W}^2$
is $O(\sigma^2/N^2)$. The initial zero value and the integral
inequality, absorbing terms containing $R_2$ by continuation,
give $\sup\nn{R_2}{\mathcal W}\le C\nu\sigma^2/N^2$ and
\[
 R_2(s)=\nu\int_0^s e^{(s-l)\Delta}QY_0(l)^2\dd l
                              +O_{\mathcal W}(\nu^2\sigma^2/N^2).
\]
At $s=s_0/2$ the integral including its prefactor gives in row $i$
\[
 e^{-i^2s}\sqrt2\,\nu a_i'b_i'\frac{1-e^{-r_i s}}{r_i},
 \qquad r_i=k_i^2+(k_i+i)^2-i^2 .
\]
Apart from these within-pair differences, the products in
\eqref{manypairs} have either zero frequency, removed by $Q$,
or frequency at least $N$. The latter cost at most
$C\nu\sigma^2 s e^{-N^2s}$ in total. Thus the difference from
$e^{s\Delta}\delta w_*$ in $\mathcal W$ at $s_0/2$ is bounded by
\[
 C J^C|\delta|(\nu+N^{-2})+C_l J^{C_l}\sigma N^{-l}.
\]
On the remaining half interval $D$ solves a linear equation
with reaction $\nu Q((2b+2Z+D)\,\cdot)$. Its propagator gains
$h$ orders from $L^2$ at polynomial cost in $J$ by heat smoothing
on that interval. In detail the two fields have higher bounds
polynomial in $J$ away from $s=0$ by \eqref{wnorms},
\eqref{composition} and \eqref{heat}. On $X^h$ the propagator
differs from heat by $O(\nu)$ since the fields are bounded there.
At $s=s_0/2$ the total error
$\nn{D(s)-e^{s\Delta}\delta w_*}{\mathcal W}$ times any required
fixed power of $J$ is at most $|\delta|e^{-5A_0T}$ for sufficiently
large fixed $l$, since $\log N\sim dM$ and $\nu=e^{-J}$.
This proves \eqref{effect}.

\step{2}{Recovering the displaced starting label}
At $s_0$ the slow solution from $w$ differs from the PDE
starting solution at $c'=c+\delta w_*$ by
$o(|\delta|e^{-3A_0T})$ in $X^h$. Indeed \eqref{commontime}
on the short interval gives a full field error $C_l J^{C_l}N^{-l}$
at $c$ for each fixed $l$. Here we use $l>\theta_0/d$.
The heat change of $\delta w_*$
over the extra slow time $\ep\beta$ costs
$C|\delta|J^{h+2}\ep\beta$, and the change in the reaction
integral on the short interval costs $C\nu|\delta|J^h$.
Use $\beta=J^{-2h-6}$, $T\le3b_0/\ep$, $\log J\ge1/\ep$
and \eqref{effect}.

To convert this to an input estimate, compare the slow PDE orbit
from $w$ with the starting path at $c_\infty$. By \eqref{increment}
their $P_J$ components agree at $s=\ep\Tend$ measured from
the physical entrance. The extended slow sources are Lipschitz in
the slow field alone. On $[s_0,\ep\Tend]$ weight the difference
by $e^{r_1(s-s_0)}$, $r_1=(\mu_{J-1}+\mu_J)/2$. Integrate the
low rows backwards and the high rows forwards. Both integral
norms are $O(1/J)$, so the low difference at $s_0$ is bounded
by $C/J$ times the high difference there. On the other hand the
slow starting map at $s_0$ differs from inclusion by $o(1)$ in
derivative norm, since $(s_0+\ep\beta)J^2=o(1)$. Subtract the
starting path at $c'$ in the two projections. The low projection
differs from $c'-c_\infty$ by $o(1)\nn{c'-c_\infty}h$ plus the
preceding orbit error, and the high projection has the same bound
without the identity term. Absorption gives
$\nn{c_\infty-c'}h\le|\delta|e^{-3A_0T}$ for small $\ep$.

By \eqref{rotates} and the pointwise form of \eqref{test} the
gap at these physical inputs tends to one.

\step{3}{The inverse on the lost direction}
Return to $s=\nm{H_1}^{-1}$ of Lemma~\ref{lem:rotate}.
The components of $s\mathcal A^{-1}$
at input frequencies below $J/2$, and its time component, are
$o(1)$ on unit vectors of $F$ in the $L^2$ input norm. Indeed
the time coefficient costs at most $s/\ep$. Subtract its
contribution and consider the scaled slow variation in slow time.
Its initial norm is bounded by \eqref{slowin} and $\nm{sH_1}=1$.
Its final projection below $J$ has norm $O(s/\ep)$. The linear
slow reaction has norm $O(\nu)$ on $L^2$. With $\lambda$ the
midpoint of the gap above frequency $\lfloor J/2\rfloor$, use
weight $e^{\lambda\ep t}$ in elapsed fast time. Integration of
the lower rows backwards and the upper rows forwards costs
$O(\nu/J)$ times the weighted norm. The terminal datum costs
$O(e^{\lambda\ep T}s/\ep)=o(1)$ by the size of $s$. Hence the
weighted norm is bounded. At time zero the forward initial
term has no lower rows. The $L^2$ norm of the lower projection is thus
$O(e^{\lambda\ep T}s/\ep)+O(\nu/J)=o(1)$.

Let $\ell^\sharp\in F$ represent $\ell$ in \eqref{rankone}.
Since $e$ is a maximizing vector, $(sH_1)^*w_*=e$ and
$\nn{sH_1\ell^\sharp}0\ge|\ell(e)|\ge c_1$. We now return to
the input norm of \eqref{polar}. On $J/2\le i<J$ conversion
from $L^2$ to $X^h$ costs a factor comparable to $J^h$, and on
the lower block at most this factor. Thus the localization gives
\[
 c J^h/s\le\nm{\mathcal A^\dagger\ell^\sharp}
          \le C\nm{\mathcal A^\dagger}\le C' J^h/s .
\]
Write $F'=\ran D_\infty(\rho,c_\infty)$. Every unit vector in
$\ker_F\ell$ is within $o(1)$ of $F'$ by \eqref{rankone},
including the perturbations of Lemma~\ref{lem:rotate}.
Since the two ranges have equal dimension and gap tending to
one, some unit vector of $F$ has projection $o(1)$ on $F'$.
It is therefore orthogonal up to $o(1)$ to the unit ball of
$\ker_F\ell$. Thus its distance to one of the two unit multiples of
$\ell^\sharp$ tends to zero and
$\nm{\operatorname{pr}_{F'}\ell^\sharp}=o(1)$.
If $\nm{D_\infty^\dagger}\le2\nm{\mathcal A^\dagger}$, testing
on $\ell^\sharp$ now gives a positive lower bound for the
relative error since $D_\infty^\dagger$ vanishes on $(F')^\perp$.
Otherwise the norm ratio gives a lower bound of $1/2$.
Equation~\eqref{invtest} proves the inverse assertion.

The choice of $\nu$ and of the subsequence was independent of
$R$ and $w^0$. This proves \eqref{threshold} and completes the
proof of Theorem~\ref{thm:class}.
\end{proof}

\section{The starting dimension for the endpoint conditions}\label{app:starting}

The threshold \eqref{strict} involves the square of a very large
frequency. We ask whether the boundary conditions of
Figure~\ref{fig:bc} would permit a much smaller choice of $J$
in the smooth class. A slow rate just \emph{above} a fast rate
gives an obstruction already at entry. We work on $[0,\pi]$
and use the same small sections and cutoff as in
Construction~\ref{construction}.

\begin{prop}\label{prop:costJ}
Let $\bar J(\ep)\ge2$ with $\ep\log\bar J(\ep)\to0$.
There is a smooth reaction pair
\[
 f=u^2-v+F(u,v,\ep),\qquad g=0,
\]
with $F$ flat at $\ep=0$ and arbitrarily small in any prescribed
finite order. There is a sequence $\ep_n\downarrow0$,
$N_n=j_n+1$ with $j_n>\bar J(\ep_n)$ such that the following
holds for every $2\le J\le\bar J(\ep_n)$ on this same sequence.
There are labels $c=c(n,J)\to0$ uniformly in $J$, $x=0$,
with the following property. For any prescription given by
\eqref{starter}, \eqref{increment} and \eqref{chart}, assume
differentiability in $x_j$ at entry and zero change for zero
distinguished datum. Then with $\ep=\ep_n$, $j=j_n$, $N=N_n$,
\begin{equation}\label{smallJ}
           \nn{\partial_{x_j}u_N(0,c)}h\ge e^{c_0/\ep}
\end{equation}
for some $c_0>0$ independent of $J$.
\end{prop}

Thus under the proposed common bound the estimate \eqref{entry}
fails for this rule on $\Ball_N(r)$ for every fixed small $r>0$.
The reaction can depend on
$\bar J$. This gives no pointwise lower bound on $J$ for each
fixed reaction or for other entrance prescriptions.

\begin{proof}
We arrange a weak transfer between two frequencies on the
attracting strip. A backward integral for the lower rate will
amplify this transfer. We use an adjoint to estimate the integral
in the presence of the other modes.

\step{1}{Frequencies and a localized reaction}
Use $A$ from \eqref{hom} for $f=u^2-v$. Let
$\theta_*=b_0/2$, $\gamma_*=2\sqrt{b_0-\theta_*}$ and
$0<\delta<\gamma_*/4$. Choose integers $j,k$ with
\begin{equation}\label{Jrates}
 \ep=(k^2+\delta)/j^2\downarrow0,\qquad j>\bar J(\ep),\qquad
 \ep\log j\to0,\qquad |\log\ep|=o(\log j).
\end{equation}
Indeed take $q$ through large powers of two, let
$B_q=\sup_{q^{-2}\le y\le2q^{-2}}\log\bar J(y)=o(q^2)$
and take $j$ the first multiple of $q$ above $e^{B_q+q}$,
$k=j/q$. The resulting parameters are separated geometrically.
Set
\[
 t_*=\theta_*/\ep,\quad b(t)=b_0-\ep t,\quad
 B_*=\sqrt{(\log j)/\ep},\quad
 \alpha=e^{-B_*},\qquad d=e^{-\sqrt{B_*\log j}} .
\]
Then $\alpha=e^{-o(1/\ep)}$, $\alpha=o(d^p)$ and $d=o(j^{-p})$
for each fixed $p>0$. Here $d$ is a wave amplitude. Write
$d_{\rm cut}$ for the radius in \eqref{cutoff}.

To measure the transverse change of the slow field, solve
\[
 V_1'=(-1+2A)V_1-e^{-\ep t},\quad V_1(0)=0,\qquad
 D_1(t)=e^{-\ep t}+\ep V_1(t)/A'(t).
\]
For $|t-t_*|\le3$ one has $A'/\ep\to1/\gamma_*$ and
$V_1\to-e^{-\theta_*}/(1+\gamma_*)$. Indeed the two equations
for $A'/\ep$ and $V_1$ have uniformly negative coefficients
on this strip. Over any fixed interval ending at $t$ their
coefficients converge to constants by \eqref{trackroot}, and
the earlier contributions decrease exponentially with its length.
Hence $D_1\to e^{-\theta_*}/(1+\gamma_*)>0$ there.

Let $\chi_0$ be smooth, nonnegative, supported in $(-1/2,1/2)$
and not identically zero. For $n=j-k$ take the primitive $R_n$
of the Chebyshev polynomial $T_n$ with $R_n(0)=0$ on
$|z|\le1+j^{-3}$, cut off smoothly to zero by $|z|=1+2j^{-3}$.
All fixed derivatives are bounded by powers of $j$. Indeed
$T_n$ is bounded on the larger interval by the hyperbolic cosine
formula. On differentiating $T_m(\cos x)=\cos(mx)$ we obtain
$T_m'(\cos x)=m\sin(mx)/\sin x$, a sum of cosines with total
absolute coefficient $m^2$ by the geometric sum. Iterating
this polynomial identity gives the bounds, including a cost
$O(j^3)$ per derivative of the cutoff. Near $A(t_*)$ set
\begin{equation}\label{pulse}
 s=A^{-1}(u),\qquad z=\frac{v-b(s)}{dD_1(s)},\qquad
 F(u,v,\ep)=\alpha d\,\chi_0(s-t_*) R_n(z).
\end{equation}
Extend by zero. Every fixed field derivative costs at most
$\alpha j^C d^{-C}$ since $A'\ge c\ep$.
At each selected parameter freeze this function of the two
fields and multiply it by a smooth bump equal to one there,
with support of length comparable to $\ep$. The supports can
be taken disjoint. Each fixed parameter derivative costs only
a power of $\ep^{-1}$. By \eqref{Jrates} the sum extends
smoothly and flatly to zero, with the required smallness upon
discarding finitely many terms. At the selected parameters it
vanishes along $A$ and is supported away from the entrance and
fold. Thus the same homogeneous solution is used throughout.

\step{2}{Transfer along a starting solution}
For any allowed $J$ take rank $N=j+1$ and starting label
$c=d e^{\ep\beta}\cos x$, where $x$ in the cosine is the spatial
variable. The full slow field is $v=b(t)+de^{-\ep t}\cos x$
and the slow cutoff is inactive. Write $U$ for the fast
starting solution with the extension \eqref{extended}, and
$U^0$ for the solution without $F$. By the slow argument in
\eqref{pulse} the perturbation and its derivatives vanish outside
$|t-t_*|<1$, since $d=o(\ep)$. On $I_*=[t_*-2,t_*+2]$ the
cutoffs on both fields are inactive and
\begin{equation}\label{transferJ}
 F_v(U,v,\ep)=\frac{\alpha\chi_0(t-t_*)}{D_1(t)}
                  \cos((j-k)x)+o_{L^\infty}(\alpha),\qquad
 \|F_u(U,v,\ep)\|_\infty\le C\alpha .
\end{equation}

To check this, $2A\le-\gamma_*/2$ up to the end of $I_*$
for small $\ep$. Integrating from \eqref{starter} gives
$\nn{U^0-A}h\le Cd$ by stability and the small quadratic
remainder. The first variation at $d=0$ on $I_*$ is
$V_1(t)\cos x+O_{X^h}(e^{-c_1/\ep})$, because the initial
discrepancy in the first cosine is bounded and decays at least
as $e^{-t}$. The Taylor remainder is $O_{X^h}(d^2)$ by the
same stability. On a ball $\nn{U-A}h\le C'd$ on $I_*$
the source $F$ is bounded in $X^h$ by $\alpha d j^C$.
Indeed in the variables $(U-A)/d,(v-b)/d$ each derivative
of $F/(\alpha d)$ through any fixed order costs at most a
power of $j$ by \eqref{pulse}, so \eqref{composition} applies.
Integration on $I_*$ then gives $\nn{U-U^0}h\le\alpha d j^C$
by continuation. In particular the cutoff stays inactive there.
Taylor expansion now gives
\[
 s=t+O(j^C d),\qquad
 z=\cos x+O\big(j^C(d+\alpha+e^{-c_1/\ep})\big).
\]
The second formula uses the term $\ep V_1/A'$ in $D_1$.
Thus $R_n'=T_n$ throughout this range, and \eqref{transferJ}
follows from $T_n(\cos x)=\cos(nx)$ and $\ep/A'=O(1)$.

\step{3}{Control away from the two frequencies}
Let $L(t)$ be the derivative in the fast field of the fast source
in \eqref{extended}, on the ordinary cosine coefficients. We use
a decomposition
\begin{equation}\label{splitJ}
 L=L^a+R,\quad |L^a_{mn}|\le C e^{-a|m-n|},\qquad
 \nn R{0\to0}\le C\alpha\,{\bf1}_{I_*}(t)
\end{equation}
for some $a>0$. On $I_*$ take $L^a$ to be multiplication by
$2U^0$ followed by projection. The bound on $R$ follows from
\eqref{transferJ} since $dj^C=o(1)$. Elsewhere take $L^a=L$.
To control its entries even beyond the exit, give the $X^h$
coefficients the additional weights $e^{ln}$ at frequency $n$
and write $|w|_l$ for this norm. The algebra inequality has
constant independent of $l\ge0$ by submultiplicativity.
Initially $|QU^0|_{1/2}\le Cd$ by contraction in the elliptic
equation about the constant negative root in that norm.
On intervals without the perturbation use
\[
 |Q[(\mathcal D U)^2]|_l\le
 C(d_{\rm cut}+|QU|_l)|QU|_l .
\]
The nonconstant slow forcing has norm at most $Cd$ for
$l\le1/2$. Allow a varying weight $l=l(t)$ with
$0\le l'(t)\le1/2$. The heat propagator from the norm at $s$
to the norm at $t\ge s$ on mean-zero fields is bounded by
$e^{-(t-s)/2}$ since $n^2-n/2\ge1/2$ for $n\ge1$.
Thus the small bound persists by the mild equation for small
$d_{\rm cut}$, in particular for $U^0$ up to the end of $I_*$.
For $U$ after $t_*+1$ start at $l=0$ and increase it at rate
$1/2$ to $1/2$. Consequently $|QU|_{1/2}\le Cd$ outside $I_*$.

Multiplication by $2\mathcal D U$ now has exponentially decreasing
entries in $|m-n|$ outside $I_*$. In $D\mathcal D(U)$ the
extra entries from differentiation of the cutoff are bounded by
$C|U_m|q_n^h|U_n|$ for $n\le m$ on the active prefix. There
$q_n^{h/2}|U_n|\le2d_{\rm cut}$, so the same exponential
bound holds, including the bounded diagonal. Multiplying the
matrices with a slightly smaller exponent proves \eqref{splitJ}.

\step{4}{A lower bound at the entrance}
Vary the last slow coordinate in the direction $e_j$, initially
using ordinary units. Its slow variation is $e^{-\omega_jt}e_j$
since $g=0$. All preceding paths are unchanged. Multiply the
fast variation by $e^{\omega_jt}$ and call the result $Z$.
Differentiability at the entrance suffices by forward dependence
up to $\Tend$ in the extended equation. With
$\Lambda=\diag(m^2)_{0\le m\le j}$,
\begin{equation}\label{terminalJ}
 Z'=(\omega_j-\Lambda+L)Z+H,\qquad
 H=P_N[(-1+F_v)e_j],\qquad Z_m(\Tend)=0\quad(0\le m\le k).
\end{equation}
The terminal conditions follow from $k^2<\omega_j$ in
\eqref{increment}. Choose $w_k=1$ and solve
\[
 w'=(\Lambda-k^2)w-L^*w+p w,\quad p=(L^*w)_k,\qquad
 w_m(0)=0\ (m<k),\quad w_m(\Tend)=0\ (m>k).
\]
On the other rows integration from these endpoints costs at
most $2/(2k-1)$ in the supremum of $L^2$. By \eqref{splitJ}
the nonlinear terms are uniformly bounded and Lipschitz for
$\nn{w-e_k}0\le1$. Hence contraction gives
$\sup_t\nn{w-e_k}0\le C/k$, $|p|\le C$. Up to $t_*+2$ we
have $p=2A+O(d+\alpha+1/k)$ by \eqref{transferJ}.

To refine the estimate at high frequencies hold $p$ fixed
and solve on $m\ne k$ with $L^a$ in place of $L$, retaining
$w_k^a=1$. In the norm with weights $e^{a|m-k|/2}$ the matrix
$(L^a)^*$ is bounded by \eqref{splitJ} and the integral norm
is unchanged. Thus $|w_m^a|\le C e^{-a|m-k|/2}$. The difference
equation has source $-R^* w$ supported on $I_*$ and bounded by
$C\alpha$. The weight $e^{k\dist(t,I_*)/2}$ leaves the integral
norm $O(1/k)$ since distance is Lipschitz with constant one.
Absorbing the linear term gives
\[
 |w_m(t)|\le C e^{-a|m-k|/2}
          +C(\alpha/k)e^{-k\dist(t,I_*)/2}.
\]

Set $\Gamma(t)=\exp[-\int_0^t(\delta+p(s))\dd s]$.
Since $2A\le-\gamma_*/2$ up to $t_*$ and
$\delta<\gamma_*/4$, $\Gamma(t_*)\ge e^{c_2/\ep}$ for some
$c_2>0$. The quotient $\Gamma(t)/\Gamma(t_*)$ lies between
$e^{-C|t-t_*|}$ and $e^{C|t-t_*|}$. By \eqref{terminalJ}, the
adjoint equation and $\omega_j-k^2=\delta$,
$(\Gamma\av{w Z})'=\Gamma\av{w H}$. The terminal supports of
$w$ and $Z$ are disjoint, so
\[
 -\av{w(0)Z(0)}=\int_0^{\Tend}\Gamma(t)\av{w(t)H(t)}\dd t.
\]
Using both terms of the estimate for $w_m(t)$ at $m=j$, we
bound the absolute contribution of $-e_j$ by
$C\Gamma(t_*)(e^{C/\ep-a j/4}+\alpha/k)=o(\alpha\Gamma(t_*))$.
By \eqref{transferJ} the other part is
\[
  \frac{\alpha}{2}\int_{I_*}
       \frac{\Gamma(t)\chi_0(t-t_*)}{D_1(t)}\dd t
                         +o(\alpha\Gamma(t_*)).
\]
Indeed $\cos((j-k)x)e_j$ has coefficient $1/2$ at $k$ and
the frequency $2j-k$ is omitted. We conclude that
$\nn{Z(0)}0\ge c\alpha\Gamma(t_*)$. In $X^h$ input units
this gives at least $c q_j^{-h/2}\alpha\Gamma(t_*)$.
Since $\log j+\log(1/\alpha)=o(1/\ep)$, \eqref{smallJ} follows.
The labels used have norm $O(d)$, so \eqref{entry} would give
a uniform derivative bound there.
\end{proof}

\section*{Use of artificial intelligence}
The author used GPT-6.3 Astra to assist with mathematical
derivations, checking arguments, drafting and editing the text,
and preparing the figures and reproducibility materials.

\end{document}